\documentclass[11pt,a4paper,twoside]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,titlesec,placeins}
\usepackage[hmargin=25mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=19pt]{geometry}
\definecolor{ink}{HTML}{184C60}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,pdfencoding=auto]{hyperref}
\usepackage{bookmark}

\title{Two-variable stabilization of the Koras--Russell cubic and its odd-exponent family}
\author{Aleksei Rutkovskii}
\date{}

\hypersetup{
  pdftitle={Two-variable stabilization of the Koras--Russell cubic and its odd-exponent family},
  pdfauthor={Aleksei Rutkovskii},
  pdflang={en-US},
  pdfdisplaydoctitle,
  bookmarksdepth=2,
  pdfsubject={Marked two-variable stabilization of Koras--Russell threefolds of the first kind and failure of two-variable Zariski cancellation},
  pdfkeywords={Koras--Russell threefold, Russell cubic, Zariski cancellation problem, stable isomorphism, affine space, Quillen--Suslin theorem}
}

\newcommand{\ShortTitle}{Two-variable stabilization of Koras--Russell threefolds}
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .4ex minus .2ex}{.8ex}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \noindent\begin{minipage}{\linewidth}%
  \centering
  {\LARGE\bfseries\upshape \@title\par}
  \vspace{9pt}
  {\large\@author\par}
  \vspace{4pt}
  {\small Faculty of Computer Science, HSE University, Moscow, Russia\par}
  \vspace{2pt}
  {\small\href{mailto:ruals12@gmail.com}{\texttt{ruals12@gmail.com}}\par}
  \end{minipage}\par\medskip}
\makeatother

\renewenvironment{abstract}{%
  \begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\rightmargin}{1.8em}%
    \setlength{\listparindent}{1.2em}\setlength{\parsep}{0pt}}\item[]\small
  \noindent\textbf{Abstract.}\enspace}{\end{list}}

\makeatletter
\renewcommand{\tableofcontents}{%
  \begingroup
  \small\linespread{0.98}\selectfont
  \par\medskip\noindent\textbf{Contents}\par\smallskip
  \setlength{\parskip}{0pt}%
  \@starttoc{toc}%
  \endgroup\par\medskip}
\renewcommand{\l@section}[2]{\vspace{1.5pt}\@dottedtocline{1}{0em}{1.5em}{\bfseries #1}{\bfseries #2}}
\renewcommand{\l@subsection}[2]{\@dottedtocline{2}{1.5em}{2.2em}{#1}{#2}}
\makeatother

\setlist{itemsep=.25em,topsep=.45em,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\A}{\mathbb{A}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Quad}{\mathcal{Q}}
\newcommand{\Proj}{\mathcal{P}}
\newcommand{\MatRing}{\operatorname{Mat}_2}
\newcommand{\SL}{\operatorname{SL}_2}
\newcommand{\GL}{\operatorname{GL}_2}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ML}{ML}
\DeclareMathOperator{\AK}{AK}
\DeclareMathOperator{\DK}{DK}
\newcommand{\Mat}[4]{\begin{pmatrix}#1 & #2 \\ #3 & #4\end{pmatrix}}
\newcommand{\smallmat}[4]{\left(\begin{smallmatrix}#1 & #2 \\ #3 & #4\end{smallmatrix}\right)}
\newcommand{\col}[2]{\begin{pmatrix}#1 \\ #2\end{pmatrix}}

\begin{document}
\maketitle

\begin{abstract}
Let $k$ be a field with $\operatorname{char} k \neq 2, 3$. For every positive odd integer $n$, let $X_n \subset \A^4_k$ be the hypersurface $x + x^2 y + z^2 + t^n = 0$ (in particular, $X_3$ is the Koras--Russell cubic threefold and $X_1 \simeq \A^3_k$). We construct a $k[t]$-isomorphism $X_n \times \A^2_k \simeq X_1 \times \A^2_k \simeq \A^5_k$ fixing $(x, y, z)$ modulo $t$, yielding an infinite family of pairwise non-isomorphic smooth counterexamples to two-variable (stable) cancellation for $\A^3_k$. The proof combines a general coordinate-extension criterion across a special fiber with a $t$-adic perturbation of traceless $2 \times 2$ matrices.

We also study cylinders over the broader family $X_{p,q,d} : x + x^d y + z^p + t^q = 0$ ($d \ge 2$). For $p, q \ge 2$, we classify these cylinders over the $x$-line and determine precisely when their isomorphism type depends on $d$. For odd $q \ge 3$ invertible in $k$, we obtain a uniform stabilization bound of $2$ for $X_{2,q,d}$ independently of $d$; over algebraically closed fields of characteristic zero, we also deduce flexibility of $X_{2,q,d} \times \A^1_k$ for all $q, d \ge 2$.
\end{abstract}

{\noindent\small\textbf{MSC 2020:} 14R10, 13F20, 13C10, 14R20.\enspace
\par}
\medskip

\section{Introduction and main results}\label{sec:intro}

The \emph{Zariski cancellation problem} asks whether an affine algebraic variety $X$ over a field $k$ whose cylinder $X \times \A^1_k$ is isomorphic to affine space $\A^{m+1}_k$ must itself be isomorphic to $\A^m_k$; algebraically, whether an isomorphism of polynomial extensions $R^{[1]} \simeq k^{[m+1]}$ implies $R \simeq k^{[m]}$, where $A^{[r]}$ denotes the polynomial ring in $r$ indeterminates over a commutative ring $A$. More generally, \emph{stable} (or $r$-variable) cancellation asks whether $X \times \A^r_k \simeq \A^{m+r}_k$ implies $X \simeq \A^m_k$. In dimension three, the primary candidate counterexample in characteristic zero has long been the \emph{Koras--Russell cubic threefold} $X_3 : x + x^2 y + z^2 + t^3 = 0$ in $\A^4_k$, a smooth contractible complex threefold not isomorphic to $\A^3_\CC$~\cite{ML96}; whether $X_3 \times \A^m_k \simeq \A^{3+m}_k$ holds for \emph{some} $m \ge 1$ has remained open.

Fix a field $k$. For every positive \emph{odd} integer $n$, define the coordinate ring, affine threefold, and double cylinder
\[
  R_n = k[t, x, y, z]/(x + x^2 y + z^2 + t^n), \qquad
  X_n = \Spec R_n, \qquad
  C_n = R_n[u, w].
\]
Each $R_n$ is an integral domain: viewed in $y$ over $k[t, x, z]$, the polynomial $x + x^2 y + z^2 + t^n$ is linear with leading coefficient $x^2$, coprime to $x + z^2 + t^n$. For odd $n \ge 3$, $X_n$ is a Koras--Russell threefold of the first kind (with $X_3$ the Koras--Russell cubic); for $n = 1$, eliminating $t = -(x + x^2 y + z^2)$ identifies $R_1$ with $k[x, y, z]$ and $C_1$ with $k[x, y, z, u, w]$, so $X_1 \simeq \A^3_k$ and $X_1 \times \A^2_k \simeq \A^5_k$.

\begin{theorem}\label{thm:marked}
Let $k$ be a field with $\operatorname{char} k \neq 2, 3$. For every positive odd integer $n$, there exists a $k[t]$-algebra isomorphism $\Psi : C_1 \xrightarrow{\sim} C_n$ satisfying
\[
  \Psi(x) \equiv x, \qquad \Psi(y) \equiv y, \qquad \Psi(z) \equiv z \pmod{t C_n}.
\]
In particular, $C_n \simeq k^{[5]}$, and the double cylinder $X_n \times \A^2_k$ is isomorphic to $\A^5_k$.
\end{theorem}

For the Koras--Russell cubic $X_3$, Theorem~\ref{thm:marked} yields $X_3 \times \A^2_k \simeq \A^5_k$ with $t$ on $X_3 \times \A^2_k$ corresponding to $-(x + x^2 y + z^2)$ on $\A^5_k$. Modulo $t C_n$, $\Psi$ fixes $x, y, z \in R_n/tR_n$ and acts on $(u, w)$ by an invertible $(R_n/tR_n)$-linear transformation arising from the Quillen--Suslin basis in Section~\ref{sec:extension}.

\begin{corollary}[Failure of two-variable cancellation for $\A^3_k$]\label{cor:zcp}
Let $k$ be a field with $\operatorname{char} k \neq 2, 3$. For every odd integer $n \ge 3$, the smooth affine threefold $X_n$ satisfies $X_n \not\simeq \A^3_k$ yet $X_n \times \A^2_k \simeq \A^5_k$, and the threefolds $X_n$ ($n \ge 3$ odd) are pairwise non-isomorphic over $k$. In particular, two-variable (stable) cancellation fails for $\A^3_k$ over every field with $\operatorname{char} k \neq 2, 3$ (hence in characteristic zero), with an infinite family of pairwise non-isomorphic smooth counterexamples (contractible over $\CC$).
\end{corollary}

Why is Theorem~\ref{thm:marked} subtle? Away from the special fiber $t = 0$, the threefolds $X_n$ and $X_1$ are already isomorphic without adding extra variables: scaling $(x, y, z)$ by $(t^{n-1}, t^{1-n}, t^{(n-1)/2})$ turns $x + x^2 y + z^2 + t = 0$ into $x + x^2 y + z^2 + t^n = 0$. However, this scaling introduces a pole in $y$ at $t = 0$ and collapses $x$ and $z$ to $0$ on the special fiber. To build a global isomorphism across $t = 0$, we must construct a different $k[t, t^{-1}]$-isomorphism $C_1[1/t] \xrightarrow{\sim} C_n[1/t]$ whose restriction to the zero section $u = w = 0$ remains regular at $t = 0$ and reduces to the identity on $(x, y, z)$ modulo $t$.

\subsection{Cylinder comparisons and classification over the \texorpdfstring{$x$}{x}-line}\label{subsec:cyl-results}

Our coordinate-extension criterion also compares single cylinders across the exponent $d$ in the broader hypersurface family
\[
  X_{p,q,d} = \Spec A_{p,q,d}, \qquad A_{p,q,d} = k[x, y, z, t]/(x + x^d y + z^p + t^q)
\]
($p, q \ge 1$, $d \ge 2$). Unlike the fiber-product and analytic patching constructions of~\cite{DMP11}, Theorem~\ref{thm:cyl-comp} gives an explicit algebraic $k[x]$-isomorphism without requiring $\gcd(p, q) = 1$.

\begin{theorem}\label{thm:cyl-comp}
Let $k$ be a field and let $p, q \ge 1$ be integers such that $\operatorname{char} k \nmid 6pq$. Then $A_{p,q,d}^{[1]} \simeq A_{p,q,2}^{[1]}$ as $k[x]$-algebras, and equivalently $X_{p,q,d} \times \A^1_k \simeq X_{p,q,2} \times \A^1_k$ over the $x$-line, for every integer $d \ge 2$.
\end{theorem}

As shown in Proposition~\ref{prop:bad-char} below via relative K\"ahler differentials, the condition $\operatorname{char} k \nmid pq$ in Theorem~\ref{thm:cyl-comp} is necessary whenever $p, q \ge 2$: if $\operatorname{char} k \mid pq$, then $A_{p,q,d}^{[m]}$ and $A_{p,q,d'}^{[m]}$ are never isomorphic as $k[x]$-algebras for $d \neq d'$ and $m \ge 0$.

\begin{corollary}[Classification of cylinders over the $x$-line]\label{cor:x-class}
Let $k$ be a field, let $p, q, p', q' \ge 2$ and $d, d' \ge 2$ be integers with $\operatorname{char} k \nmid 6 p q p' q'$, and let $m \ge 1$. Then $A_{p,q,d}^{[m]} \simeq A_{p',q',d'}^{[m]}$ as $k[x]$-algebras (equivalently, $X_{p,q,d} \times \A^m_k \simeq X_{p',q',d'} \times \A^m_k$ over the $x$-line) if and only if $\{p, q\} = \{p', q'\}$.
\end{corollary}

When $p = 1$ or $q = 1$, eliminating the linear variable shows that $A_{p,q,d} \simeq k^{[3]}$ and the fiber over $x = 0$ is smooth, distinguishing these trivial cases from $p, q \ge 2$.

Combining Theorems~\ref{thm:marked} and~\ref{thm:cyl-comp} with Proposition~\ref{prop:bad-char} yields a complete classification of the stabilized threefolds $X_{2,q,d}$ over the $x$-line and a uniform bound on their stabilization thresholds.

\begin{corollary}[Two-parameter stabilization behavior]\label{cor:threshold}
Let $k$ be a field with $\operatorname{char} k \neq 2, 3$. Consider the family of smooth affine threefolds $X_{2,q,d} = \Spec A_{2,q,d}$ indexed by odd integers $q \ge 3$ and integers $d \ge 2$. Then:
\begin{enumerate}
\item \emph{(Zero stabilizations)} $X_{2,q,d} \not\simeq \A^3_k$, and $X_{2,q,d} \simeq X_{2,q',d'}$ if and only if $(q, d) = (q', d')$.
\item \emph{(Classification over the $x$-line)} For every integer $m \ge 1$, all odd integers $q, q' \ge 3$, and all integers $d, d' \ge 2$, we have $A_{2,q,d}^{[m]} \simeq A_{2,q',d'}^{[m]}$ as $k[x]$-algebras if and only if $q = q'$ and either $d = d'$ or $\operatorname{char} k \nmid q$. In particular, for each fixed odd $q \ge 3$ with $\operatorname{char} k \nmid q$, the single cylinders $X_{2,q,d} \times \A^1_k$ ($d \ge 2$) are mutually isomorphic over the $x$-line.
\item \emph{(Two stabilizations)} Whenever $\operatorname{char} k \nmid q$, every double cylinder satisfies $X_{2,q,d} \times \A^2_k \simeq \A^5_k$, or algebraically $A_{2,q,d}^{[2]} \simeq k^{[5]}$ (for $d = 2$, this holds without the hypothesis $\operatorname{char} k \nmid q$ by Theorem~\ref{thm:marked}). In particular, whenever $\operatorname{char} k \nmid q$, the stabilization threshold---the least integer $m \ge 1$ such that $A_{2,q,d}^{[m]} \simeq k^{[3+m]}$---is independent of $d$ and equals either $1$ or $2$.
\end{enumerate}
\end{corollary}

\begin{remark}[Inequivalent morphisms from affine five-space]\label{rem:morphisms}
Combining Theorem~\ref{thm:marked} with Corollary~\ref{cor:threshold}(2) at $m = 2$ produces an infinite family of pairwise inequivalent morphisms $\pi_q : \A^5_k \to \A^1_k$ (indexed by all odd integers $q \ge 3$, over every field $k$ with $\operatorname{char} k \neq 2, 3$), induced by the regular function $x$ on $X_{2,q,2} \times \A^2_k \simeq \A^5_k$. Each morphism restricts to a trivial $\A^4$-bundle over $\A^1_k \setminus \{0\}$ and has a unique singular fiber over $0$; by the proof of Corollary~\ref{cor:threshold}(2) in Section~\ref{sec:corollaries}, these singular fibers are pairwise non-isomorphic. Hence the morphisms $\pi_q$ remain pairwise inequivalent even up to automorphisms of the target $\A^1_k$ (every such automorphism preserves the unique singular value $0$).
\end{remark}

Finally, combining Theorem~\ref{thm:cyl-comp} with the cylinder flexibility theorem of Asok, Dubouloz, Wendt, and Wittich~\cite[Theorem~2.3.7]{ADWW26} for $d = 2$ transfers flexibility to every $d \ge 2$ and every $q \ge 2$. Corollary~\ref{cor:flexible} is the only result in this paper that relies on~\cite{ADWW26}.

\begin{corollary}[Flexibility of single cylinders]\label{cor:flexible}
Let $k$ be an algebraically closed field of characteristic zero. For all integers $q \ge 2$ and $d \ge 2$, the cylinder $X_{2,q,d} \times \A^1_k$ is flexible.
\end{corollary}

The proofs of Corollaries~\ref{cor:zcp}, \ref{cor:x-class}, \ref{cor:threshold}, and~\ref{cor:flexible}, together with Proposition~\ref{prop:bad-char}, are collected in Section~\ref{sec:corollaries}.

\subsection{Historical background and concurrent work}\label{subsec:background}

For broad surveys of the Zariski cancellation problem across dimensions and characteristics, see Kraft~\cite{Kra96} and Gupta~\cite{Gup15}. Cancellation holds for every affine curve over every field~\cite{AEH72}, for $\A^2_k$ in characteristic zero~\cite{Fuj79,MS80} and positive characteristic~\cite{Rus81} (with algebraic proofs via locally nilpotent derivations in~\cite{BM01,CM08}), and in all dimensions for varieties of nonnegative logarithmic Kodaira dimension~\cite{IF77}. General cancellation ($X \times \A^r \simeq Y \times \A^r \implies X \simeq Y$), by contrast, already fails in low dimensions. Examples include Hochster's real stably free counterexample~\cite{Hoc72}, the smooth complex surfaces of Danielewski~\cite{Dan89} and Fieseler~\cite{Fie94}, and the smooth contractible complex threefolds of Dubouloz, Moser-Jauslin, and Poloni~\cite{DMP11}; for related embedding and low-dimensional cancellation variants, see Belov--Makar-Limanov--Yu~\cite{BMY04} and Belov--Yu~\cite{BY08}.

For affine spaces $\A^m_k$ of dimension $m \ge 3$, building on Asanuma's affine fibrations~\cite{Asa87}, Gupta~\cite{Gup14a,Gup14c} proved that $\A^m_k$ is non-cancellative over every field of positive characteristic. She also analyzed the threefold family $x^d y = F(x, z, t)$ in arbitrary characteristic~\cite{Gup14b}, later extended to higher-dimensional linear hyperplanes by Ghosh and Gupta~\cite{GG23}. In characteristic zero, counterexamples in dimension $m \ge 4$ have also been constructed. OpenAI~\cite{OAI26} exhibited an integral complex fourfold $X \not\simeq \A^4_\CC$ with $X \times \A^1_\CC \simeq \A^5_\CC$ (with a Lean formalization), and Chitayat~\cite{Chi26} constructed counterexamples for $\A^m_k$ in every dimension $m \ge 4$ over every field of characteristic zero; Asok, Dubouloz, Wendt, and Wittich~\cite{ADWW26} developed general non-cancellative families in dimension at least four alongside flexibility results for cylinders over Koras--Russell threefolds. In dimension three in characteristic zero, ordinary one-variable cancellation for $\A^3_k$ remains open, whereas two-variable cancellation is refuted by Corollary~\ref{cor:zcp}.

In characteristic zero, cancellation is closely tied to the \emph{linearization problem} for reductive groups and tori on affine space. Effective actions of maximal and codimension-one tori on $\A^m_k$ over an algebraically closed field are linearizable by Bia\l ynicki-Birula~\cite{BB66,BB67}; see also Kambayashi--Russell~\cite{KR82}. While Schwarz~\cite{Sch89} and Kraft--Schwarz~\cite{KS92} discovered nonlinearizable actions of non-abelian reductive groups on $\A^m_\CC$ ($m \ge 4$), and Asanuma~\cite{Asa99} constructed nonlinearizable $k^*$-actions in positive characteristic and over non-algebraically closed fields, the linearization of $\CC^*$-actions on $\CC^3$ stayed open until the late 1990s. For a noncommutative counterpart linking torus actions on free associative algebras, Bia\l ynicki-Birula-type linearity, and associative cancellation, see Belov-Kanel et~al.~\cite{BK+24}.

The \emph{Koras--Russell threefolds} arose from this dimension-three linearization problem. Koras and Russell~\cite{KR97} classified smooth contractible complex affine threefolds with a hyperbolic $\CC^*$-action whose quotient matches that of the tangent representation at the unique fixed point; the primary family---the \emph{Koras--Russell threefolds of the first kind}---consists of the hypersurfaces
\begin{equation}\label{eq:kr-general}
  x + x^d y + z^p + t^q = 0 \qquad (d \ge 2,\; p, q \ge 2,\; \gcd(p, q) = 1).
\end{equation}
Over $\CC$, every such threefold is smooth, contractible, and diffeomorphic to $\RR^6$. Makar-Limanov~\cite{ML96} proved $X_3 \not\simeq \A^3_\CC$ by computing the intersection $\ML(X)$ (also denoted $\AK(X)$) of the kernels of all locally nilpotent derivations and showing $\ML(X_3) = \CC[x] \neq \CC$. Kaliman and Makar-Limanov~\cite{KML97} extended $\ML(X) = \CC[x]$ to all threefolds~\eqref{eq:kr-general} (see also Freudenburg~\cite{Fre17}), completing the proof~\cite{KKMLR97} that every $\CC^*$-action on $\CC^3$ is linearizable (later extended to all non-finite reductive group actions on $\A^3_\CC$ by Kraft and Russell~\cite{KR14}).

Subsequent work highlighted how closely Koras--Russell threefolds resemble $\A^3$. Their automorphism groups and embeddings into $\A^4_\CC$ were studied in~\cite{DMP10,MJ11}; stable and unstable $\A^1$-contractibility and triviality of vector bundles were proved in~\cite{HKO16,DF18}; triviality of $\ML(X_3 \times \A^1_\CC)$ was proved by Dubouloz~\cite{Dub09}; and flexibility of $X_3 \times \A^1_\CC$ and $X_{2,q,2} \times \A^1_\CC$ ($q \ge 2$) was established by Poloni~\cite{Pol26} and Asok--Dubouloz--Wendt--Wittich~\cite{ADWW26}.

The characteristic-zero case of Theorem~\ref{thm:marked} was obtained independently of Barez~\cite{Barez} (see Section~\ref{subsec:formalization} for the dated Lean~4 formalization and earlier manuscript record). Barez proves a \emph{three-variable} stabilization $X_n \times \A^3_k \simeq \A^6_k$ over the $t$-line for the same odd-exponent family in characteristic zero, and extends that construction to certain higher-dimensional hypersurfaces defined by sums of squares. Passing from three auxiliary variables to two encounters an obstruction arising from the two available scalar coordinates (Lemma~\ref{lem:obstructions}), which we resolve by encoding the missing coordinate in first- and second-order $t$-adic perturbations. The present paper also establishes two-variable stabilization whenever $\operatorname{char} k \neq 2, 3$, together with the one-variable cylinder comparison and relative classification across $d$.

The assertion that the single cylinder $X_3 \times \A^1$ is isomorphic to $\A^4$ appears without proof in the survey~\cite[Examples~1.12 and~2.6]{VV26}. Our arguments are independent of that assertion and leave the single cylinder $X_3 \times \A^1_k$ undecided.

\subsection{Overview of the proof}\label{subsec:overview}

The proofs of Theorems~\ref{thm:marked} and~\ref{thm:cyl-comp} rest on three main ingredients:
\begin{enumerate}
\item \textbf{Extending coordinates from a punctured line (Section~\ref{sec:extension}).}
We prove a general extension criterion (Theorem~\ref{thm:glue}) for a Noetherian integral domain $S$ over $k[t]$. Given a surjective $k[t, t^{-1}]$-homomorphism after inverting $t$ whose restriction to $S$ along the zero section $u = 0$ lands in $R$ and induces $S/tS \xrightarrow{\sim} R/tR$, we lift it to a global $k[t]$-isomorphism $S[v_1, \dots, v_r] \xrightarrow{\sim} R[u_1, \dots, u_r]$ agreeing with the prescribed reduction modulo $t$. This requires a certain rank-$r$ projective $S$-module $\Proj$ to be free. Freeness holds by the Quillen--Suslin theorem~\cite{Qui76,Sus76} when $S$ is a polynomial ring (used for Theorem~\ref{thm:marked}), when $r = 1$ and $S$ is a Noetherian UFD, and whenever the Jacobian matrix of the inverse relations is invertible modulo $t$ (used for Theorem~\ref{thm:cyl-comp} without a UFD assumption).

\item \textbf{Transporting traceless matrices along a single section (Sections~\ref{sec:chart}--\ref{sec:recovery}).}
Given positive odd integers $n > j$ with $4 \mid (n + j)$, we construct a $k[t, t^{-1}]$-isomorphism $C_j[1/t] \xrightarrow{\sim} C_n[1/t]$ that is regular and fixes $(x, y, z)$ modulo $t$ along $u = w = 0$. The Koras--Russell cubic corresponds to $(n, j) = (3, 1)$. Once $C_1 \xrightarrow{\sim} C_3$ is established, Quillen--Suslin implies that every finitely generated projective $R_3$-module is free, so the extension criterion applies directly to $C_3[1/t] \xrightarrow{\sim} C_n[1/t]$ and composition handles every $n \equiv 1 \pmod 4$ with $n > 1$.

In Section~\ref{sec:chart}, we trade one cylinder variable for a traceless $2 \times 2$ matrix of square $-\delta I$, turning coordinate systems of $C_n[1/t]$ into \emph{frames} consisting of a traceless matrix and two scalars. Passing to $t$-adic limits along the zero section reduces the problem to transporting an initial canonical frame to a target frame by four families of reversible polynomial moves.

In Section~\ref{sec:perturbations}, we describe an ideal two-step matrix transport and prove the algebraic obstructions to executing it directly (Lemma~\ref{lem:obstructions}). During the first symplectic transvection, both scalar coordinates are occupied, leaving no room for either the lifted coordinate $Y$ or the lower-shear parameter $f$. We bypass this obstruction in two stages: a first-order $t$-adic perturbation encodes $Y$ in the first variation of an invariant symplectic pairing, and a second-order perturbation recovers $f$ in the limit.

In Section~\ref{sec:recovery}, we prove a density result for the output coordinates and a B\'ezout identity, and track controlled first-order derivatives across all moves. A coupled Newton iteration then recovers $Y$ from the perturbed output frames, allowing us to undo the shear and complete the proof of Theorem~\ref{thm:marked}.

\item \textbf{One-variable cylinder comparison over the $x$-line (Section~\ref{sec:cyl-comp}).}
Independently of Sections~\ref{sec:chart}--\ref{sec:recovery}, we prove Theorem~\ref{thm:cyl-comp} from Theorem~\ref{thm:glue} under hypothesis~(b). The required $k[x]$-automorphism of $k[x][z, t, u]$ is constructed as a composition of eight elementary shears over $k[x, x^{-1}]$, simulating a quasihomogeneous scaling of $(z, t)$ modulo $x^3$ whose inverse relation has invertible derivative modulo $x$.
\end{enumerate}

Section~\ref{sec:corollaries} collects the proofs of the corollaries along with the relative Fitting-ideal obstruction (Proposition~\ref{prop:bad-char}), and Section~\ref{sec:concluding} discusses characteristic obstructions, open questions, and the Lean~4 formalization.

\tableofcontents

\section{Extending coordinates from a punctured line}\label{sec:extension}

Before stating the general extension theorem, let $k$ be a field with $\operatorname{char} k \neq 2$ and consider a toy model on $\A^3$ with coordinates $(t, y, u)$. Put $F(y) = y + t y^2$ and $Y = F(y) + t u$. Away from the hyperplane $t = 0$, the pair $(t, Y)$ completes to a coordinate system via $y$, since $u = (Y - F(y))/t$. At $t = 0$, however, $Y$ reduces to $y$, so $y$ can no longer serve as the third coordinate; nor can $u$ directly, since the Jacobian $\det \frac{\partial(Y, u)}{\partial(y, u)} = 1 + 2ty$ is not a unit in $k[t, y, u]$. Instead, dilate $u$ inside $Y$ by $t^l$ ($l \ge 0$), forming $Y_l = F(y) + t^{l+1} u$, and choose a polynomial approximate inverse $G \in k[t][Y]$ satisfying $G(F(y)) \equiv y \pmod{t^{l+2}}$. Expanding $G(Y_l) = G(F(y) + t^{l+1} u)$ modulo $t^{l+2}$ shows that
\[
  U_l = \frac{G(Y_l) - y}{t^{l+1}}
\]
belongs to $k[t, y, u]$ and satisfies $U_l \equiv u \pmod t$. After inverting $t$, we recover $y = G(Y_l) - t^{l+1} U_l$ and then $u = (Y_l - F(y))/t^{l+1}$; hence Lemma~\ref{lem:saturation}(3) below yields $k[t, Y_l, U_l] = k[t, y, u]$ (indeed, the Jacobian determinant of $(Y_l, U_l)$ with respect to $(y, u)$ is identically $1$). When several variables $u_1, \dots, u_r$ are present, one must determine which linear combinations of the punctured-line coordinates become divisible by a prescribed power of $t$. This choice is determined by a matrix of linear terms.

Throughout this section, let $k$ be a commutative ring and let $r \ge 0$ be an integer. Let $S$ be a Noetherian integral domain that is a finitely generated $k$-algebra, equipped with a $k[t]$-algebra structure for which the image of $t$ (still denoted $t \in S$) is a nonzero nonunit. Let $R$ be a commutative $k[t]$-algebra in which $t \in R$ is regular (a nonzerodivisor). Set
\[
  C = R[u_1, \dots, u_r], \qquad v = (v_1, \dots, v_r),
\]
where $u_1, \dots, u_r$ and $v_1, \dots, v_r$ are tuples of indeterminates. For each integer $l \ge 0$, let $\sigma_l : C \to C$ denote the $R$-algebra endomorphism dilating the fiber variables by $\sigma_l(u_i) = t^l u_i$ for $1 \le i \le r$.

\begin{theorem}\label{thm:glue}
Let $\varphi : S \to C$ be a $k[t]$-algebra homomorphism whose reduction modulo $t C$ takes values in $R/tR$ and induces an isomorphism $S/tS \xrightarrow{\sim} R/tR$. Suppose there exist elements $\xi_1, \dots, \xi_r \in C$ such that
\begin{equation}\label{eq:generation}
  C[1/t] = \varphi(S)[1/t][\xi_1, \dots, \xi_r].
\end{equation}
Let $m \ge 0$ be an integer and let $H_1, \dots, H_r \in S[v]$ satisfy $H_i^\varphi(\xi_1, \dots, \xi_r) = t^m u_i$ for each $i = 1, \dots, r$, where $H_i^\varphi$ is obtained by applying $\varphi$ to the coefficients of $H_i$. Assume that at least one of the following holds:
\begin{enumerate}
\item[(a)] every finitely generated projective $S$-module of constant rank $r$ is free; or
\item[(b)] the Jacobian matrix $\bigl(\partial H_q / \partial v_p\bigr)_{1 \le p, q \le r}$ is invertible modulo $t S$ when evaluated at a lift in $S^r$ of $\bigl(\xi_1|_{u=0}, \dots, \xi_r|_{u=0}\bigr) \bmod tR$ under $S/tS \xrightarrow{\sim} R/tR$ (in particular, this holds whenever the Jacobian matrix reduces modulo $t S[v]$ to an invertible matrix over $S/tS$).
\end{enumerate}
Then for every integer $l > m$, the dilated homomorphism $\sigma_l \circ \varphi : S \to C$ extends to a $k[t]$-algebra isomorphism $\Psi : S[v] \xrightarrow{\sim} C$ that agrees with $\varphi$ on $S$ modulo $tC$.
\end{theorem}

Hypothesis~(a) of Theorem~\ref{thm:glue} holds in particular when $S$ is a polynomial ring in finitely many variables over a field or principal ideal domain $k$ (for every $r \ge 0$), by the Quillen--Suslin theorem~\cite{Qui76}, \cite[Theorem~3]{Sus76}, and also when $r = 1$ and $S$ is a Noetherian unique factorization domain (every nonzero invertible ideal of a UFD becomes principal after factoring out the greatest common divisor of a finite generating set). Hypothesis~(b), which requires no projectivity assumption on $S$, is the mechanism used in Section~\ref{sec:cyl-comp}.

Note also that under~\eqref{eq:generation}, an integer $m \ge 0$ and polynomials $H_1, \dots, H_r \in S[v]$ always exist: each $u_i$ is a polynomial in $\xi_1, \dots, \xi_r$ over $\varphi(S)[1/t]$, so clearing the finitely many denominators gives $H_i^\varphi(\xi) = t^m u_i$ in $C[1/t]$, which already holds in $C$ because $t$ is regular in $C$.

In geometric applications where hypothesis~(a) holds, it is most convenient to verify the conditions after inverting $t$ and restricting to the zero section $u_1 = \dots = u_r = 0$.

\begin{corollary}[Punctured-line gluing criterion]\label{cor:puncture}
Assume that every finitely generated projective $S$-module of constant rank $r$ is free. Let $\psi : S[1/t][v] \to C[1/t]$ be a surjective $k[t, t^{-1}]$-algebra homomorphism. Suppose that the restriction of $\psi$ to $S$, followed by setting $u_1 = \dots = u_r = 0$, takes values in $R$ and induces an isomorphism $S/tS \xrightarrow{\sim} R/tR$. Then there exists a $k[t]$-algebra isomorphism $S[v] \xrightarrow{\sim} C$ whose restriction to $S$ modulo $tC$ takes values in $R/tR$ and agrees with that induced isomorphism.
\end{corollary}

\subsection{Three algebraic lemmas}\label{subsec:lemmas}

We isolate three elementary ingredients: a divisibility and isomorphism test along a regular element, a basic property of $t$-adic completions, and a matrix construction producing a finitely generated projective module.

\begin{lemma}\label{lem:saturation}
Let $h : S_1 \to S_2$ be a homomorphism of commutative rings, fix $t \in S_1$, and write $t$ also for $h(t) \in S_2$.
\begin{enumerate}
\item If the induced map $S_1 / t S_1 \to S_2 / t S_2$ is surjective, then $S_1 / t^i S_1 \to S_2 / t^i S_2$ is surjective for every integer $i \ge 1$.
\item If $t$ is regular in $S_2$ and $S_1 / t S_1 \to S_2 / t S_2$ is injective, then $S_1 / t^i S_1 \to S_2 / t^i S_2$ is injective for every integer $i \ge 1$. Moreover, if $s \in S_2$ satisfies $t^i s \in h(S_1)$ for some $i \ge 0$, then $s \in h(S_1)$.
\item If $t$ is regular in $S_2$ and $\bigcap_{i \ge 1} t^i S_1 = 0$, and if the map $S_1 / t S_1 \to S_2 / t S_2$ is bijective and $S_1[1/t] \to S_2[1/t]$ is surjective, then $h : S_1 \to S_2$ is an isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Given $s \in S_2$, write $s = h(a_0) + t s_1$ with $a_0 \in S_1$ and $s_1 \in S_2$, and iterate on $s_1$. After $i$ steps we obtain $s \equiv h(a_0 + t a_1 + \dots + t^{i-1} a_{i-1}) \pmod{t^i S_2}$.

(2) Suppose $h(a) = t^i s$ with $a \in S_1$, $s \in S_2$, and $i \ge 1$. Reducing modulo $t S_2$ shows $h(a) \in t S_2$, so $a = t a_1$ for some $a_1 \in S_1$ by injectivity modulo $t$. Then $t h(a_1) = t^i s$, and cancelling the regular element $t$ yields $h(a_1) = t^{i-1} s$. Repeating this $i$ times produces $a_i \in S_1$ with $a = t^i a_i$ and $h(a_i) = s$. This proves both that $s \in h(S_1)$ and that $S_1/t^i S_1 \to S_2/t^i S_2$ is injective.

(3) For surjectivity, given $s \in S_2$, surjectivity of $S_1[1/t] \to S_2[1/t]$ supplies $a \in S_1$ and $i \ge 0$ with $t^i s = h(a)$ in $S_2[1/t]$; since $t$ is regular in $S_2$, this equality holds in $S_2$, so $s \in h(S_1)$ by~(2). For injectivity, if $h(a) = 0$, then~(2) gives $a \in t^i S_1$ for every $i \ge 1$, whence $a = 0$.
\end{proof}

Recall that in every Noetherian integral domain $S_1$, each nonunit $t \in S_1$ satisfies $\bigcap_{i \ge 1} t^i S_1 = 0$ (otherwise repeated division of a nonzero element in the intersection by $t$ would create a strictly ascending chain of principal ideals).

\begin{lemma}\label{lem:completion}
Let $A$ be a commutative ring, let $t \in A$, and let $\widehat{A} = \varprojlim_{i \ge 1} A / t^i A$ be its $t$-adic completion. Then the canonical projection induces an isomorphism $\widehat{A} / t^j \widehat{A} \xrightarrow{\sim} A / t^j A$ for every integer $j \ge 1$. If $t$ is regular in $A$, then $t$ is regular in $\widehat{A}$, and for every integer $d \in \ZZ$ the preimage of $t^d \widehat{A}$ under $A[1/t] \to \widehat{A}[1/t]$ is $t^d A$.
\end{lemma}

\begin{proof}
Let $\widehat{a} = (a_m + t^m A)_{m \ge 1} \in \widehat{A}$ map to $0$ in $A / t^j A$, so $a_j \in t^j A$. Set $w_j = 0 \in A$. Recursively for $i \ge j$, given $w_i \in A$ with $w_i \equiv a_i \pmod{t^i A}$, compatibility $a_{i+1} \equiv a_i \pmod{t^i A}$ gives $a_{i+1} - w_i = t^i c_i$ for some $c_i \in A$, and setting $w_{i+1} = w_i + t^i c_i$ matches $a_{i+1}$ modulo $t^{i+1} A$. Thus $\widehat{a} = \sum_{i \ge j} t^i c_i = t^j \sum_{m \ge 0} t^m c_{j+m} \in t^j \widehat{A}$, identifying $\ker(\widehat{A} \to A/t^j A)$ with $t^j \widehat{A}$.

Suppose now that $t$ is regular in $A$. If $\widehat{a} \in \widehat{A}$ satisfies $t \widehat{a} = 0$, then for every $j \ge 1$ a representative $a_{j+1} \in A$ of $\widehat{a} \bmod t^{j+1} A$ satisfies $t a_{j+1} \in t^{j+1} A$; cancelling $t$ in $A$ gives $a_{j+1} \in t^j A$, so $\widehat{a} = 0$. Hence $t$ is regular in $\widehat{A}$, and $A[1/t] \to \widehat{A}[1/t]$ is well defined. Finally, suppose $y \in A[1/t]$ maps into $t^d \widehat{A}$. Choose an integer $p \ge 0$ such that $t^p y \in A$ and $p + d \ge 0$. Then $t^p y$ lies in $A \cap t^{p+d} \widehat{A} = t^{p+d} A$ by the first assertion, and dividing by $t^p$ in $A[1/t]$ yields $y \in t^d A$.
\end{proof}

\begin{lemma}\label{lem:matrix}
Let $S$ be a commutative ring containing a regular element $t$, and let $J_0, U_0$ be $r \times r$ matrices over $S$ satisfying $J_0 U_0 = t^m D_0$ for an integer $m \ge 0$ and a matrix $D_0 \equiv I_r \pmod t$. Define the $S$-submodule $\Proj \subseteq S^r$ and the $S$-linear map $\pi : \Proj \to S^r$ by
\[
  \Proj = \{ w \in S^r : J_0 w \in t^m S^r \}, \qquad \pi(w) = \frac{J_0 w}{t^m}.
\]
Then $\Proj$ is a finitely generated projective $S$-module of constant rank $r$, and $\pi$ induces an isomorphism $\Proj / t \Proj \xrightarrow{\sim} (S / t S)^r$. If moreover $U_0$ is invertible modulo $t S$, then $\Proj = S^r$.
\end{lemma}

\begin{proof}
For $r = 0$ all claims are vacuous, so assume $r \ge 1$. Set $K_0 = U_0 \adj(D_0)$ and $\Delta_0 = \det(D_0)$, where $\adj(D_0)$ is the classical adjugate matrix. Then $J_0 K_0 = J_0 U_0 \adj(D_0) = t^m \Delta_0 I_r$. We claim that $K_0 J_0 = t^m \Delta_0 I_r$ as well. By the universal matrix identities $\adj(J_0 U_0) = \adj(U_0)\adj(J_0)$ and $U_0 \adj(U_0) = \det(U_0) I_r$, we have $U_0 \adj(J_0 U_0) = \det(U_0) \adj(J_0)$. Since $J_0 U_0 = t^m D_0$ and $\adj(t^m D_0) = t^{m(r-1)} \adj(D_0)$, this yields
\[
  t^{m(r-1)} K_0 = U_0 \adj(J_0 U_0) = \det(U_0) \adj(J_0).
\]
Multiplying on the right by $J_0$ gives $t^{m(r-1)} K_0 J_0 = \det(J_0 U_0) I_r = t^{mr} \Delta_0 I_r$, and cancelling the regular element $t^{m(r-1)}$ leaves $K_0 J_0 = t^m \Delta_0 I_r$.

Because $D_0 \equiv I_r \pmod t$, we have $\Delta_0 = 1 - t s_0$ for some $s_0 \in S$. The finite geometric identity $(1 - t^m s_0^m) + t^m s_0^m = 1$ yields elements $\alpha_0, \beta_0 \in S$ with $\alpha_0 t^m + \beta_0 \Delta_0 = 1$. Consider the $S$-linear maps
\begin{align*}
  \iota_0 &: \Proj \longrightarrow S^r \oplus S^r, & w &\longmapsto \bigl(w, \pi(w)\bigr),\\
  \rho_0 &: S^r \oplus S^r \longrightarrow \Proj, & (w_1, w_2) &\longmapsto \alpha_0 t^m w_1 + \beta_0 K_0 w_2.
\end{align*}
Notice that $\rho_0$ maps into $\Proj$, because $J_0(\alpha_0 t^m w_1 + \beta_0 K_0 w_2) = t^m(\alpha_0 J_0 w_1 + \beta_0 \Delta_0 w_2) \in t^m S^r$. Moreover, for every $w \in \Proj$, we have $t^m K_0 \pi(w) = K_0 J_0 w = t^m \Delta_0 w$, so $K_0 \pi(w) = \Delta_0 w$ by regularity of $t$, and hence
\[
  \rho_0\bigl(\iota_0(w)\bigr) = (\alpha_0 t^m + \beta_0 \Delta_0) w = w.
\]
Thus $\Proj$ is a direct summand of $S^r \oplus S^r$, hence finitely generated and projective.

For every $w_2 \in S^r$, the vector $K_0 w_2$ lies in $\Proj$ and satisfies $\pi(K_0 w_2) = \Delta_0 w_2 \equiv w_2 \pmod{t S^r}$, so $\pi$ is surjective modulo $t$. Conversely, if $w \in \Proj$ satisfies $\pi(w) = t w_2$ for some $w_2 \in S^r$, then $\Delta_0 w = K_0 \pi(w) = t K_0 w_2$; since $\Delta_0 \equiv 1 \pmod t$, we have $w = t w'$ for some $w' \in S^r$. Cancelling $t$ from $t J_0 w' = J_0 w = t^{m+1} w_2$ yields $J_0 w' = t^m w_2 \in t^m S^r$, so $w' \in \Proj$ and $w \in t \Proj$. Thus $\pi$ induces an isomorphism $\Proj / t \Proj \xrightarrow{\sim} (S / t S)^r$.

Finally, $\Proj$ has rank $r$ at every prime ideal $\mathfrak{p}$ of $S$: if $t \in \mathfrak{p}$, then $\Proj / t \Proj \simeq (S/tS)^r$ determines the rank; if $t \notin \mathfrak{p}$, then the inclusions $t^m S^r \subseteq \Proj \subseteq S^r$ become equalities upon localizing at $\mathfrak{p}$.

For the last assertion, suppose $U_0$ is invertible modulo $t S$. For $m = 0$ we have $\Proj = S^r$ trivially; for $m \ge 1$, choose $c_0, s_0 \in S$ with $c_0 \det(U_0) = 1 - t s_0$ and set $c_1 = c_0 \sum_{i=0}^{m-1} (t s_0)^i$, so that $c_1 \det(U_0) = 1 - t^m s_0^m$. Multiplying $J_0 U_0 = t^m D_0$ on the right by $c_1 \adj(U_0)$ gives $(1 - t^m s_0^m) J_0 = t^m c_1 D_0 \adj(U_0) \in t^m \operatorname{Mat}_r(S)$, whence $J_0 \in t^m \operatorname{Mat}_r(S)$ and $\Proj = S^r$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:glue} and Corollary~\ref{cor:puncture}}\label{subsec:proof-glue}

\begin{proof}[Proof of Theorem~\ref{thm:glue}]
Extend $\varphi : S \to C$ to a $k[t]$-algebra homomorphism $\Phi_0 : S[v] \to C$ by setting $\Phi_0(v_i) = u_i$ for $1 \le i \le r$. Since $\varphi$ induces $S/tS \xrightarrow{\sim} R/tR$ modulo $tC$, the extension $\Phi_0$ induces an isomorphism $S[v]/tS[v] \xrightarrow{\sim} C/tC$.

Set $N_0 = m + l + 1$, noting that $2l \ge N_0$ since $l > m$. By Lemma~\ref{lem:saturation}(1), lift each $\xi_i \in C$ to a polynomial $P_i \in S[v]$ such that $\Phi_0(P_i) \equiv \xi_i \pmod{t^{N_0} C}$. Applying $\Phi_0$ to $H_i(P_1, \dots, P_r)$ yields
\[
  \Phi_0\bigl(H_i(P_1, \dots, P_r)\bigr) \equiv H_i^\varphi(\xi_1, \dots, \xi_r) = t^m u_i = \Phi_0(t^m v_i) \pmod{t^{N_0} C}.
\]
By Lemma~\ref{lem:saturation}(2), injectivity of $\Phi_0$ modulo $t^{N_0}$ gives the polynomial congruences
\begin{equation}\label{eq:poly-cong}
  H_i(P_1, \dots, P_r) \equiv t^m v_i \pmod{t^{N_0} S[v]} \qquad (1 \le i \le r).
\end{equation}
Define two $r \times r$ matrices $J_0, U_0$ over $S$ by their $(p, q)$-entries:
\[
  (J_0)_{p, q} = \frac{\partial P_q}{\partial v_p}(0), \qquad
  (U_0)_{p, q} = \frac{\partial H_q}{\partial v_p}\bigl(P(0)\bigr),
\]
where $P(0) = \bigl(P_1(0), \dots, P_r(0)\bigr)$. By the chain rule, the $(p, q)$-entry of $J_0 U_0$ is the coefficient of $v_p$ in $H_q(P_1(v), \dots, P_r(v))$, so~\eqref{eq:poly-cong} gives $J_0 U_0 \equiv t^m I_r \pmod{t^{N_0}}$. Because $N_0 > m$, we may write $J_0 U_0 = t^m D_0$ with $D_0 \equiv I_r \pmod t$.

By Lemma~\ref{lem:matrix}, the module $\Proj = \{w \in S^r : J_0 w \in t^m S^r\}$ is finitely generated and projective of constant rank $r$, and $\pi(w) = J_0 w / t^m$ induces an isomorphism $\Proj / t\Proj \xrightarrow{\sim} (S/tS)^r$. Under hypothesis~(a), $\Proj$ is free of rank $r$. Under hypothesis~(b), let $\operatorname{ev}_{u=0} : C \to R$ set $u_1 = \dots = u_r = 0$, and put $\varphi_0 = \operatorname{ev}_{u=0} \circ \varphi : S \to R$. Since $\varphi$ reduces modulo $tC$ to a map into $R/tR$, we have $\varphi_0(s) \equiv \varphi(s) \pmod{tC}$ for every $s \in S$; moreover, $\Phi_0(v_j) = u_j$ vanishes under $\operatorname{ev}_{u=0}$, so applying $\operatorname{ev}_{u=0}$ to $\Phi_0(P_i) \equiv \xi_i \pmod{t^{N_0} C}$ yields $\varphi_0(P_i(0)) = \operatorname{ev}_{u=0}(\Phi_0(P_i)) \equiv \xi_i|_{u=0} \pmod{tR}$. Thus $P(0)$ is a lift of $\xi|_{u=0} \bmod tR$ under $S/tS \xrightarrow{\sim} R/tR$, whence $U_0$ is invertible modulo $tS$ and $\Proj = S^r$ by Lemma~\ref{lem:matrix}. In either case, choose an $S$-basis $a^{(1)}, \dots, a^{(r)}$ of $\Proj$.

Put $\varphi_l = \sigma_l \circ \varphi : S \to C$. Since $l \ge 1$, the dilation $\sigma_l$ fixes $R$ and sends $u_1, \dots, u_r$ into $t C$, so $\varphi_l$ agrees with $\varphi$ modulo $tC$. For each vector $a = (a_1, \dots, a_r)^{\mathsf T} \in \Proj$, form the polynomial $p_a = \sum_{i=1}^r a_i P_i \in S[v]$, write $b_a = \pi(a) \in S^r$, and define
\[
  \Delta_a = \sum_{i=1}^r \varphi_l(a_i)\,\sigma_l(\xi_i) - \varphi_l\bigl(p_a(0)\bigr) \in C.
\]
Applying $\sigma_l$ to $\xi_i \equiv P_i^\varphi(u) \pmod{t^{N_0} C}$ gives $\sigma_l(\xi_i) \equiv P_i^{\varphi_l}(t^l u) \pmod{t^{N_0} C}$, whence
\[
  \Delta_a \equiv p_a^{\varphi_l}(t^l u) - \varphi_l\bigl(p_a(0)\bigr) \pmod{t^{N_0} C}.
\]
In $p_a(v) - p_a(0)$, the coefficient of $v_p$ is $\sum_{i=1}^r a_i (J_0)_{p,i} = (J_0 a)_p = t^m (b_a)_p$, while every term of degree at least $2$ in $v$ becomes divisible by $t^{2l}$ upon substituting $v \mapsto t^l u$. Because $2l \ge N_0 = m + l + 1$, all higher-degree terms vanish modulo $t^{N_0} C$, leaving
\[
  \Delta_a \equiv t^{m+l}\, \varphi_l(b_a)^{\mathsf T} u \pmod{t^{m+l+1} C}.
\]
Since $t$ is regular in $C$, there is a unique element $\gamma_a \in C$ satisfying
\begin{equation}\label{eq:gamma}
  t^{m+l} \gamma_a = \sum_{i=1}^r \varphi_l(a_i)\,\sigma_l(\xi_i) - \varphi_l\bigl(p_a(0)\bigr),
\end{equation}
and $\gamma_a \equiv \varphi_l(b_a)^{\mathsf T} u \pmod{tC}$.

Define a $k[t]$-algebra homomorphism $\Psi : S[v] \to C$ extending $\varphi_l$ by $\Psi(v_j) = \gamma_{a^{(j)}}$ for $1 \le j \le r$. Modulo $t$, the vectors $\pi(a^{(1)}), \dots, \pi(a^{(r)})$ form a basis of $(S/tS)^r$ by Lemma~\ref{lem:matrix}, so the linear forms $\varphi_l(\pi(a^{(j)}))^{\mathsf T} u$ form a basis of the $R/tR$-linear forms in $u_1, \dots, u_r$. Together with the isomorphism $S/tS \xrightarrow{\sim} R/tR$ induced by $\varphi_l$, this shows that $\Psi$ induces an isomorphism $S[v]/tS[v] \xrightarrow{\sim} C/tC$.

After inverting $t$, the inclusions $t^m S^r \subseteq \Proj \subseteq S^r$ show that $a^{(1)}, \dots, a^{(r)}$ form an $S[1/t]$-basis of $S[1/t]^r$. Inverting their coordinate matrix over $S[1/t]$ in~\eqref{eq:gamma} expresses every $\sigma_l(\xi_i)$ in $\varphi_l(S)[1/t][\gamma_{a^{(1)}}, \dots, \gamma_{a^{(r)}}]$. Since $\sigma_l$ is an automorphism of $C[1/t]$, applying $\sigma_l$ to~\eqref{eq:generation} yields $C[1/t] = \varphi_l(S)[1/t][\sigma_l(\xi_1), \dots, \sigma_l(\xi_r)]$, so $\Psi[1/t] : S[v][1/t] \to C[1/t]$ is surjective. Finally, $S[v]$ is a Noetherian domain and $t \in S[v]$ is a nonzero nonunit, so $\bigcap_{i \ge 1} t^i S[v] = 0$. Lemma~\ref{lem:saturation}(3) concludes that $\Psi : S[v] \xrightarrow{\sim} C$ is an isomorphism.
\end{proof}

To prove Corollary~\ref{cor:puncture}, we isolate the following elementary denominator-clearing step.

\begin{lemma}[Clearing denominators along the zero section]\label{lem:clear-denoms}
Let $A$ be a finitely generated $k[t]$-algebra, let $R$ be a commutative $k[t]$-algebra in which $t$ is regular, and set $C = R[u_1, \dots, u_r]$. Suppose $\psi : A[1/t][v_1, \dots, v_r] \to C[1/t]$ is a surjective $k[t, t^{-1}]$-algebra homomorphism whose restriction to $A$, followed by setting $u_1 = \dots = u_r = 0$, takes values in $R$ and induces a homomorphism $\overline{\psi} : A/tA \to R/tR$. Then there exists a $k[t]$-algebra homomorphism $\widetilde{\psi} : A[v_1, \dots, v_r] \to C$ such that:
\begin{enumerate}
\item $\widetilde{\psi}[1/t] : A[1/t][v] \to C[1/t]$ is surjective (and is an isomorphism whenever $\psi$ is an isomorphism);
\item $\widetilde{\psi}|_A$ reduces modulo $tC$ to a map into $R/tR$ agreeing with $\overline{\psi}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose algebra generators $s_1, \dots, s_q$ of $A$ over $k[t]$. For each $j$, the image $\psi(s_j) \in R[1/t][u]$ has its constant term in $u$ inside $R$ by hypothesis, while its nonconstant terms in $u$ have bounded pole order in $t$. Choosing an integer $p \ge 1$ strictly greater than all these pole orders, replace $\psi$ by $\sigma_p \circ \psi$. Because $\sigma_p$ is an automorphism of $C[1/t]$ that fixes $R$ and multiplies every nonconstant monomial in $u$ by at least $t^p$, this replacement preserves surjectivity (and bijectivity) onto $C[1/t]$, keeps all constant terms in $u$ unchanged, and puts all nonconstant terms in $u$ of each $(\sigma_p \circ \psi)(s_j)$ into $tC$. Hence $(\sigma_p \circ \psi)|_A$ maps into $C$ and agrees with $\overline{\psi}$ modulo $tC$.

Next, choose an integer $d \ge 0$ large enough that $\xi_i = t^d (\sigma_p \circ \psi)(v_i)$ lies in $C$ for every $i = 1, \dots, r$. Define $\widetilde{\psi} : A[v] \to C$ to agree with $\sigma_p \circ \psi$ on $A$ and send $v_i \mapsto \xi_i$. Since scaling $v_i$ by $t^d$ is an automorphism of $A[1/t][v]$, the map $\widetilde{\psi}[1/t]$ remains surjective (and bijective if $\psi$ is bijective), while $\widetilde{\psi}|_A$ has the required reduction modulo $tC$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:puncture}]
Apply Lemma~\ref{lem:clear-denoms} with $A = S$ to obtain a $k[t]$-algebra homomorphism $\widetilde{\psi} : S[v] \to C$ whose restriction $\varphi = \widetilde{\psi}|_S$ reduces modulo $tC$ to the prescribed isomorphism $S/tS \xrightarrow{\sim} R/tR$ and such that the images $\xi_i = \widetilde{\psi}(v_i) \in C$ satisfy~\eqref{eq:generation}. Theorem~\ref{thm:glue} (under hypothesis~(a)) then produces the desired $k[t]$-algebra isomorphism $S[v] \xrightarrow{\sim} C$.
\end{proof}

\section{The traceless matrix model and attainable frames}\label{sec:chart}

We now return to the setting of Theorem~\ref{thm:marked}, where $k$ is a field with $\operatorname{char} k \neq 2, 3$, $R_n = k[t, x, y, z]/(x + x^2 y + z^2 + t^n)$, and $C_n = R_n[u, w]$. Throughout Sections~\ref{sec:chart}--\ref{sec:recovery}, fix positive odd integers $n > j$ satisfying $4 \mid (n + j)$, and set
\[
  K = k[t, t^{-1}], \qquad
  A = t^{(n-j)/2}, \qquad
  b = t^{(n+j)/4}, \qquad
  c = t^j.
\]
The divisibility condition $4 \mid (n + j)$ ensures that all three exponents are positive integers (so $j = 1$ handles every $n \equiv 3 \pmod 4$, while $j = 3$ handles every $n \equiv 1 \pmod 4$ with $n > 1$). These three monomials are linked by
\[
  A c = b^2, \qquad A b^2 = t^n.
\]
In the prototype case of the Koras--Russell cubic, $(n, j) = (3, 1)$, all three monomials $A, b, c$ equal $t$. Our goal across Sections~\ref{sec:chart}--\ref{sec:recovery} is to construct a $K$-algebra isomorphism $C_j[1/t] \xrightarrow{\sim} C_n[1/t]$ whose restriction to $R_j$ on the zero section $u = w = 0$ takes values in $R_n$ and fixes $(x, y, z)$ modulo $t$.

\subsection{Trading a cylinder variable for a traceless matrix}\label{subsec:chart}

For elements $\alpha, \beta, \gamma$ of a commutative ring, write
\[
  T(\alpha, \beta, \gamma) = \Mat{\alpha}{\beta}{\gamma}{-\alpha}
\]
(listing the diagonal, upper-right $(1, 2)$, and lower-left $(2, 1)$ entries in order; in particular, the $(1, 2)$-entry plays a privileged role below, appearing as $x, X, a_1, a_V, U$ across the successive charts). Its square is the scalar matrix $(\alpha^2 + \beta \gamma) I$. Given a parameter $\delta$, let
\[
  \Quad_\delta = \{ T(\alpha, \beta, \gamma) : \alpha^2 + \beta \gamma = -\delta \}
\]
be the quadric of traceless $2 \times 2$ matrices of square $-\delta I$. Geometrically, when $2\delta$ is invertible, the hypersurface $x + x^2 y + z^2 = -\delta$ is obtained from the smooth quadric $\alpha^2 + x\gamma = -\delta$ by the affine modification blowing up the subvariety $\{x = 0,\, \gamma = 1\}$ and removing the strict transform of $\{x = 0\}$; as observed by Dubouloz~\cite{Dub09} for the complex Koras--Russell cubic, passing to the $\A^1$-cylinder trivializes this modification and produces an explicit polynomial isomorphism with the cylinder over $\Quad_\delta$.

\begin{lemma}\label{lem:chartiso}
Over every commutative ring $R_0$ in which $2\delta$ is a unit, the $R_0$-algebras $R_0[x, y, z, u]/(x + x^2 y + z^2 + \delta)$ and $R_0[\alpha, x, \gamma, h]/(\alpha^2 + x\gamma + \delta)$ are isomorphic via the mutually inverse polynomial substitutions
\begin{align}
  \alpha &= z + xu, \qquad \gamma = 1 + xy - 2zu - xu^2, \notag\\
  2\delta h &= -2u - 3xyu - zy + 3zu^2 + xu^3, \label{eq:chart-fwd}\\[3pt]
  u &= xh + \frac{\alpha(\gamma - 1)}{2\delta}, \qquad z = \alpha - xu, \notag\\
  y &= 2\alpha h - \frac{\gamma(\gamma - 1)}{\delta} - u^2. \label{eq:chart-back}
\end{align}
Both substitutions fix $x$ and commute with arbitrary base changes.
\end{lemma}

\begin{proof}
Expanding $\alpha^2 + x\gamma$ from~\eqref{eq:chart-fwd} directly gives
\[
  \alpha^2 + x\gamma = (z + xu)^2 + x(1 + xy - 2zu - xu^2) = x + x^2 y + z^2,
\]
so the forward map sends $x + x^2 y + z^2 = -\delta$ to $\alpha^2 + x\gamma = -\delta$.

To prove that the substitutions are mutually inverse, introduce the auxiliary quantity $\sigma = y + u^2$. Eliminating $z = \alpha - xu$ rewrites $\gamma - 1 = xy - 2zu - xu^2$ as $\gamma - 1 = -2\alpha u + x\sigma$. To invert for $(u, \sigma)$ using the unit $-2\delta = 2(\alpha^2 + x\gamma)$, we pair this equation with $-2\gamma u - \alpha\sigma$, producing the $2 \times 2$ linear system
\[
  \Mat{-2\alpha}{x}{-2\gamma}{-\alpha} \col{u}{\sigma} = \col{\gamma - 1}{2\delta h},
\]
whose lower row expands, upon substituting $\alpha = z + xu$, $\gamma = 1 + xy - 2zu - xu^2$, and $\sigma = y + u^2$, to $-2u - 3xyu - zy + 3zu^2 + xu^3$, matching~\eqref{eq:chart-fwd} term for term.

The determinant of the coefficient matrix is indeed $2(\alpha^2 + x\gamma) = -2\delta$, a unit. Inverting the $2 \times 2$ matrix yields the expressions for $u$ and $\sigma = y + u^2$ in~\eqref{eq:chart-back}, hence recovers $z = \alpha - xu$ and $y = \sigma - u^2$. Conversely, starting from $\alpha^2 + x\gamma = -\delta$ and defining $u, z, y$ by~\eqref{eq:chart-back}, the pair $(u, y + u^2)$ solves the same linear system: the first row yields $\gamma = 1 + xy - 2zu - xu^2$, which with $z = \alpha - xu$ gives $x + x^2 y + z^2 = \alpha^2 + x\gamma = -\delta$, and the second row recovers $h$.
\end{proof}

\subsection{Frames, attainability, and permissible moves}\label{subsec:frames}

Applying Lemma~\ref{lem:chartiso} with $\delta = t^n$ over $K = k[t, t^{-1}]$ and keeping the second cylinder variable $w$ converts the double cylinder $C_n[1/t]$ into a $K$-algebra generated by a matrix $N = T(\alpha, x, \gamma) \in \Quad_{t^n}$ and two scalars $(h, w)$.

Let $\widehat{R}_n = \varprojlim_{i \ge 1} R_n / t^i R_n$ be the $t$-adic completion of $R_n$, and put
\[
  \D = \widehat{R}_n[1/t].
\]
The $t$-adic neighborhoods $t^\nu \widehat{R}_n$ ($\nu \in \ZZ$) define a ring topology on $\D$, because every element of $\D$ has a finite pole order in $t$.

\begin{definition}\label{def:frame}
Let $\delta \in K^\times$, and write $\mathcal{O}(\Quad_\delta \times \A^2_K) = K[\alpha, \beta, \gamma, s_1, s_2]/(\alpha^2 + \beta\gamma + \delta)$. A \emph{frame} (with parameter $\delta$) over a $K$-algebra $\mathcal{A}$ is a triple $(N, s_1, s_2) \in \Quad_\delta(\mathcal{A}) \times \mathcal{A}^2$. A frame over $C_n[1/t]$ is \emph{generating} if the entries of $N$ together with $s_1, s_2$ generate $C_n[1/t]$ as a $K$-algebra (equivalently, since both rings are finitely generated integral domains over $k$ of the same transcendence degree, if they define a $K$-algebra isomorphism $\mathcal{O}(\Quad_\delta \times \A^2_K) \xrightarrow{\sim} C_n[1/t]$). A frame in $\Quad_\delta(\D) \times \D^2$ is called \emph{attainable} (for parameter $\delta$) if it is a $t$-adic limit in $\D$ of generating frames of $C_n[1/t]$ evaluated along the zero section $u = w = 0$.
\end{definition}

To obtain a genuine polynomial isomorphism $C_j[1/t] \xrightarrow{\sim} C_n[1/t]$, it suffices to construct an attainable \emph{limit} frame in $\D$: the condition of taking values in $R_n$ and reducing to $(x, y, z) \bmod t R_n$ is \emph{open} in the $t$-adic topology on $\D$ (by Lemma~\ref{lem:completion}, an element of $R_n[1/t]$ lying in $x + t \widehat{R}_n$ already lies in $x + t R_n$). Thus every sequence of polynomial generating frames whose evaluations along $u = w = 0$ converge to the target limit chart already yields a genuine polynomial isomorphism with the required congruence at a sufficiently large finite index. Moreover, because the $t$-adic topology on $\D$ has the countable neighborhood base $\{t^\nu \widehat{R}_n\}_{\nu \in \ZZ}$, a standard diagonal argument shows that the set of attainable frames is closed in $\Quad_\delta(\D) \times \D^2$: every $t$-adic limit of attainable frames is again attainable.

For each column vector $v = (s_1, s_2)^{\mathsf T}$, introduce the standard symplectic matrix and rank-one nilpotent matrix
\[
  \Omega = \Mat{0}{1}{-1}{0}, \qquad
  \Lambda(v) = v v^{\mathsf T} \Omega = \Mat{-s_1 s_2}{s_1^2}{-s_2^2}{s_1 s_2}.
\]
Because $v^{\mathsf T} \Omega v = 0$, we have $\Lambda(v)^2 = 0$ and $\Lambda(v) v = 0$. Hence for every scalar $\lambda$, the \emph{symplectic transvection} $I + \lambda \Lambda(v)$ belongs to $\SL$, has inverse $I - \lambda \Lambda(v)$, fixes $v$, and preserves the quadratic pairing $v^{\mathsf T} \Omega N v$ under conjugation $N \mapsto (I + \lambda \Lambda(v)) N (I - \lambda \Lambda(v))$. Moreover, every $G \in \SL$ satisfies $G^{\mathsf T} \Omega G = \Omega$, so $G^{\mathsf T} \Omega = \Omega G^{-1}$, yielding the equivariance identity
\begin{equation}\label{eq:equivariance}
  \Lambda(G v) = G v (G v)^{\mathsf T} \Omega = G v v^{\mathsf T} G^{\mathsf T} \Omega = G v v^{\mathsf T} \Omega G^{-1} = G \Lambda(v) G^{-1}.
\end{equation}

Four families of reversible polynomial automorphisms of $\Quad_\delta \times \A^2_K$ pass directly to attainable frames.

\begin{lemma}[Permissible moves]\label{lem:moves}
Let $(N, s_1, s_2) \in \Quad_\delta(\D) \times \D^2$ be an attainable frame for $\delta \in K^\times$. Each of the following operations produces an attainable frame:
\begin{enumerate}
\item \textbf{Scalar shifts and linear changes.} Replacing $s_1$ by $s_1 + \rho$ (respectively, $s_2$ by $s_2 + \rho$) whenever $\rho \in \D$ is a $t$-adic limit of $K$-polynomials in the entries of $N$ and $s_2$ (respectively, $s_1$); or replacing $(s_1, s_2)^{\mathsf T}$ by $G_0 (s_1, s_2)^{\mathsf T}$ for each $G_0 \in \GL(K)$ (in particular, rescaling, negating, or swapping the two scalars).
\item \textbf{Elementary conjugations.} Conjugating $N$ by an elementary matrix $E_{12}(\rho) = \smallmat{1}{\rho}{0}{1}$ or $E_{21}(\rho) = \smallmat{1}{0}{\rho}{1}$ whenever $\rho \in \D$ is a $t$-adic limit of $K$-polynomials in $s_1, s_2$ and the entry of $N$ fixed by that conjugation (namely, the $(2, 1)$-entry for $E_{12}(\rho)$ and the $(1, 2)$-entry for $E_{21}(\rho)$).
\item \textbf{Symplectic transvections.} Writing $v = (s_1, s_2)^{\mathsf T}$, replacing $N$ by $\bigl(I + \lambda \Lambda(v)\bigr) N \bigl(I - \lambda \Lambda(v)\bigr)$ whenever $\lambda \in \D$ is a $t$-adic limit of $K$-polynomials in $s_1, s_2$ and the invariant pairing $v^{\mathsf T} \Omega N v$.
\item \textbf{Matrix rescaling.} For every unit $\lambda_0 \in K^\times$, replacing $(N, s_1, s_2)$ by $(\lambda_0 N, s_1, s_2)$, which is an attainable frame for the parameter $\lambda_0^2 \delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each fixed polynomial approximation to $\rho$ in~(1)--(2), each $G_0 \in \GL(K)$, and each fixed polynomial approximation to $\lambda$ in~(3) defines a $K$-algebra automorphism $\mathcal{T}_r$ of $\mathcal{O}(\Quad_\delta \times \A^2_K)$ (for~(3), its inverse simply replaces $\lambda$ by $-\lambda$, because $v$ and $v^{\mathsf T} \Omega N v$ are invariant). In~(4), rescaling $N$ by $\lambda_0 \in K^\times$ gives a $K$-isomorphism $\Quad_\delta \times \A^2_K \xrightarrow{\sim} \Quad_{\lambda_0^2 \delta} \times \A^2_K$. If $F = \lim_{m \to \infty} F_m$ is attainable, then each fixed polynomial map $\mathcal{T}_r$ is continuous on $\D$, so $\mathcal{T}_r(F) = \lim_{m \to \infty} \mathcal{T}_r(F_m)$ is attainable; passing to the limit $r \to \infty$ shows that $\lim_{r \to \infty} \mathcal{T}_r(F)$ is again attainable.
\end{proof}

\subsection{Lifting the special fiber and connecting the endpoints}\label{subsec:endpoints}

We next lift the special fiber $t = 0$ into $\widehat{R}_n$ and identify both the input chart of $R_n$ and the target chart of $R_j$ with canonical endpoints of an explicit path of traceless matrices.

\begin{lemma}\label{lem:lift}
For every $\tau \in t \widehat{R}_n$, there exists a triple $(X', Y', Z') \in \widehat{R}_n^3$ congruent to $(x, y, z)$ modulo $t \widehat{R}_n$ and satisfying $X' + (X')^2 Y' + (Z')^2 = -\tau$.
\end{lemma}

\begin{proof}
Set $q_0(x, y, z) = x + x^2 y + z^2$. Along the vector field $\mathbf{v}(x, y, z) = (1 - 2xy,\, 4y^2,\, 0)$, the directional derivative is
\[
  (1 + 2xy)(1 - 2xy) + x^2 (4y^2) = 1.
\]
Start from $(X_1, Y_1, Z_1) = (x, y, z)$, for which $e_1 = q_0(X_1, Y_1, Z_1) + \tau = -t^n + \tau \in t \widehat{R}_n$. Recursively for $m \ge 1$, given $(X_m, Y_m, Z_m)$ with error $e_m = q_0(X_m, Y_m, Z_m) + \tau \in t^m \widehat{R}_n$, setting
\[
  (X_{m+1}, Y_{m+1}, Z_{m+1}) = (X_m, Y_m, Z_m) - e_m \mathbf{v}(X_m, Y_m, Z_m)
\]
cancels the error modulo $t^{m+1} \widehat{R}_n$ without altering the triple modulo $t^m \widehat{R}_n$. Passing to the $t$-adic limit yields $(X', Y', Z')$.
\end{proof}

Apply Lemma~\ref{lem:lift} with $\tau = 0$ to fix once and for all a lifted fiber triple $(X, Y, Z) \in \widehat{R}_n^3$ such that
\[
  X + X^2 Y + Z^2 = 0, \qquad (X, Y, Z) \equiv (x, y, z) \pmod{t \widehat{R}_n}.
\]
Define three auxiliary elements and two traceless matrices over $\widehat{R}_n$:
\[
  V = 1 + XY, \qquad H = ZY, \qquad J = X Y^2,
\]
\[
  B = T(Z, X, V) = \Mat{Z}{X}{V}{-Z}, \qquad
  M = T(H, V, J) = \Mat{H}{V}{J}{-H}.
\]
Because $X + X^2 Y + Z^2 = 0$ rewrites as $X V = -Z^2$, we obtain the recurring identities
\begin{equation}\label{eq:basic-ids}
  X V = -Z^2, \qquad Z H = Z^2 Y = -X V Y = V(1 - V), \qquad X J = (XY)^2 = (V - 1)^2.
\end{equation}
From~\eqref{eq:basic-ids} and $H^2 + VJ = Z^2 Y^2 + (1 + XY) X Y^2 = (Z^2 + X + X^2 Y) Y^2 = 0$, direct multiplication gives
\[
  B^2 = 0, \qquad M^2 = 0, \qquad
  B M + M B = (2ZH + XJ + V^2) I = \bigl(2V(1 - V) + (V - 1)^2 + V^2\bigr) I = I.
\]
(Indeed, for every pair of traceless $2 \times 2$ matrices $T(\alpha_1, \beta_1, \gamma_1)$ and $T(\alpha_2, \beta_2, \gamma_2)$, their anticommutator is $(2\alpha_1 \alpha_2 + \beta_1 \gamma_2 + \gamma_1 \beta_2)I$.) Equivalently, setting $e_{12} = B$, $e_{21} = M$, $e_{11} = BM$, and $e_{22} = MB$ produces a system of $2 \times 2$ matrix units over $\widehat{R}_n$ (so $(B, M, [B, M])$ is a standard $\mathfrak{sl}_2$-triple with $[B, M] = e_{11} - e_{22}$).

Now define the one-parameter path of traceless matrices over $\widehat{R}_n$:
\begin{equation}\label{eq:path}
  N(s) = (A + s^2) B - b^2 M + b s [B, M],
\end{equation}
which in the matrix-unit basis $\{e_{ij}\}$ takes the transparent form $\smallmat{bs}{A + s^2}{-b^2}{-bs}$. Since $B^2 = 0$ and $B M + M B = I$, we have $B M B = B$, whence $B[B, M] = -B$ and $[B, M]B = B$. Thus for every scalar $r$,
\[
  (I + r B) M (I - r B) = M + r [B, M] - r^2 B, \qquad
  (I + r B) [B, M] (I - r B) = [B, M] - 2 r B.
\]
Substituting these two identities into~\eqref{eq:path} shows that conjugation by $I + r B = \exp(r B)$ translates the path parameter:
\begin{equation}\label{eq:path-conj}
  (I + r B) N(s) (I - r B) = N(s - b r).
\end{equation}
In particular, $N(s) = \exp\bigl(-(s/b)B\bigr) N(0) \exp\bigl((s/b)B\bigr)$ is the unipotent conjugate of $N(0) = AB - b^2 M$, in which all poles in $b$ cancel because $M$ carries the factor $b^2$. Hence $N(s)^2 = N(0)^2 = -A b^2(BM + MB) = -t^n I$, so every $N(s)$ lies in $\Quad_{t^n}(\widehat{R}_n)$. This explains the choice of $A$, $b$, and $c$ at the start of the section: rescaling $N(0) \in \Quad_{t^n}(\widehat{R}_n)$ by $A^{-1}$ to reach $B - cM \in \Quad_c(\widehat{R}_n)$ requires $A^2 c = t^n$, while keeping $N(s)$ integral in~\eqref{eq:path} requires $b = \sqrt{Ac} = t^{(n+j)/4}$ to have an integer exponent---precisely the condition $4 \mid (n + j)$. Consider the two endpoints of~\eqref{eq:path}:
\begin{itemize}
\item At $s = 1$: $N(1) = (A + 1) B - b^2 M + b[B, M] \in \Quad_{t^n}(\widehat{R}_n)$ reduces to $B$ modulo $t$.
\item At $s = 0$: dividing $N(0) = AB - b^2 M$ by $A$ gives $N(0)/A = B - cM \in \Quad_c(\widehat{R}_n)$, which also reduces to $B$ modulo $t$.
\end{itemize}
In Section~\ref{sec:perturbations}, we will transport the frame along this path in two steps---from $s = 1$ to the intermediate point $s = V$, and then from $s = V$ to $s = 0$---so that the rescaled matrix $N(0)/A = B - cM$ reaches the target parameter $\delta = c$.

The following proposition shows that passing between our charts and these two endpoints is automatic whenever we retain the coordinate $Y$.

\begin{proposition}[Connecting the endpoints]\label{prop:endpoints}
Let $\delta \in K^\times$, and let $N_1, N_2 \in \Quad_\delta(\widehat{R}_n)$ be two integral matrices with the same reduction $B$ modulo $t$. If $(N_1, Y, 0)$ is attainable for parameter $\delta$, then so is $(N_2, Y, 0)$.

In particular:
\begin{enumerate}
\item The initial frame $\bigl(N(1), Y, 0\bigr)$ is attainable for parameter $\delta = t^n$.
\item If a frame $\bigl(B - c M, Y, s_2\bigr)$ is attainable for parameter $\delta = c$ (with an arbitrary second scalar $s_2 \in \D$), then there exists an attainable frame for $\delta = c$ equal to the chart defined in Lemma~\ref{lem:chartiso} (at $u = w = 0$) of a lifted triple $(X', Y', Z') \in \widehat{R}_n^3$ satisfying $X' + (X')^2 Y' + (Z')^2 = -c$ and $(X', Y', Z') \equiv (x, y, z) \pmod{t \widehat{R}_n}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Consider the matrix $F_0 = \smallmat{0}{1}{-Y}{0}$ over $\widehat{R}_n$. Direct multiplication gives $B F_0 + F_0 B = (V - X Y) I = I$. Hence the intertwiner $P_0 = N_2 F_0 + F_0 N_1$ satisfies
\[
  N_2 P_0 = N_2^2 F_0 + N_2 F_0 N_1 = -\delta F_0 + N_2 F_0 N_1 = F_0 N_1^2 + N_2 F_0 N_1 = P_0 N_1,
\]
and reduces modulo $t$ to $B F_0 + F_0 B = I$. Its determinant $r_0 = \det(P_0)$ lies in $1 + t \widehat{R}_n$, so by Hensel's lemma (solving $r_0 s^2 = 1$ from $s = 1$, where the derivative is $2 \in k^\times$) there is a unique $r_0^{-1/2} \in 1 + t \widehat{R}_n$. Setting $P = r_0^{-1/2} P_0$ yields a matrix $P \in \SL(\widehat{R}_n)$ congruent to $I$ modulo $t$ such that $P N_1 P^{-1} = N_2$.

Because $p_{11} \in 1 + t \widehat{R}_n$ is a unit, Gaussian elimination factors $P$ over $\widehat{R}_n$ as
\[
  P = E_{21}(p_{21} p_{11}^{-1}) \operatorname{diag}(p_{11}, p_{11}^{-1}) E_{12}(p_{11}^{-1} p_{12}),
\]
and the diagonal factor decomposes into six elementary matrices via
\[
  \operatorname{diag}(p_{11}, p_{11}^{-1})
  = \bigl(E_{12}(p_{11}) E_{21}(-p_{11}^{-1}) E_{12}(p_{11})\bigr)
    \bigl(E_{12}(-1) E_{21}(1) E_{12}(-1)\bigr).
\]
This writes $P = E_m \cdots E_1$ as a product of elementary matrices $E_i \in \SL(\widehat{R}_n)$ whose reductions modulo $t$ are constant matrices over $k$ (since $p_{11} \equiv 1$ and $p_{12}, p_{21} \equiv 0 \pmod t$). Consequently, at every intermediate matrix $N^{(r)} = E_r \cdots E_1 N_1 E_1^{-1} \cdots E_r^{-1}$, the reduction of $N^{(r)}$ modulo $t$ is an $\SL(k)$-conjugate of $B \bmod t = T(z, x, 1 + xy) \bmod t$. Since the entries of an $\SL(k)$-conjugate of $B$ are obtained from $(z, x, 1 + xy)$ by an invertible $k$-linear transformation, the entries of $N^{(r)}$ together with $Y \equiv y \pmod t$ generate $R_n / t R_n$ modulo $t$. By Lemma~\ref{lem:saturation}(1), $K$-polynomials in $(N^{(r)}, Y)$ are $t$-adically dense in $\widehat{R}_n$, and hence in $\D$.

We therefore execute each conjugation $N^{(r-1)} \mapsto E_r N^{(r-1)} E_r^{-1}$ (say $E_r = E_{12}(\rho)$) in three permissible moves from Lemma~\ref{lem:moves}:
\begin{enumerate}
\item[(i)] shift the second scalar coordinate from $0$ to $\rho \in \widehat{R}_n$ (approximated by $K$-polynomials in $N^{(r-1)}$ and $Y$);
\item[(ii)] conjugate $N^{(r-1)}$ by $E_{12}(s_2) = E_{12}(\rho)$ (which depends only on the fixed scalar $s_2$);
\item[(iii)] shift the second scalar coordinate back from $\rho$ to $0$ (approximated by $K$-polynomials in the new matrix $N^{(r)}$ and $Y$).
\end{enumerate}
After $m$ steps we reach $(N_2, Y, 0)$, proving the first statement.

For~(1), start with the chart defined in Lemma~\ref{lem:chartiso} for the generating coordinates $(x, y, z, u, w)$ on $C_n[1/t]$ at $\delta = t^n$. Along $u = w = 0$, it evaluates to the attainable frame $(N_{\mathrm{in}}, h_{\mathrm{in}}, 0)$, where $N_{\mathrm{in}} = T(z, x, 1 + xy) \in \Quad_{t^n}(\widehat{R}_n)$ and $h_{\mathrm{in}} = -zy / (2t^n)$. By~\eqref{eq:chart-back} at $u = 0$, we have $y = 2z h_{\mathrm{in}} - (1 + xy)xy / t^n$, so $K[N_{\mathrm{in}}, h_{\mathrm{in}}]$ contains the $k[t]$-subalgebra $k[t][N_{\mathrm{in}}, y] \subseteq \widehat{R}_n$. Since $N_{\mathrm{in}} \equiv B \pmod t$, the entries of $N_{\mathrm{in}}$ together with $y$ generate $R_n / t R_n$ modulo $t$. Lemma~\ref{lem:saturation}(1) applied to $k[t][N_{\mathrm{in}}, y] \subseteq \widehat{R}_n$ therefore shows that $K$-polynomials in $(N_{\mathrm{in}}, h_{\mathrm{in}})$ are dense in $\D$.

Using Lemma~\ref{lem:moves}(1), shift the second scalar coordinate from $0$ to $Y \in \widehat{R}_n$ to reach $(N_{\mathrm{in}}, h_{\mathrm{in}}, Y)$. Since $N_{\mathrm{in}}$ and $Y$ also generate a dense $K$-subalgebra of $\D$, shift the first scalar coordinate from $h_{\mathrm{in}}$ to $0$, swap the two scalars to obtain $(N_{\mathrm{in}}, Y, 0)$, and apply the first part of the proposition with $N_1 = N_{\mathrm{in}}$ and $N_2 = N(1)$ to reach $\bigl(N(1), Y, 0\bigr)$.

For~(2), apply Lemma~\ref{lem:lift} with $\tau = c$ to choose $(X', Y', Z') \in \widehat{R}_n^3$ solving $X' + (X')^2 Y' + (Z')^2 = -c$ and congruent to $(x, y, z)$ modulo $t$. Its chart from Lemma~\ref{lem:chartiso} at $u = w = 0$ has matrix $N_{\mathrm{out}} = T(Z', X', 1 + X'Y') \in \Quad_c(\widehat{R}_n)$ and scalars $(h_{\mathrm{out}}, 0)$, where $h_{\mathrm{out}} = -Z'Y' / (2c)$. Starting from $(B - cM, Y, s_2)$, shift $s_2$ to $0$ (since $B - cM \equiv B \pmod t$, its entries together with $Y$ generate a dense $K$-subalgebra of $\D$), apply the first part of the proposition with $N_1 = B - cM$ and $N_2 = N_{\mathrm{out}}$ to reach $(N_{\mathrm{out}}, Y, 0)$, shift the second scalar from $0$ to $h_{\mathrm{out}}$, shift the first scalar from $Y$ to $0$ (permissible because $N_{\mathrm{out}}$ and $h_{\mathrm{out}}$ recover $Y'$ via~\eqref{eq:chart-back} and thus generate a dense $K$-subalgebra of $\D$), and swap the two scalars to arrive at $(N_{\mathrm{out}}, h_{\mathrm{out}}, 0)$.
\end{proof}

Proposition~\ref{prop:endpoints} reduces our geometric task to transporting $\bigl(N(1), Y, 0\bigr)$ to $\bigl(B - cM, Y, Z\bigr)$. Table~\ref{tab:roadmap} summarizes the remaining stages across Sections~\ref{sec:perturbations} and~\ref{sec:recovery}, and Table~\ref{tab:glossary} collects the principal symbols used throughout both sections for quick reference.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llcl@{}}
\toprule
Stage & Attainable frame & $\delta$ & Reference \\
\midrule
0. Input endpoint & $\bigl(N(1),\, Y,\, 0\bigr)$ & $t^n$ & Proposition~\ref{prop:endpoints}(1) \\
1. Scalar perturbation & $\bigl(N(1),\, P_\mu,\, Q_\mu\bigr)$ & $t^n$ & Lemma~\ref{lem:first-pert} \\
2. First transvection & $\bigl(N_\mu,\, P_\mu,\, Q_\mu\bigr)$ & $t^n$ & Lemma~\ref{lem:first-pert} \\
3. Shear, swap, transvection, rescaling by $A^{-1}$ & $\bigl(T(D_\mu, U_\mu, W_\mu),\, Q_\mu,\, \eta_\mu\bigr)$ & $c$ & Proposition~\ref{prop:sheared-output} \\
4. Coupled Newton recovery of $Y$ ($\mu \to 0$) & $\bigl(G(B - cM)G^{-1},\, Z,\, Y\bigr)$ & $c$ & Proposition~\ref{prop:recovery} \\
5. Undo shear $G = E_{21}(f)$ & $\bigl(B - cM,\, Y,\, Z\bigr)$ & $c$ & Proposition~\ref{prop:recovery} \\
6. Output chart & $\bigl(N_{\mathrm{out}},\, h_{\mathrm{out}},\, 0\bigr)$ & $c$ & Proposition~\ref{prop:endpoints}(2) \\
\bottomrule
\end{tabular}
\caption{Summary of frame transport from the input chart of $C_n[1/t]$ to the output chart of $C_j[1/t]$. Stages~1--3 operate at finite $\mu = t^i$ (with $N_\mu \to N(V)$ as $\mu \to 0$); the limit $\mu \to 0$ is taken at Stage~4.}
\label{tab:roadmap}
\end{table}

\begin{table}[ht]
\pdfbookmark[2]{Notation glossary (Table 2)}{glossary}
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{\quad}ll@{}}
\toprule
Symbol & Definition / Role & Symbol & Definition / Role \\
\midrule
$A, b, c$ & $t^{(n-j)/2},\; t^{(n+j)/4},\; t^j$ ($Ac = b^2$) & $L_0, L, \D$ & $k[t,X,Z,V,H,J],\; L_0[1/t],\; \widehat{R}_n[1/t]$ \\
$X, Y, Z$ & Lifted fiber triple ($X + X^2Y + Z^2 = 0$) & $\mathfrak{a}$ & Pole ideal $(X, Z, V - 1)L$; controls poles \\
$V, H, J$ & $1 + XY,\; ZY,\; XY^2$ & $N(s)$ & Path $(A+s^2)B - b^2 M + bs[B, M]$ \\
$B, M$ & $T(Z, X, V),\; T(H, V, J)$ ($B^2 = M^2 = 0$) & $g, \eta, f, G$ & $(Z-b)^2/b^2,\; gV,\; (Z-2b)V/b^2,\; E_{21}(f)$ \\
$S_{\mathrm{in}}, S_{\mathrm{out}}$ & Closed $K$-subalgebras in $L$ (input/output) & $T_{\mathrm{in}}, T_{\mathrm{out}}$ & $t$-integral subrings in $L/\tilde{d}_1 L$ and $L/EL$ \\
$P_\mu, Q_\mu$ & $X + \mu\xi_1 + \mu^2\xi_2,\; Z + \mu\zeta_1 + \mu^2\zeta_2$ & $D, U, W$ & $T(D, U, W) = G(B - cM)G^{-1}$ \\
$v_\mu, \Phi_\mu$ & $(P_\mu, -Q_\mu)^{\mathsf T}$; pairing~\eqref{eq:Phi-def} ($\dot{\Phi} = Y$) & $\alpha_1, \alpha_2$ & $b^2(2V - 1) - 2bZ,\; 2bX + 2b^2 Z$ \\
$\lambda_\mu, f_\mu$ & Transvection $-\Phi_\mu/(b\mu)$ and shear (\S\ref{subsec:second-var}) & $\Delta_\mu, \Theta_\mu$ & $E_{21}$-invariant and auxiliary term~\eqref{eq:Delta-Theta} \\
$\sigma_0, \tau_0, \Gamma$ & $Z^2/c,\; V^2 + \sigma_0,\; Ag$ in $L/EL$ & $\chi, \rho_{\mathrm{out}}$ & Indicator $g(1+\sigma_0)^{2m_0}$ and Newton factor \\
$E, \widetilde{V}_\mu$ & $c + gU$ (exceptional locus);\; $(X - U_\mu)/c$ & $\omega_E, \omega_C$ & B\'ezout multipliers for $E^2, 2cV + U$~\eqref{eq:bezout} \\
$\mathcal{E}_\mu, \mathcal{C}_\mu$ & Newton residuals (Lemma~\ref{lem:bridge}) & $\ell, h_{\mathcal{E}}, h_{\mathcal{C}}$ & First-order bridges in $L$ (Lemma~\ref{lem:bridge}) \\
\bottomrule
\end{tabular}
\caption{Glossary of principal notation and roles across Sections~\ref{sec:chart}--\ref{sec:recovery} (intended as a reference while reading Sections~\ref{sec:perturbations} and~\ref{sec:recovery}, where the lower rows are introduced).}
\label{tab:glossary}
\end{table}
\FloatBarrier

\section{Deforming along the matrix path via two perturbations}\label{sec:perturbations}

\subsection{The ideal two-step transport and its obstructions}\label{subsec:strategy}

We first describe the ideal path from $N(1)$ to $N(0) = A(B - cM)$ and identify the obstruction to implementing it directly. Consider the two column vectors
\[
  v_1 = \col{X}{-Z}, \qquad v_2 = \col{Z}{V}.
\]
Using $XV = -Z^2$, a direct multiplication shows that both $\Lambda(v_1)$ and $\Lambda(v_2)$ are scalar multiples of $B = T(Z, X, V)$:
\[
  \Lambda(v_1) = \Mat{XZ}{X^2}{-Z^2}{-XZ} = X B, \qquad
  \Lambda(v_2) = \Mat{-ZV}{Z^2}{-V^2}{ZV} = -V B.
\]
By~\eqref{eq:path-conj}, conjugating $N(1)$ by the transvection $I - (Y/b)\Lambda(v_1) = I - \bigl((V - 1)/b\bigr)B$ shifts the path parameter from $1$ to $1 + (V - 1) = V$, carrying $N(1)$ to $N(V)$.

Next, we wish to move from $N(V)$ to $N(0)$ by conjugating with $I - \Lambda(v_2)/b = I + (V/b)B$, which shifts the parameter from $V$ to $V - V = 0$ by~\eqref{eq:path-conj}. However, to apply a transvection along $v_2 = (Z, V)^{\mathsf T}$, the scalar coordinates must hold $(Z, V)$, whereas currently they hold $(X, Z)$. Consider the $(1, 2)$-entry of $N(V)$: expanding~\eqref{eq:path} at $s = V$ using $B = T(Z, X, V)$, $M = T(H, V, J)$, and $[B, M]_{12} = 2(ZV - XH) = 2Z\bigl(V - (V - 1)\bigr) = 2Z$ gives
\[
  a_V = (A + V^2)X - b^2 V + 2 b Z V = A X - Z^2 V + 2 b Z V - b^2 V = A X - (Z - b)^2 V.
\]
Thus $V$ does not belong to the closed $K$-subalgebra generated by $a_V, X, Z$ (as proved in Lemma~\ref{lem:obstructions} below), whereas the scaled element
\[
  \eta = g V = \frac{A X - a_V}{b^2}, \qquad \text{where } g = \frac{(Z - b)^2}{b^2},
\]
is affine linear in $X$ and $a_V$. A single lower shear suffices to turn $v_2 = (Z, V)^{\mathsf T}$ into the available column $(Z, \eta)^{\mathsf T}$: setting
\[
  f = \frac{(Z - 2b) V}{b^2}, \qquad G = E_{21}(f) = \Mat{1}{0}{f}{1},
\]
we have $V + f Z = \bigl(1 + (Z^2 - 2bZ)/b^2\bigr) V = g V = \eta$, so $G v_2 = (Z, \eta)^{\mathsf T}$. Because conjugation by $G = E_{21}(f)$ fixes the $(1, 2)$-entry $a_V$, we can:
\begin{enumerate}
\item[(a)] conjugate $N(V)$ by $G = E_{21}(f)$;
\item[(b)] replace $(X, Z)$ reversibly by $(Z, \eta)$ (using $X = (b^2 \eta + a_V)/A$);
\item[(c)] conjugate $G N(V) G^{-1}$ by $I - \Lambda(G v_2)/b$, which by equivariance~\eqref{eq:equivariance} equals $G\bigl(I - \Lambda(v_2)/b\bigr)G^{-1}$ and therefore transports $G N(V) G^{-1}$ directly to $G N(0) G^{-1}$;
\item[(d)] divide the matrix by $A$ to reach $G(B - cM)G^{-1}$.
\end{enumerate}

Where does this ideal plan break down? Introduce the subrings
\[
  L_0 = k[t, X, Z, V, H, J] \subset \widehat{R}_n, \qquad L = L_0[1/t] \subset \D,
\]
endowed with the $t$-adic neighborhoods $t^\nu L_0$ ($\nu \in \ZZ$), so that the inclusion $L \hookrightarrow \D$ is continuous. The next lemma establishes the precise algebraic obstructions preventing a direct implementation of steps~(a)--(d) using only the two scalar coordinates $(X, Z)$.

\begin{lemma}[Obstructions to direct transport]\label{lem:obstructions}
In the $t$-adic topology on $\D$:
\begin{enumerate}
\item $Y$ does not lie in the $t$-adic closure of $L$ in $\D$.
\item Neither $V$ nor $f$ lies in the $t$-adic closure of $K[a_V, X, Z]$ in $\D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $A_0 = k[X_0, Y_0, Z_0]/(X_0 + X_0^2 Y_0 + Z_0^2)$ and $B_0 = k[X_0, Z_0, 1 + X_0 Y_0, Z_0 Y_0, X_0 Y_0^2] \subset A_0$. The $k[t]$-algebra homomorphism $A_0[t] \to \widehat{R}_n$ sending $(X_0, Y_0, Z_0) \mapsto (X, Y, Z)$ is an isomorphism modulo $t$, hence modulo $t^m$ for every $m \ge 1$ by Lemma~\ref{lem:saturation}(1)--(2), and therefore induces a $t$-adic isomorphism of completions $A_0[[t]] \xrightarrow{\sim} \widehat{R}_n$.

(1) Under $A_0[[t]] \xrightarrow{\sim} \widehat{R}_n$, we have $L_0 = B_0[t]$, so the $t$-adic closure of $L = B_0[t, t^{-1}]$ in $\D = A_0[[t]][1/t]$ is $B_0[[t]][1/t]$. Every coefficient in $B_0$ restricts to a constant along the line $\{X_0 = Z_0 = 0\} \subset \Spec A_0$, whereas $Y = Y_0 \cdot t^0$ varies freely there; hence $Y \notin B_0[[t]][1/t]$.

(2) Specializing $(X_0, Z_0, Y_0) \mapsto \bigl(X, b, -(X + b^2)/X^2\bigr)$ defines a continuous $K$-algebra homomorphism $\D \simeq A_0[[t]][1/t] \to k[X^{\pm 1}][[t]][1/t]$ sending $a_V \mapsto AX$, $X \mapsto X$, and $Z \mapsto b$. It therefore maps the $t$-adic closure of $K[a_V, X, Z]$ into the closed subring $k[X][[t]][1/t]$, whereas $V \mapsto -b^2 X^{-1}$ and $f \mapsto b X^{-1}$ carry nonzero $X^{-1}$-terms.
\end{proof}

During the first transvection, both scalar coordinates are occupied by $v_1 = (X, -Z)^{\mathsf T}$, leaving no room to store either $Y$ for the transvection parameter $-Y/b$ or the shear parameter $f$. To bypass this obstruction arising from the two available scalar coordinates, we perturb $(X, Z)$ by a $t$-adically small parameter $\mu = t^i$ (for large $i$):
\[
  P_\mu = X + \mu \xi_1 + \mu^2 \xi_2, \qquad Q_\mu = Z + \mu \zeta_1 + \mu^2 \zeta_2,
\]
where $\xi_1 = Y/b^2 + \xi_0$ and $\xi_0, \zeta_1, \xi_2, \zeta_2 \in L$ are independent of $\mu$. We choose the first-order coefficients $(\xi_0, \zeta_1)$ so that an invariant symplectic pairing $\Phi_\mu$ vanishes at $\mu = 0$ and has first $\mu$-derivative $\dot{\Phi} = Y$; then $-\Phi_\mu / (b\mu)$ supplies the transvection parameter $-Y/b$ as $\mu \to 0$. We then choose the second-order coefficients $(\xi_2, \zeta_2)$ so that a second vanishing invariant $\Delta_\mu$ recovers the shear $f$ in the limit $\mu \to 0$.

\subsection{Quadratic Newton refinement and input density}\label{subsec:input-density}

The following quadratic Newton iteration will be used in both density arguments.

\begin{lemma}[Quadratic refinement]\label{lem:newton}
Let $T_0$ be a commutative ring containing a regular element (nonzerodivisor) $t$, and set $T = T_0[1/t]$, viewing $T_0$ as a subring of $T$. Let $\psi \in T[y_0]$ be a quadratic polynomial with leading coefficient $\alpha_0 \in T$ and a root $\theta \in T_0$. Suppose there exist $\theta_0 \in T_0$ and $\rho \in T$ such that
\[
  \alpha_0 \rho \in T_0, \qquad
  \theta_0 - \theta \in \sqrt{t T_0}, \qquad
  1 - \rho \psi'(\theta) \in \sqrt{t T_0}.
\]
Define $\theta_{r+1} = \theta_r - \rho \psi(\theta_r)$ for $r \ge 0$. Then $\theta_r \in T_0$ for all $r$, and for every integer $m \ge 1$ there exists $r \ge 0$ such that $\theta_r - \theta \in t^m T_0$.
\end{lemma}

\begin{proof}
Set $\varepsilon_r = \theta_r - \theta$. Expanding $\psi(\theta + \varepsilon_r) = \psi'(\theta)\varepsilon_r + \alpha_0 \varepsilon_r^2$ gives
\[
  \varepsilon_{r+1} = \bigl(1 - \rho \psi'(\theta)\bigr)\varepsilon_r - (\alpha_0 \rho)\varepsilon_r^2.
\]
Let $I \subseteq T_0$ be the ideal generated by $\varepsilon_0$ and $1 - \rho \psi'(\theta)$. Since $\alpha_0 \rho \in T_0$, induction on $r$ shows $\varepsilon_r \in I^{r+1}$ for every $r \ge 0$. Because both generators of $I$ lie in $\sqrt{t T_0}$, there exists $s \ge 1$ such that $I^s \subseteq t T_0$, whence $\varepsilon_{ms - 1} \in I^{ms} \subseteq t^m T_0$ for every $m \ge 1$.
\end{proof}

Write $N(1) = T(d_1, a_1, w_1)$. The next proposition shows that $N(1)$ together with $Z$---or a sufficiently small perturbation of $Z$ in $L$---densely generates $L$.

\begin{proposition}[Input density]\label{prop:input-density}
Let $S_{\mathrm{in}} \subseteq L$ be the closure in the $t$-adic topology on $L$ of the $K$-subalgebra generated by $d_1, a_1, w_1, Z$. Then $S_{\mathrm{in}} = L$. Moreover, the same conclusion holds if $Z$ is replaced by $Z + \delta_Z$ for all sufficiently $t$-adically small $\delta_Z \in L$.
\end{proposition}

\begin{proof}
\emph{Step 1: Closure under $1 + A$ and reduction to $L / \tilde{d}_1 L$.}
Using $B = T(Z, X, V)$, $M = T(H, V, J)$, and $[B, M] = T(1 - 2V, 2Z, 2H)$ (checked from~\eqref{eq:basic-ids}: $2ZV - 2XH = 2Z$, $2VH - 2ZJ = 2H$, and $ZH - HZ + XJ - V^2 = 1 - 2V$), expanding $N(1) = (1 + A)B - b^2 M + b[B, M]$ gives
\begin{align}
  a_1 &= (1 + A) X + 2bZ - b^2 V, \notag\\
  d_1 &= (1 + A) Z - b(2V - 1) - b^2 H, \label{eq:N1-entries}\\
  w_1 &= (1 + A) V + 2bH - b^2 J. \notag
\end{align}
Whenever $\phi \in L$ satisfies $(1 + A)\phi \in S_{\mathrm{in}}$, we automatically have $\phi \in S_{\mathrm{in}}$: the finite partial sums $\sum_{r=0}^{m-1} (-A)^r (1 + A)\phi = \bigl(1 - (-A)^m\bigr)\phi$ belong to $S_{\mathrm{in}}$ and converge $t$-adically to $\phi$ in $L$ (as $A = t^{(n-j)/2} \in t L_0$), while $S_{\mathrm{in}}$ is closed in $L$. Applying this closure property to the first equation of~\eqref{eq:N1-entries} shows that once $V \in S_{\mathrm{in}}$, the three equations~\eqref{eq:N1-entries} recover $X$, $H$, and $J$ in turn. Since $V = \bigl((1 + A)X + 2bZ - a_1\bigr)/b^2$, we already have $L = S_{\mathrm{in}}[X]$.

Set $\tilde{d}_1 = d_1 - b$ and $\tilde{a}_1 = a_1 + b^2$, both in $S_{\mathrm{in}}$. Multiplying $d_1 - b$ by $X$ and $a_1 + b^2$ by $Z$, and substituting $XV = -Z^2$ and $XH = Z(V - 1)$, yields
\[
  \tilde{d}_1 X = (1 + A)XZ + 2b Z^2 - b^2 Z(V - 1) = \tilde{a}_1 Z.
\]
Similarly, multiplying the first line of~\eqref{eq:N1-entries} by $X$ and substituting $XV = -Z^2$ gives
\[
  (1 + A) X^2 + (2bZ - a_1) X + b^2 Z^2 = 0.
\]
We show by induction on $r \ge 1$ that $\tilde{d}_1 X^r \in S_{\mathrm{in}}$. The base case $r = 1$ is $\tilde{d}_1 X = \tilde{a}_1 Z \in S_{\mathrm{in}}$. For $r \ge 2$, multiplying the quadratic relation by $\tilde{d}_1 X^{r-2}$ expresses $(1 + A)\tilde{d}_1 X^r$ in terms of $\tilde{d}_1 X^{r-1}$ and $\tilde{d}_1 X^{r-2}$, so the closure property for $1 + A$ gives $\tilde{d}_1 X^r \in S_{\mathrm{in}}$. Since $L = S_{\mathrm{in}}[X]$, we get $\tilde{d}_1 L \subseteq S_{\mathrm{in}}$, reducing the problem to $L / \tilde{d}_1 L$.

\emph{Step 2: Quadratic equation in $T_{\mathrm{in}}$ and Newton refinement.}
Let $T_{\mathrm{in}}$ denote the image of $L_0$ in $L / \tilde{d}_1 L$; since $t$ is invertible in $L / \tilde{d}_1 L$, it is regular in $T_{\mathrm{in}}$ and $L / \tilde{d}_1 L = T_{\mathrm{in}}[1/t]$. Modulo $\tilde{d}_1 L$, we have $d_1 = b$, so the second equation of~\eqref{eq:N1-entries} becomes
\[
  (1 + A) Z = b(2V + bH).
\]
Set $\omega = Z / b \in K[Z] \subseteq S_{\mathrm{in}}$. Multiplying $(1 + A)\omega = 2V + bH \in T_{\mathrm{in}}$ by $\sum_{r=0}^{m-1} (-A)^r$ gives $\bigl(1 - (-A)^m\bigr)\omega \in T_{\mathrm{in}}$, and choosing $m$ large enough puts $(-A)^m \omega \in T_{\mathrm{in}}$ (since $A = t^{(n-j)/2}$ and $b = t^{(n+j)/4}$). Thus $\omega \in T_{\mathrm{in}}$ and $(1 + A)\omega = 2V + bH$. Because $Z = b\omega$, the relation $ZH = V(1 - V)$ becomes $\omega(bH) = V - V^2$. Multiplying $bH = (1 + A)\omega - 2V$ by $\omega$ yields $\psi_{\mathrm{in}}(V) = 0$, where
\[
  \psi_{\mathrm{in}}(y_0) = y_0^2 - (1 + 2\omega) y_0 + (1 + A)\omega^2 \in T_{\mathrm{in}}[y_0].
\]

Reduce modulo $t T_{\mathrm{in}}$. Since $A, b \in t T_{\mathrm{in}}$, the equations $(1 + A)\omega = 2V + bH$ and $b\omega H = V(1 - V)$ reduce to $\omega \equiv 2V$ and $V^2 \equiv V \pmod{t T_{\mathrm{in}}}$. Thus $V$ is idempotent modulo $t T_{\mathrm{in}}$, the starting value $\theta_0 = \omega/2 \in T_{\mathrm{in}}$ satisfies $\theta_0 - V \in t T_{\mathrm{in}}$, and $\psi_{\mathrm{in}}'(V) = 2V - 1 - 2\omega \equiv -1 - 2V \pmod{t T_{\mathrm{in}}}$. The inverse of $-1 - 2V$ in $k[V]/(V^2 - V)$ is $-1 + \frac{2}{3} V \equiv -1 + \omega/3$; indeed, setting $\rho_{\mathrm{in}} = -1 + \omega/3 \in T_{\mathrm{in}}$ gives
\[
  \rho_{\mathrm{in}} \psi_{\mathrm{in}}'(V) \equiv \Bigl(-1 + \tfrac{2}{3} V\Bigr)(-1 - 2V) = 1 + \tfrac{4}{3}(V - V^2) \equiv 1 \pmod{t T_{\mathrm{in}}}.
\]
Lemma~\ref{lem:newton} therefore applies to $\psi_{\mathrm{in}}$ over $T_{\mathrm{in}}$ with $\alpha_0 = 1$, $\theta_0 = \omega/2$, and $\rho = \rho_{\mathrm{in}}$. Each Newton iterate $\theta_r$ is given by a fixed $K$-polynomial in $\omega$, hence lifts to an element $\widetilde{\theta}_r \in S_{\mathrm{in}}$. For every $m \ge 1$, choosing $r$ with $\theta_r - V \in t^m T_{\mathrm{in}}$ means $\widetilde{\theta}_r - V \in t^m L_0 + \tilde{d}_1 L$. Since $\tilde{d}_1 L \subseteq S_{\mathrm{in}}$, subtracting the $\tilde{d}_1 L$-component produces an element of $S_{\mathrm{in}} \cap (V + t^m L_0)$. As $m$ is arbitrary and $S_{\mathrm{in}}$ is closed in $L$, we conclude that $V \in S_{\mathrm{in}}$, and hence $S_{\mathrm{in}} = L$.

\emph{Step 3: Stability under small perturbations of $Z$.}
Choose five fixed $K$-polynomials in $(d_1, a_1, w_1, Z)$ approximating the generators $X, Z, V, H, J$ of $L_0$ modulo $t L_0$. By continuity, replacing $Z$ by $Z + \delta_Z$ with $\delta_Z \in t^m L_0$ for $m$ sufficiently large preserves all five approximations modulo $t L_0$; in particular, the five perturbed evaluations still lie in $L_0$. Applying Lemma~\ref{lem:saturation}(1) to the $k[t]$-subalgebra of $L_0$ they generate shows that it surjects onto $L_0 / t^i L_0$ for every $i \ge 1$, so the closed $K$-subalgebra generated by $d_1, a_1, w_1, Z + \delta_Z$ contains $L_0[1/t] = L$.
\end{proof}

\subsection{First-order perturbation: encoding \texorpdfstring{$Y$}{Y} in the symplectic pairing}\label{subsec:first-var}

Let $\mu = t^i$ ($i \ge 1$) be a small parameter (see Table~\ref{tab:glossary} for a summary of the symbols introduced across Sections~\ref{sec:perturbations}--\ref{sec:recovery}), and consider perturbed scalars
\[
  P_\mu = X + \mu \xi_1 + \mu^2 \xi_2, \qquad
  Q_\mu = Z + \mu \zeta_1 + \mu^2 \zeta_2,
\]
where $\xi_1 = Y/b^2 + \xi_0$ and $\xi_0, \zeta_1, \xi_2, \zeta_2 \in L$ are independent of $\mu$. Set $v_\mu = (P_\mu, -Q_\mu)^{\mathsf T}$ and form the shifted symplectic pairing
\begin{equation}\label{eq:Phi-def}
  \Phi_\mu = v_\mu^{\mathsf T} \Omega N(1) v_\mu + b^2 P_\mu
           = w_1 P_\mu^2 + 2 d_1 P_\mu Q_\mu - a_1 Q_\mu^2 + b^2 P_\mu,
\end{equation}
where the shift $+b^2 P_\mu$ is chosen so that $\Phi_\mu$ vanishes at $\mu = 0$ (ensuring that $\lambda_\mu = -\Phi_\mu/(b\mu)$ below is a polynomial in $\D[\mu]$). Viewing each polynomial in $\mu$ as $\phi_\mu = \phi_0 + \mu \dot{\phi} + \cdots$, we write $\phi_0 = \phi_\mu|_{\mu=0}$ for its constant term and $\dot{\phi} = \frac{d}{d\mu}\phi_\mu|_{\mu=0}$ for its linear coefficient. Define the two elements of $L$
\[
  \alpha_1 = b^2(2V - 1) - 2bZ, \qquad \alpha_2 = 2bX + 2b^2 Z.
\]
Because $\alpha_1 / b^2 = 1 + 2(V - 1) - 2Z/b$ agrees with $1$ modulo $(Z, V - 1)L$, the difference $Y(1 - \alpha_1/b^2)$ cancels the pole of $Y$ and lands in $L$, which motivates the ansatz $\xi_1 = Y/b^2 + \xi_0$.

\begin{lemma}[First-order perturbation and first transvection]\label{lem:first-pert}
For all choices of $\xi_0, \zeta_1, \xi_2, \zeta_2 \in L$, we have $\Phi_0 = 0$ and $\dot{\Phi} = \alpha_1 \xi_1 + \alpha_2 \zeta_1$, and the ideal generated by $\alpha_1, \alpha_2$ equals the whole ring: $(\alpha_1, \alpha_2)L = L$. Consequently, there exist fixed elements $\xi_0, \zeta_1 \in L$ (independent of $\xi_2, \zeta_2$) such that $\dot{\Phi} = Y$, and then $\lambda_\mu = -\Phi_\mu / (b\mu)$ belongs to $\D[\mu]$. With $\xi_0, \zeta_1$ so fixed, for every choice of $\xi_2, \zeta_2 \in L$ and all sufficiently large $i$ (with $\mu = t^i$):
\begin{enumerate}
\item The frame $\bigl(N(1), P_\mu, Q_\mu\bigr)$ is attainable for $\delta = t^n$.
\item Conjugating $N(1)$ by the symplectic transvection $I + \lambda_\mu \Lambda(v_\mu)$ produces an attainable frame $(N_\mu, P_\mu, Q_\mu)$ for $\delta = t^n$, where $N_\mu = T(d_\mu, a_\mu, w_\mu)$ has entries in $\D[\mu]$ and converges to $N(V)$ as $\mu \to 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Using~\eqref{eq:N1-entries} and~\eqref{eq:basic-ids}, we expand the constant term and linear coefficient of $\Phi_\mu$. Write $v_1 = (X, -Z)^{\mathsf T}$, so that $v_1^{\mathsf T} \Omega = (Z, X)$. Because $X V = -Z^2$, direct multiplication gives
\[
  B v_1 = \Mat{Z}{X}{V}{-Z}\col{X}{-Z} = 0, \qquad
  v_1^{\mathsf T} \Omega B = (Z, X)\Mat{Z}{X}{V}{-Z} = 0,
\]
whence $v_1^{\mathsf T} \Omega B v_1 = 0$ and $v_1^{\mathsf T} \Omega [B, M] v_1 = 0$. Meanwhile, using $H X = Z(V - 1)$, $J X = (V - 1)^2$, and $H Z = V(1 - V)$, we find
\[
  M v_1 = \Mat{H}{V}{J}{-H}\col{X}{-Z} = \col{HX - VZ}{JX + HZ} = \col{-Z}{1 - V},
\]
so $v_1^{\mathsf T} \Omega M v_1 = (Z, X)\col{-Z}{1 - V} = -Z^2 + X - XV = X$. Consequently, $v_1^{\mathsf T} \Omega N(1) v_1 = -b^2 v_1^{\mathsf T} \Omega M v_1 = -b^2 X$, and therefore $\Phi_0 = -b^2 X + b^2 X = 0$.

Similarly, differentiating~\eqref{eq:Phi-def} at $\mu = 0$ gives $\dot{\Phi} = \alpha_1' \xi_1 + \alpha_2' \zeta_1$, where $\alpha_1' = 2 w_1 X + 2 d_1 Z + b^2$ and $\alpha_2' = 2 d_1 X - 2 a_1 Z$. Substituting~\eqref{eq:N1-entries} and simplifying with~\eqref{eq:basic-ids} ($XV = -Z^2$, $HX = Z(V - 1)$, $JX = (V - 1)^2$, and $HZ = V(1 - V)$) gives
\begin{align*}
  w_1 X + d_1 Z &= (1 + A)(VX + Z^2) + b\bigl(2HX - (2V - 1)Z\bigr) - b^2(JX + HZ) = b^2(V - 1) - bZ,\\
  d_1 X - a_1 Z &= (1 + A)(ZX - XZ) - b\bigl((2V - 1)X + 2Z^2\bigr) + b^2(VZ - HX) = bX + b^2 Z,
\end{align*}
showing that $\alpha_1' = \alpha_1$ and $\alpha_2' = \alpha_2$. To verify $(\alpha_1, \alpha_2)L = L$, compute using $XV = -Z^2$:
\[
  \alpha_1 X + \alpha_2 Z = b^2(2VX - X) - 2bXZ + 2bXZ + 2b^2 Z^2 = -b^2 X,
\]
so $X \in (\alpha_1, \alpha_2)L$. From $\alpha_2 = 2bX + 2b^2 Z$ we get $Z \in (\alpha_1, \alpha_2)L$, and from $\alpha_1$ we get $2V - 1 \in (\alpha_1, \alpha_2)L$. Finally, since $XJ = (V - 1)^2$, the identity
\[
  1 = 2(2V - 1) - (2V - 1)^2 + 4 X J
\]
shows that $1 \in (\alpha_1, \alpha_2)L$.

Substituting $\xi_1 = Y/b^2 + \xi_0$ gives $\dot{\Phi} - Y = \alpha_1 \xi_0 + \alpha_2 \zeta_1 - Y(1 - \alpha_1/b^2)$. Expanding
\[
  Y\Bigl(1 - \frac{\alpha_1}{b^2}\Bigr) = Y\Bigl(2(1 - V) + \frac{2Z}{b}\Bigr) = -2 X Y^2 + \frac{2 Z Y}{b} = -2 J + \frac{2 H}{b} \in L,
\]
and using $(\alpha_1, \alpha_2)L = L$, we fix $\xi_0, \zeta_1 \in L$ solving $\alpha_1 \xi_0 + \alpha_2 \zeta_1 = -2J + 2H/b$. Then $\dot{\Phi} = Y$, and since $\Phi_0 = 0$, the quotient $\lambda_\mu = -\Phi_\mu/(b\mu)$ lies in $\D[\mu]$.

For~(1), fix $\xi_2, \zeta_2 \in L$. Starting from the attainable frame $\bigl(N(1), Y, 0\bigr)$ of Proposition~\ref{prop:endpoints}(1), shift the second scalar coordinate from $0$ to $Q_\mu \in L$ (since $N(1) \equiv B \pmod t$, its entries together with $Y$ generate a dense $K$-subalgebra of $\D$). Next, rescale the first scalar $Y$ by $\mu / b^2 \in K^\times$ to reach $(N(1), \mu Y/b^2, Q_\mu)$. For all sufficiently large $i$, the scalar $Q_\mu = Z + \mu \zeta_1 + \mu^2 \zeta_2$ is an arbitrarily $t$-adically small perturbation of $Z$ in $L$, so Proposition~\ref{prop:input-density} and Lemma~\ref{lem:moves}(1) allow us to add $X + \mu \xi_0 + \mu^2 \xi_2 \in L$ to the first scalar, yielding $\bigl(N(1), P_\mu, Q_\mu\bigr)$.

For~(2), negate the second scalar $Q_\mu \mapsto -Q_\mu$ using Lemma~\ref{lem:moves}(1) so that the scalar column equals $v_\mu = (P_\mu, -Q_\mu)^{\mathsf T}$. Since $\Phi_\mu$ is a $K$-polynomial in $v_\mu$ and the invariant pairing $v_\mu^{\mathsf T} \Omega N(1) v_\mu$, conjugation by $I + \lambda_\mu \Lambda(v_\mu)$ with $\lambda_\mu = -\Phi_\mu / (b\mu)$ is permissible by Lemma~\ref{lem:moves}(3); negating the second scalar back restores $(N_\mu, P_\mu, Q_\mu)$. As $\mu \to 0$, we have $v_\mu \to v_1$ and $\lambda_\mu \to -\dot{\Phi}/b = -Y/b$, so $N_\mu \to \bigl(I - (Y/b)\Lambda(v_1)\bigr) N(1) \bigl(I + (Y/b)\Lambda(v_1)\bigr) = N(V)$.
\end{proof}

\subsection{Second-order perturbation: recovering the shear \texorpdfstring{$f$}{f}}\label{subsec:second-var}

At this stage, $\xi_0, \zeta_1 \in L$ are fixed so that $\dot{\Phi} = Y$, and for every choice of $\xi_2, \zeta_2 \in L$ we have an attainable frame $(N_\mu, P_\mu, Q_\mu)$ with $N_\mu = T(d_\mu, a_\mu, w_\mu) \to N(V)$. To execute the lower shear $G_\mu = E_{21}(f_\mu)$, the shear parameter $f_\mu$ must depend solely on the $E_{21}$-invariant triple $(a_\mu, P_\mu, Q_\mu)$ while converging to $f = (Z - 2b)V / b^2$. By Lemma~\ref{lem:obstructions}(2), no $K$-polynomial in $(a_V, X, Z)$ can approximate $f$ directly; we therefore construct a second vanishing invariant $\Delta_\mu \in K[a_\mu, P_\mu, Q_\mu]$ and extract $f$ from its difference quotient $\Delta_\mu / \mu \to \dot{\Delta}$.

Eliminating $V$ from $a_V = AX - (Z - b)^2 V$ via $XV = -Z^2$ yields the vanishing relation $X a_V - A X^2 - Z^2(Z - b)^2 = 0$. Perturbing $(a_V, X, Z)$ to $(a_\mu, P_\mu, Q_\mu)$ defines $\Delta_\mu$, and completing the square with the symplectic pairing $\Phi_\mu$ produces an auxiliary expression $\Theta_\mu$ (from the first entry of $N_\mu v_\mu$):
\begin{equation}\label{eq:Delta-Theta}
  \Delta_\mu = P_\mu a_\mu - A P_\mu^2 - Q_\mu^2 (Q_\mu - b)^2, \qquad
  \Theta_\mu = P_\mu d_\mu - a_\mu Q_\mu + b Q_\mu (Q_\mu - b),
\end{equation}
both in $\D[\mu]$. The table below summarizes the three vanishing perturbations used across Section~\ref{sec:perturbations}:
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Algebraic role & At $\mu = 0$ & Role of first variation \\
\midrule
$\Phi_\mu$~\eqref{eq:Phi-def} & Shifted pairing $v_\mu^{\mathsf T}\Omega N(1)v_\mu + b^2 P_\mu$ & $0$ & $\dot{\Phi} = Y$ sets $(\xi_0, \zeta_1)$ and $\lambda_\mu \to -Y/b$ \\
$\Theta_\mu$~\eqref{eq:Delta-Theta} & Shifted first entry of $N_\mu v_\mu$ & $0$ & Transmits $(\xi_2, \zeta_2)$ from $\dot{\lambda}$ to $\dot{\Delta}$ \\
$\Delta_\mu$~\eqref{eq:Delta-Theta} & $E_{21}$-invariant in $(a_\mu, P_\mu, Q_\mu)$ & $0$ & $\dot{\Delta}$ supplies $f$ via $\Delta_\mu / \mu$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Exact coupling and first variation of $\Delta_\mu$]\label{lem:delta-ident}
With $\xi_0, \zeta_1 \in L$ fixed as in Lemma~\ref{lem:first-pert}, the following hold for all $\xi_2, \zeta_2 \in L$:
\begin{enumerate}
\item $\Delta_0 = \Theta_0 = 0$ (so $\Delta_\mu / \mu \in \D[\mu]$), and there is an exact algebraic identity
\begin{equation}\label{eq:R-square}
  b^2 \Delta_\mu = a_\mu \Phi_\mu + \Theta_\mu \bigl(\Theta_\mu - 2b Q_\mu (Q_\mu - b)\bigr).
\end{equation}
\item The linear $\mu$-coefficient $\dot{\Delta}$ takes the form
\begin{equation}\label{eq:dot-Delta}
  \dot{\Delta} = \frac{A(V - 1)}{b^2} + (Z - b) h_0 - 2 X^2 Z (Z - b)(\alpha_1 \xi_2 + \alpha_2 \zeta_2),
\end{equation}
where $h_0 = \widetilde{h}_0(X, Z, V, Y)$ for a fixed formal polynomial $\widetilde{h}_0 \in K[T_1, T_2, T_3, T_4]$ independent of $\xi_2$ and $\zeta_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $\mu = 0$, recall $a_V = AX - (Z - b)^2 V$, so $X a_V - A X^2 = -(Z - b)^2 XV = Z^2(Z - b)^2$, giving $\Delta_0 = 0$. Similarly, from~\eqref{eq:path} at $s = V$ we have $d_V = (A + V^2)Z - b^2 H + bV(1 - 2V)$; using $XV = -Z^2$ (so $V^2 XZ = -Z^3 V$ and $-2bV^2 X = 2b Z^2 V$) and $XH = Z(V - 1)$ gives
\begin{align*}
  X d_V - a_V Z
  &= \bigl[(A + V^2)XZ - b^2 XH + bVX - 2bV^2 X\bigr]
   - \bigl[AXZ - Z^3 V + 2b Z^2 V - b^2 ZV\bigr] \\
  &= -b^2 Z(V - 1) + bVX + b^2 ZV = bVX + b^2 Z = -bZ(Z - b),
\end{align*}
whence $\Theta_0 = 0$.

For~\eqref{eq:R-square}, since symplectic transvections preserve the pairing $v_\mu^{\mathsf T} \Omega N v_\mu$, we still have $\Phi_\mu = w_\mu P_\mu^2 + 2 d_\mu P_\mu Q_\mu - a_\mu Q_\mu^2 + b^2 P_\mu$. Completing the square eliminates the cross terms $2 d_\mu a_\mu P_\mu Q_\mu$ and $-a_\mu^2 Q_\mu^2$:
\[
  a_\mu \Phi_\mu + (P_\mu d_\mu - a_\mu Q_\mu)^2 = (d_\mu^2 + a_\mu w_\mu) P_\mu^2 + b^2 P_\mu a_\mu = -A b^2 P_\mu^2 + b^2 P_\mu a_\mu,
\]
because $N_\mu \in \Quad_{Ab^2}$. Subtracting $b^2 Q_\mu^2(Q_\mu - b)^2$ and substituting $P_\mu d_\mu - a_\mu Q_\mu = \Theta_\mu - b Q_\mu(Q_\mu - b)$ produces~\eqref{eq:R-square}.

(2) Differentiating~\eqref{eq:R-square} at $\mu = 0$ (using $\Phi_0 = \Theta_0 = 0$ and $\dot{\Phi} = Y$) yields
\begin{equation}\label{eq:b2-dot-Delta}
  b^2 \dot{\Delta} = a_V Y - 2 b Z (Z - b) \dot{\Theta}.
\end{equation}
Notice that $P_\mu d_\mu - a_\mu Q_\mu$ is the first entry of the column vector $N_\mu v_\mu$. Because $\Lambda(v_\mu) v_\mu = 0$ and $\Lambda(v_\mu) N(1) v_\mu = (v_\mu^{\mathsf T} \Omega N(1) v_\mu) v_\mu = (\Phi_\mu - b^2 P_\mu) v_\mu$, we obtain
\[
  N_\mu v_\mu = \bigl(I + \lambda_\mu \Lambda(v_\mu)\bigr) N(1) v_\mu = N(1) v_\mu + \lambda_\mu (\Phi_\mu - b^2 P_\mu) v_\mu,
\]
whose first entry gives
\[
  \Theta_\mu = P_\mu d_1 - a_1 Q_\mu + \lambda_\mu P_\mu (\Phi_\mu - b^2 P_\mu) + b Q_\mu(Q_\mu - b).
\]
The parameters $\xi_2, \zeta_2$ enter $P_\mu$ and $Q_\mu$ only at order $\mu^2$. Hence their contribution to $\dot{\Theta}$ comes solely from $\dot{\lambda}$, which multiplies the constant term $X(\Phi_0 - b^2 X) = -b^2 X^2$ of $P_\mu(\Phi_\mu - b^2 P_\mu)$.

Varying $(\xi_2, \zeta_2)$ shifts the $\mu^2$-coefficient of $\Phi_\mu$ by $\alpha_1 \xi_2 + \alpha_2 \zeta_2$. Because $\lambda_\mu = -\Phi_\mu / (b\mu)$, the corresponding shift in $\dot{\lambda}$ is
\[
  -\frac{\alpha_1 \xi_2 + \alpha_2 \zeta_2}{b},
\]
which shifts $\dot{\Theta}$ by $\bigl(-(\alpha_1 \xi_2 + \alpha_2 \zeta_2)/b\bigr)(-b^2 X^2) = b X^2 (\alpha_1 \xi_2 + \alpha_2 \zeta_2)$. All remaining terms in $\dot{\Theta}$ are $K$-polynomials in $X, Z, V, H = ZY, J = XY^2, Y$, and hence come from evaluating a fixed formal polynomial in $K[T_1, T_2, T_3, T_4]$ at $(X, Z, V, Y)$. Substituting $a_V Y = AXY - (Z - b)^2 VY = A(V - 1) - (Z - b)^2 VY$ into~\eqref{eq:b2-dot-Delta} and dividing by $b^2$ yields~\eqref{eq:dot-Delta} with
\[
  h_0 = -\frac{(Z - b) V Y + 2 b Z\,\dot{\Theta}|_{\xi_2 = \zeta_2 = 0}}{b^2}. \qedhere
\]
\end{proof}

By Lemma~\ref{lem:obstructions}(2), the obstruction to approximating $V$ and $f$ in $K[a_V, X, Z]$ is localized at $Z = b$, where $g = (Z - b)^2/b^2$ vanishes. In the next proposition we resolve this obstruction in three steps: a scalar multiple $\kappa Z^{e_0} \dot{\Delta}$ cancels the value of $V$ at $Z = b$ and factors out $(Z - b)$; a truncated inverse of $(1 - Z/b)^2$ matches the quotient modulo $Z^{e_0 + 5}$; and the remaining error is absorbed into $(\xi_2, \zeta_2)$ via~\eqref{eq:dot-Delta}. This completes Stage~3 of Table~\ref{tab:roadmap}.

\begin{proposition}[Second-order perturbation and sheared output frame]\label{prop:sheared-output}
There exist an integer $e_0 \ge 10$, a formal polynomial $\widetilde{f} \in K[T_1, T_2, T_3]$, a unit $\kappa \in K^\times$, and elements $\xi_2, \zeta_2 \in L$ such that:
\begin{enumerate}
\item $f = \widetilde{f}(a_V, X, Z) + \kappa Z^{e_0} \dot{\Delta}$, so that the polynomial shear parameter
\[
  f_\mu = \widetilde{f}(a_\mu, P_\mu, Q_\mu) + \kappa Q_\mu^{e_0} \frac{\Delta_\mu}{\mu} \in \D[\mu]
\]
converges to $f$ as $\mu \to 0$.
\item Executing the lower shear $G_\mu = E_{21}(f_\mu)$, replacing $(P_\mu, Q_\mu)$ by $(Q_\mu, \eta_\mu)$ with $\eta_\mu = (A P_\mu - a_\mu)/b^2$, conjugating by $I - \Lambda\bigl((Q_\mu, \eta_\mu)^{\mathsf T}\bigr)/b$, and dividing the matrix by $A$ produces, for all sufficiently large $i$, an attainable frame
\[
  \bigl(T(D_\mu, U_\mu, W_\mu),\, Q_\mu,\, \eta_\mu\bigr)
\]
for parameter $\delta = c = t^j$, whose entries belong to $\D[\mu]$. As $\mu \to 0$, this frame converges to $\bigl(T(D, U, W), Z, \eta\bigr)$, where $T(D, U, W) = G(B - cM)G^{-1}$ has entries
\begin{equation}\label{eq:DU-formulas}
  U = X - c V, \qquad D = Z - c H - f U.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) We construct $e_0$, $\kappa$, $\widetilde{f}$, and $(\xi_2, \zeta_2)$ in three steps.

\emph{Step 1: Eliminating $Y$ and cancelling $V$ at $Z = b$.}
Recall from~\eqref{eq:basic-ids} that $Z^2 Y = V(1 - V)$, so multiplying a formal polynomial in $K[T_1, T_2, T_3, T_4]$ evaluated at $(X, Z, V, Y)$ by $Z^{2 d_Y}$ (where $d_Y$ is its $T_4$-degree) eliminates $Y$. Let $\widetilde{h}_0 \in K[T_1, T_2, T_3, T_4]$ be the formal representative of $h_0$ from Lemma~\ref{lem:delta-ident}(2), and choose an integer $e_0 \ge \max(10, 2 \deg_{T_4} \widetilde{h}_0)$. Then $Z^{e_0} h_0 \in K[X, Z, V]$; the extra bound $e_0 \ge 10$ also clears the powers of $Z$ in the denominators of $\Delta_\mu/\mu$ and its $\mu$-derivative in Lemma~\ref{lem:control}. Because the obstruction of Lemma~\ref{lem:obstructions}(2) occurs at $Z = b$, we set
\[
  \kappa = -\frac{b^{1-e_0}}{A} \in K^\times.
\]
Writing $Z^{e_0} = b^{e_0} + (Z - b)\sum_{r=0}^{e_0 - 1} b^{e_0 - 1 - r} Z^r$ and $Z - 2b = (Z - b) - b$, we evaluate $f - \kappa Z^{e_0} \dot{\Delta}$ at $\xi_2 = \zeta_2 = 0$:
\[
  f - \kappa Z^{e_0} \dot{\Delta}\big|_{\xi_2 = \zeta_2 = 0}
  = \frac{(Z - 2b)V}{b^2} + \frac{b^{1-e_0} Z^{e_0}}{b^2}(V - 1) - \kappa (Z - b)(Z^{e_0} h_0)
  = -\frac{1}{b} + (Z - b) h_1,
\]
where $h_1 = \widetilde{h}_1(X, Z, V)$ for a formal polynomial $\widetilde{h}_1 \in K[T_1, T_2, T_3]$.

\emph{Step 2: Truncating $V$ modulo $Z^{e_0 + 5}$.}
Recall that $\eta = (1 - Z/b)^2 V = (AX - a_V)/b^2$, and note the truncated inverse
\[
  (1 - Z/b)^2 \sum_{r=0}^{e_0 + 4} (r + 1) (Z/b)^r \equiv 1 \pmod{Z^{e_0 + 5}}.
\]
Accordingly, the formal polynomial $V_{\mathrm{tr}}(T_1, T_2, T_3) = \frac{A T_2 - T_1}{b^2} \sum_{r=0}^{e_0 + 4} (r + 1)(T_3/b)^r \in K[T_1, T_2, T_3]$ satisfies $V - V_{\mathrm{tr}}(a_V, X, Z) \in Z^{e_0 + 5} K[Z, V]$. Define $\widetilde{f}_1(T_1, T_2, T_3) = \widetilde{h}_1\bigl(T_2, T_3, V_{\mathrm{tr}}(T_1, T_2, T_3)\bigr)$ and $\widetilde{f}(T_1, T_2, T_3) = -1/b + (T_3 - b) \widetilde{f}_1(T_1, T_2, T_3)$ in $K[T_1, T_2, T_3]$. Then $h_1 - \widetilde{f}_1(a_V, X, Z) = Z^{e_0 + 5} h_2$ for some $h_2 \in K[X, Z, V]$, whence
\[
  f - \kappa Z^{e_0} \dot{\Delta}\big|_{\xi_2 = \zeta_2 = 0} - \widetilde{f}(a_V, X, Z) = (Z - b) Z^{e_0 + 5} h_2.
\]

\emph{Step 3: Absorbing the remainder into $(\xi_2, \zeta_2)$.}
Since $Z^4 = (-XV)^2 = X^2 V^2$, we have $Z^{e_0 + 5} = X^2 Z^{e_0 + 1} V^2$. Restoring the $(\xi_2, \zeta_2)$-term from~\eqref{eq:dot-Delta} therefore gives
\[
  f - \kappa Z^{e_0} \dot{\Delta} - \widetilde{f}(a_V, X, Z)
  = (Z - b) X^2 Z^{e_0 + 1} \bigl(V^2 h_2 + 2\kappa(\alpha_1 \xi_2 + \alpha_2 \zeta_2)\bigr).
\]
Since $(\alpha_1, \alpha_2)L = L$ by Lemma~\ref{lem:first-pert}, we fix $\xi_2, \zeta_2 \in L$ solving $\alpha_1 \xi_2 + \alpha_2 \zeta_2 = -V^2 h_2 / (2\kappa)$. Then $f = \widetilde{f}(a_V, X, Z) + \kappa Z^{e_0} \dot{\Delta}$, so $f_\mu \to f$ as $\mu \to 0$.

(2) Start from the attainable frame $(N_\mu, P_\mu, Q_\mu)$ of Lemma~\ref{lem:first-pert}(2).
\begin{itemize}
\item Since $f_\mu$ is a $K$-polynomial in $(a_\mu, P_\mu, Q_\mu)$ and the lower shear $G_\mu = E_{21}(f_\mu)$ fixes $a_\mu$, conjugating $N_\mu$ by $G_\mu$ is permissible by Lemma~\ref{lem:moves}(2).
\item Replacing $P_\mu$ by $\eta_\mu = (A P_\mu - a_\mu)/b^2$ (rescaling by $A/b^2 \in K^\times$ and shifting by $-a_\mu/b^2$) and swapping the two scalars produces $\bigl(G_\mu N_\mu G_\mu^{-1},\, Q_\mu,\, \eta_\mu\bigr)$ by Lemma~\ref{lem:moves}(1).
\item Conjugating by the symplectic transvection $I - \Lambda\bigl((Q_\mu, \eta_\mu)^{\mathsf T}\bigr)/b$ is permissible by Lemma~\ref{lem:moves}(3), and dividing the matrix by $A \in K^\times$ changes the parameter from $t^n = A b^2 = A^2 c$ to $c$ by Lemma~\ref{lem:moves}(4).
\end{itemize}
As $\mu \to 0$, we have $N_\mu \to N(V)$, $G_\mu \to G$, and $(Q_\mu, \eta_\mu)^{\mathsf T} \to (Z, \eta)^{\mathsf T} = G v_2$. By the ideal transport of Section~\ref{subsec:strategy} and~\eqref{eq:equivariance}, the resulting matrix converges to
\[
  \frac{1}{A}\bigl(I - \Lambda(G v_2)/b\bigr) G N(V) G^{-1} \bigl(I + \Lambda(G v_2)/b\bigr)
  = \frac{1}{A} G N(0) G^{-1} = G(B - cM) G^{-1}.
\]
Expanding $B - cM = T(Z - cH, X - cV, V - cJ)$ and conjugating by $G = \smallmat{1}{0}{f}{1}$ yields~\eqref{eq:DU-formulas}.
\end{proof}

\section{Recovering the missing coordinate and proof of Theorem~\ref{thm:marked}}\label{sec:recovery}

Proposition~\ref{prop:sheared-output} produces a sequence of attainable frames $\bigl(T(D_\mu, U_\mu, W_\mu), Q_\mu, \eta_\mu\bigr)$ converging to $\bigl(G(B - cM)G^{-1}, Z, \eta\bigr)$. Although the coordinate $Y$ was eliminated along the way, it remains encoded in the first $\mu$-variation of $\eta_\mu$. Because $U = X - cV$, the shifted target
\[
  \widetilde{V}_\mu = V - \frac{U_\mu - U}{c} = \frac{X - U_\mu}{c}
\]
satisfies $c\widetilde{V}_\mu + U_\mu = X$ independently of $\mu$. Setting $g_\mu = (Q_\mu - b)^2/b^2$, this shift cancels the $\dot{U}/c$ contribution to $\dot{\eta}$ so that the $\mu$-coefficient of $\eta_\mu - g_\mu \widetilde{V}_\mu$ agrees with $A Y / b^4$ modulo $L$, while reducing the quadratic residual $c\widetilde{V}_\mu^2 + U_\mu \widetilde{V}_\mu + Q_\mu^2$ directly to $X\widetilde{V}_\mu + Q_\mu^2$. Our goal is to construct $K$-polynomials $\widetilde{V}_i^*$ and $\ell_i$ in $(D_\mu, U_\mu, W_\mu, Q_\mu)$ such that $\ell_i \to \ell \in L$ and
\[
  \frac{\widetilde{V}_i^* - \widetilde{V}_\mu}{\mu} \longrightarrow 0 \quad \text{in } \D,
  \qquad\text{so that}\qquad
  Y_i^* = \frac{b^4}{A}\left(\frac{\eta_\mu - g_\mu \widetilde{V}_i^*}{\mu} - \ell_i\right) \longrightarrow Y.
\]
Once $Y$ is recovered in the limit, undoing the shear $G$ reaches $(B - cM, Y, Z)$ and completes the proof of Theorem~\ref{thm:marked}.

\subsection{Output density and a B\'ezout relation}\label{subsec:output-density}

Set $E = c + g U \in L$. Substituting $X = U + cV$ from~\eqref{eq:DU-formulas} into $XV = -Z^2$ yields a quadratic equation for $V$, while multiplying $D = Z - cH - fU$ by $Z$ and using $Z^2 = -XV$, $ZH = V(1 - V)$, and $fZ = (g - 1)V$ yields a linear equation:
\[
  DZ = -XV - cV(1 - V) - (g - 1)UV = -(U + cV)V - cV + cV^2 - gUV + UV = -(c + gU)V = -EV.
\]
Thus $V$ satisfies the pair of relations
\begin{equation}\label{eq:outputeq}
  c V^2 + U V + Z^2 = 0, \qquad E V + D Z = 0.
\end{equation}

Let $S_{\mathrm{out}} \subseteq L$ denote the closure in the $t$-adic topology on $L$ of the $K$-subalgebra generated by $D, U, W, Z$. Our goal in this subsection is to prove $S_{\mathrm{out}} = L$ together with a B\'ezout relation for $E^2$ and $2cV + U$. The strategy mirrors that of Proposition~\ref{prop:input-density}: away from the locus $E = 0$, the element $V$ is recovered directly from $EV = -DZ$, so $E L \subseteq S_{\mathrm{out}}$ and the problem reduces to solving the quadratic $cV^2 + UV + Z^2 = 0$ in the quotient $L / E L$. In Proposition~\ref{prop:input-density}, the subring $T_{\mathrm{in}} \subset L / \tilde{d}_1 L$ reduced modulo $t$ to the single idempotent relation $V^2 \equiv V$ (where inverting $-1 - 2V$ required $\operatorname{char} k \neq 3$). Here, Lemma~\ref{lem:out-ext} shows that in the finite integral extension $T_{\mathrm{out}}$ of $\overline{L}_0$ in $L / E L$, the pair $(V, \sigma_0)$ takes at most three residue values over $t = 0$. We therefore construct an indicator polynomial $\chi$ for the class $(1, 0)$ and combine it with $\Gamma$ to approximate $V$ and $(2cV + U)^{-1}$ simultaneously (Lemma~\ref{lem:out-approx}), and then apply quadratic Newton refinement (Proposition~\ref{prop:output-density}).

\begin{lemma}[Reduction to $E = 0$ and an integral extension]\label{lem:out-ext}
We have $E L \subseteq S_{\mathrm{out}}$, and once $V \in S_{\mathrm{out}}$ we have $S_{\mathrm{out}} = L$. In the quotient $L / E L$ (where $g U = -c$), define
\[
  \sigma_0 = \frac{Z^2}{c}, \qquad \Gamma = A g, \qquad \tau_0 = V^2 + \sigma_0,
\]
let $\overline{L}_0$ be the image of $L_0$ in $L / E L$, and set $T_{\mathrm{out}} = \overline{L}_0[\sigma_0, \Gamma] \subseteq L / E L$. Then:
\begin{enumerate}
\item $g \tau_0 = V$, and $\Gamma, \tau_0$ satisfy the monic equations
\begin{align}
  (\Gamma - A - \sigma_0)^2 &= 4 A \sigma_0, \label{eq:Gamma-quad}\\
  \bigl[ A V - (A + \tau_0 - V^2) \tau_0 \bigr]^2 &= 4 A (\tau_0 - V^2) \tau_0^2. \label{eq:quartic}
\end{align}
\item $T_{\mathrm{out}}$ is integral over $\overline{L}_0$ and satisfies
\begin{equation}\label{eq:c4-bound}
  c^4 T_{\mathrm{out}} \subseteq \overline{L}_0.
\end{equation}
\item Modulo every prime ideal $\mathfrak{p}$ of $T_{\mathrm{out}}$ containing $t$, we have $Z \equiv 0$, $\Gamma \equiv \sigma_0$, and the pair $(V, \sigma_0)$ takes one of only three residue values:
\[
  (0, 0), \qquad (1, 0), \qquad \text{or} \qquad (1, -1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Adjoining $V$ to $S_{\mathrm{out}}$ recovers all of $L$: indeed $X = U + cV$, $f = (Z - 2b)V / b^2$, and undoing $G = E_{21}(f)$ on $T(D, U, W) = G(B - cM)G^{-1}$ recovers $B - cM = T(Z - cH, X - cV, V - cJ)$, hence $H$ and $J$. Because $c V^2 = -UV - Z^2$, we have $L = S_{\mathrm{out}} + S_{\mathrm{out}} V$. Since $EV = -DZ \in S_{\mathrm{out}}$, it follows that $E L \subseteq S_{\mathrm{out}}$.

(1) Dividing $cV^2 + UV + Z^2 = 0$ by $c$ gives $\tau_0 = -UV/c$, and multiplying by $g$ (using $gU = -c$ in $L/EL$) yields $g \tau_0 = V$. Since $Ac = b^2$, expanding $\Gamma = Ag = (Z - b)^2 / c = \sigma_0 + A - 2bZ/c$ gives~\eqref{eq:Gamma-quad}. Multiplying~\eqref{eq:Gamma-quad} by $\tau_0^2$ and then substituting $\Gamma \tau_0 = A g \tau_0 = A V$ and $\sigma_0 = \tau_0 - V^2$ (without dividing by $\tau_0$) yields the monic quartic~\eqref{eq:quartic}.

(2) By~\eqref{eq:quartic}, $\tau_0$ (and hence $\sigma_0 = \tau_0 - V^2$) is integral of degree at most $4$ over $\overline{L}_0$; by~\eqref{eq:Gamma-quad}, $\Gamma$ is integral of degree at most $2$ over $\overline{L}_0[\sigma_0]$. Therefore $T_{\mathrm{out}}$ is spanned over $\overline{L}_0$ by the monomials $\sigma_0^r \Gamma^s$ with $0 \le r \le 3$ and $0 \le s \le 1$. Since $c \sigma_0 = Z^2$ and $c \Gamma = (Z - b)^2$ lie in $\overline{L}_0$ and $r + s \le 4$, we obtain~\eqref{eq:c4-bound}.

(3) Let $\mathfrak{p}$ be a prime ideal of $T_{\mathrm{out}}$ containing $t$. Modulo $\mathfrak{p}$, both $A$ and $c$ vanish, so $Z^2 = c \sigma_0$ gives $Z \equiv 0$, $ZH = V(1 - V)$ gives $V(1 - V) \equiv 0$, \eqref{eq:Gamma-quad} gives $\Gamma \equiv \sigma_0$, and~\eqref{eq:quartic} gives $\tau_0^2(\tau_0 - V^2)^2 \equiv 0$, whence $\sigma_0(V^2 + \sigma_0) \equiv 0$. Checking the solutions to $V(1 - V) = 0$ and $\sigma_0(V^2 + \sigma_0) = 0$ in the integral domain $T_{\mathrm{out}}/\mathfrak{p}$ leaves only $(0, 0)$, $(1, 0)$, and $(1, -1)$.
\end{proof}

\begin{lemma}[Approximation of the distinguished root]\label{lem:out-approx}
Fix an integer $m_0 \ge 1$ large enough that $g c^{m_0} \in t T_{\mathrm{out}}$, and define in $L / E L$ the elements (all images of elements of $K[Z] \subseteq S_{\mathrm{out}}$):
\[
  \chi = g (1 + \sigma_0)^{2 m_0}, \qquad
  V_0 = \chi - \Gamma, \qquad
  \Upsilon = (2\chi - 1)(1 + \sigma_0)^{2 m_0} - \frac{A}{2}, \qquad
  \rho_{\mathrm{out}} = \frac{g \Upsilon}{c}.
\]
Then $\chi, V_0, \Upsilon, c\rho_{\mathrm{out}}, U\rho_{\mathrm{out}}$ all belong to $T_{\mathrm{out}}$, and both $V_0 - V$ and $1 - \rho_{\mathrm{out}}(2cV + U)$ belong to $\sqrt{t T_{\mathrm{out}}}$.
\end{lemma}

\begin{proof}
Because $g = (Z - b)^2 / b^2$ has finite pole order in $t$, an integer $m_0 \ge 1$ with $g c^{m_0} \in t T_{\mathrm{out}}$ exists. The design of these interpolation formulas is guided by Lemma~\ref{lem:out-ext}(3): $\chi$ serves as the indicator of the class $(1, 0)$ modulo every prime $\mathfrak{p}$ containing $t$, so $V_0 = \chi - \Gamma$ evaluates to $0, 1, 1$, matching $V$. Similarly, $(2\chi - 1)(1 + \sigma_0)^{2m_0}$ takes the values $-1, 1, 0$ (producing $U\rho_{\mathrm{out}} = -\Upsilon \equiv 1, -1, 0$), while the shift $-A/2$ in $\Upsilon$ vanishes modulo $\mathfrak{p}$ yet contributes $-Ag/2 = -\Gamma/2$ to $c\rho_{\mathrm{out}}$, adjusting its value on $(1, -1)$ to $1/2$.

\emph{Step 1: Membership in $T_{\mathrm{out}}$.}
Compare $(1 + \sigma_0)^{2 m_0}$ with $(1 - V^2)^{2 m_0}$. First, using the even exponent $2m_0$ so that $(1 - V)^{2m_0} = (XJ)^{m_0}$ (by $(1 - V)^2 = XJ$) together with $X = U + cV$, we write
\[
  g (1 - V^2)^{2 m_0} = (1 + V)^{2 m_0} J^{m_0} \cdot g(U + cV)^{m_0}.
\]
Expanding $(U + cV)^{m_0}$ yields $c^{m_0} V^{m_0}$ plus multiples of $U$; multiplying by $g$ sends $g c^{m_0}$ into $t T_{\mathrm{out}}$ and turns $gU$ into $-c \in t T_{\mathrm{out}}$, so $g(1 - V^2)^{2 m_0} \in t T_{\mathrm{out}}$. Second, $(1 + \sigma_0) - (1 - V^2) = \tau_0$ divides $(1 + \sigma_0)^{2 m_0} - (1 - V^2)^{2 m_0}$, and multiplying by $g$ replaces $\tau_0$ by $g\tau_0 = V$:
\[
  \chi - g (1 - V^2)^{2 m_0} = V \sum_{r=0}^{2 m_0 - 1} (1 + \sigma_0)^r (1 - V^2)^{2 m_0 - 1 - r} \in T_{\mathrm{out}}.
\]
Hence $\chi \in T_{\mathrm{out}}$, and therefore $V_0, \Upsilon, c \rho_{\mathrm{out}} = (2\chi - 1)\chi - \Gamma/2$, and $U \rho_{\mathrm{out}} = (gU)\Upsilon/c = -\Upsilon$ all belong to $T_{\mathrm{out}}$.

\emph{Step 2: Residues modulo $\mathfrak{p}$.}
Evaluating modulo every prime $\mathfrak{p}$ over $t$ (where $A \equiv 0$, $\Gamma \equiv \sigma_0$, and $2 m_0 - 1 \ge 1$) produces the following residue values:
\begin{center}
\small
\begin{tabular}{c@{\qquad}cccc}
\toprule
$(V, \sigma_0) \bmod \mathfrak{p}$ & $\chi$ & $V_0$ & $c \rho_{\mathrm{out}}$ & $U \rho_{\mathrm{out}}$ \\
\midrule
$(0, 0)$  & $0$ & $0$ & $0$   & $\phantom{-}1$ \\
$(1, 0)$  & $1$ & $1$ & $1$   & $-1$ \\
$(1, -1)$ & $0$ & $1$ & $1/2$ & $\phantom{-}0$ \\
\bottomrule
\end{tabular}
\end{center}
Inspecting all three rows confirms that $V_0 - V$ and $1 - \rho_{\mathrm{out}}(2cV + U) = 1 - 2V(c\rho_{\mathrm{out}}) - U\rho_{\mathrm{out}}$ vanish modulo every prime ideal of $T_{\mathrm{out}}$ containing $t$; hence both belong to $\sqrt{t T_{\mathrm{out}}}$.
\end{proof}

\begin{proposition}[Output density and B\'ezout relation]\label{prop:output-density}
We have $S_{\mathrm{out}} = L$. Moreover, there exist elements $\omega_E, \omega_C \in L$ such that
\begin{equation}\label{eq:bezout}
  \omega_E E^2 + \omega_C (2cV + U) \in 1 + t L_0.
\end{equation}
\end{proposition}

\begin{proof}
Set $\psi_{\mathrm{out}}(y_0) = c y_0^2 + U y_0 + Z^2 \in T_{\mathrm{out}}[y_0]$, which has root $V \in \overline{L}_0 \subseteq T_{\mathrm{out}}$ and derivative $\psi_{\mathrm{out}}'(V) = 2cV + U$. Since $t$ is invertible in $L / E L$, it is regular in the subring $T_{\mathrm{out}} \subseteq L / E L$. By Lemma~\ref{lem:out-approx}, we have $c \rho_{\mathrm{out}} \in T_{\mathrm{out}}$ and $V_0 - V, 1 - \rho_{\mathrm{out}}\psi_{\mathrm{out}}'(V) \in \sqrt{t T_{\mathrm{out}}}$, so Lemma~\ref{lem:newton} applies to $\psi_{\mathrm{out}}$ over $T_{\mathrm{out}}$ with starting value $\theta_0 = V_0$.

Because $V_0, \rho_{\mathrm{out}}$ are images of elements of $K[Z] \subseteq S_{\mathrm{out}}$ and $\psi_{\mathrm{out}}$ has coefficients in $K[U, Z] \subseteq S_{\mathrm{out}}$, each Newton iterate $\theta_r$ lifts naturally to an element $\widetilde{\theta}_r \in S_{\mathrm{out}}$. For every integer $m \ge 1$, choosing $r$ so that $\theta_r - V \in t^{m + 4j} T_{\mathrm{out}} = t^m c^4 T_{\mathrm{out}} \subseteq t^m \overline{L}_0$ (by~\eqref{eq:c4-bound}) gives $\widetilde{\theta}_r - V \in t^m L_0 + E L$. Since $E L \subseteq S_{\mathrm{out}}$ by Lemma~\ref{lem:out-ext}, subtracting the $E L$-component yields an element of $S_{\mathrm{out}} \cap (V + t^m L_0)$. As $m$ is arbitrary and $S_{\mathrm{out}}$ is closed in $L$, we obtain $V \in S_{\mathrm{out}}$, and therefore $S_{\mathrm{out}} = L$ by Lemma~\ref{lem:out-ext}.

Finally, choose $r_0 \ge 1$ such that $\bigl(1 - \rho_{\mathrm{out}}(2cV + U)\bigr)^{r_0} \in t T_{\mathrm{out}}$. Raising to the power $4j + 1$ puts $\bigl(1 - \rho_{\mathrm{out}}(2cV + U)\bigr)^{r_0(4j+1)}$ into $t^{4j+1} T_{\mathrm{out}} = t c^4 T_{\mathrm{out}} \subseteq t \overline{L}_0$ by~\eqref{eq:c4-bound}. Lifting a representative $\widetilde{\rho} \in L$ of $\rho_{\mathrm{out}}$, we see that $1 - \bigl(1 - \widetilde{\rho}(2cV + U)\bigr)^{r_0(4j+1)}$ is a multiple $\omega_{C,0} (2cV + U)$ with $\omega_{C,0} \in L$, yielding $\omega_{E,0} E + \omega_{C,0}(2cV + U) \in 1 + t L_0$ for some $\omega_{E,0} \in L$. Squaring both sides and grouping the cross term with $2cV + U$ gives~\eqref{eq:bezout}.
\end{proof}

\subsection{Controlled \texorpdfstring{$\mu$}{mu}-derivatives and first-order residuals}\label{subsec:control}

Section~\ref{subsec:output-density} established that $(D, U, W, Z)$ densely generates $L$ and supplied the B\'ezout multipliers $\omega_E, \omega_C \in L$. To extract $Y$ from the first-order term of $\eta_\mu - g_\mu \widetilde{V}_\mu$ and to construct the coupled Newton step, we need the first-order coefficients $\ell, h_{\mathcal{E}}, h_{\mathcal{C}}$ to belong to $L$, so that they can be approximated by $K$-polynomials in $(D_\mu, U_\mu, W_\mu, Q_\mu)$. Because $P_\mu = X + \mu(Y/b^2 + \xi_0) + \mu^2 \xi_2$ introduces $Y \notin L$ at order $\mu$, individual $\mu$-derivatives need not stay in $L$; multiplying by elements of the pole ideal $\mathfrak{a}$, however, clears the pole of $Y$ and returns them to $L$.

\begin{definition}\label{def:controlled}
Define the ideal $\mathfrak{a} = (X, Z, V - 1) L \subseteq L$. An element $\phi \in \D$ is \emph{$\mathfrak{a}$-controlled} if $\mathfrak{a} \phi \subseteq L$. A polynomial path $\phi_\mu = \phi_0 + \mu \dot{\phi} + \cdots \in \D[\mu]$ is \emph{controlled} if $\phi_0 \in L$ and $\dot{\phi}$ is $\mathfrak{a}$-controlled.
\end{definition}

Geometrically, $\mathfrak{a}$ cuts out a relative affine line $\A^1_K$ over $\Spec K$ inside $\Spec L$: in the localization $L[V^{-1}]$ we have $X = -Z^2/V$ and $J = -H^2/V$, giving a surjection $K[Z_1, H_1, V_1, V_1^{-1}]/(Z_1 H_1 - V_1(1 - V_1)) \twoheadrightarrow L[V^{-1}]$. Under $\widehat{R}_n \simeq A_0[[t]]$ (from the proof of Lemma~\ref{lem:obstructions}), $X$ and $Z$ map to the algebraically independent coordinates $X_0, Z_0$ of $A_0[X_0^{-1}] = k[X_0^{\pm 1}, Z_0]$. Hence $Z$ and $V = -Z^2/X$ are algebraically independent over $K$, so localizing both integral domains further at $Z_1$ (respectively, $Z$) identifies both sides with $K[Z^{\pm 1}, V^{\pm 1}]$. Thus $L[V^{-1}] \simeq K[Z, H, V, V^{-1}]/(ZH - V(1 - V))$, and since $V \equiv 1 \pmod{\mathfrak{a}}$ we obtain
\[
  L / \mathfrak{a} \simeq L[V^{-1}] / \mathfrak{a} L[V^{-1}] \simeq K[H].
\]
Thus $\Spec(L/\mathfrak{a}) \simeq \A^1_K$ is the locus $\{(0, 0, 1, h, -h^2)\}$ along which $Y = H/Z = (V - 1)/X$ has a pole (containing the contracted point $(0, 0, 1, 0, 0)$ at $h = 0$), and $\mathfrak{a}\phi \subseteq L$ controls the admissible poles along this exceptional locus. In particular, $Y$ is $\mathfrak{a}$-controlled because $XY = V - 1$, $ZY = H$, and $(V - 1)Y = XY^2 = J$ all lie in $L$. By the product rule, sums, products, and $L$-polynomials in controlled paths remain controlled. If $\phi_\mu$ is controlled and $\psi_\mu = \psi_0 + \mu \dot{\psi} + \cdots$ has $\psi_0 \in \mathfrak{a}$ and $\dot{\psi} \in L$, then $\frac{d}{d\mu}(\psi_\mu \phi_\mu)|_{\mu=0} = \dot{\psi}\phi_0 + \psi_0 \dot{\phi}$ lies in $L$.

\begin{lemma}[Control of the perturbed frames]\label{lem:control}
All five entries $D_\mu, U_\mu, W_\mu, Q_\mu, \eta_\mu$ of the output frame in Proposition~\ref{prop:sheared-output} are controlled paths in $\D[\mu]$. We also have $\dot{U} - \dot{a}/A \in L$, and hence
\begin{equation}\label{eq:eta-dot}
  \dot{\eta} + \frac{\dot{U}}{c} - \frac{A Y}{b^4} \in L.
\end{equation}
\end{lemma}

\begin{proof}
The initial scalars $P_\mu = X + \mu(Y/b^2 + \xi_0) + \mu^2 \xi_2$ and $Q_\mu = Z + \mu \zeta_1 + \mu^2 \zeta_2$ are controlled paths. Since $L$-polynomials in controlled paths remain controlled, the only steps in Section~\ref{sec:perturbations} that could break control are the two divisions by $\mu$ (in $\lambda_\mu$ and $f_\mu$), while~\eqref{eq:eta-dot} additionally requires checking that the final transvection changes $a_\mu$ only by a multiple of $Q_\mu$. We verify these three mechanisms in turn.

\emph{Step 1: The first division ($\lambda_\mu$).}
Although $\dot{\lambda}$ has a pole along $\mathfrak{a}$, we show that $X \dot{\lambda} \in L$ while every entry of $\Lambda(v_\mu)$ has constant term in $X L$. In $I \pm \lambda_\mu \Lambda(v_\mu)$, the factor $\lambda_\mu$ multiplies $P_\mu^2$, $P_\mu Q_\mu$, and $Q_\mu^2$. For each $q_\mu \in \{P_\mu^2, P_\mu Q_\mu, Q_\mu^2\}$, its constant term $q_0 \in \{X^2, XZ, Z^2\}$ belongs to $X L \subseteq \mathfrak{a}$ (using $Z^2 = -XV$), while its linear coefficient $\dot{q} \in \{2X\xi_1,\, Z\xi_1 + X\zeta_1,\, 2Z\zeta_1\}$ lies in $L$ (since $X\xi_1, Z\xi_1 \in L$). To see that $X \dot{\lambda} \in L$, note that $-b \dot{\lambda}$ is the $\mu^2$-coefficient of $\Phi_\mu$ in~\eqref{eq:Phi-def}, which equals
\[
  (\alpha_1 \xi_2 + \alpha_2 \zeta_2) + w_1 \xi_1^2 + 2 d_1 \xi_1 \zeta_1 - a_1 \zeta_1^2.
\]
Here $\alpha_1 \xi_2 + \alpha_2 \zeta_2 \in L$, $\zeta_1 \in L$, $X \xi_1 = (V - 1)/b^2 + X\xi_0 \in L$, and
\[
  X \xi_1^2 = \frac{X Y^2}{b^4} + \frac{2 \xi_0 X Y}{b^2} + X \xi_0^2 = \frac{J}{b^4} + \frac{2 \xi_0 (V - 1)}{b^2} + X \xi_0^2 \in L.
\]
Hence $X \dot{\lambda} \in L$. For each $q_\mu \in \{P_\mu^2, P_\mu Q_\mu, Q_\mu^2\}$, the product $\lambda_\mu q_\mu$ has constant term $-(Y/b) q_0 \in L$ (since $q_0 \in \mathfrak{a}$). Its linear coefficient $\dot{\lambda} q_0 - (Y/b)\dot{q}$ is $\mathfrak{a}$-controlled because $\dot{\lambda} q_0 \in L$ (as $q_0 \in X L$) and $\dot{q} \in L$. Thus $I \pm \lambda_\mu \Lambda(v_\mu)$ and $N_\mu = T(d_\mu, a_\mu, w_\mu)$ have controlled entries.

\emph{Step 2: The second division ($f_\mu$).}
Here multiplying by $Z^9$ clears all poles of $\Delta_\mu / \mu$, and the prefactor $Q_\mu^{e_0}$ (with $e_0 \ge 10$) supplies $Z^9$ at both zeroth and first order in $\mu$. Since $Z \xi_1 \in L$, we have $Z P_\mu \in L[\mu]$ and $Q_\mu \in L[\mu]$. Multiplying~\eqref{eq:Phi-def} by $Z^2$ puts $Z^2 \Phi_\mu \in L[\mu]$, and since $\Phi_0 = 0$, we obtain $Z^2 \lambda_\mu = -Z^2 \Phi_\mu / (b\mu) \in L[\mu]$. Likewise $Z^2 \Lambda(v_\mu) \in \MatRing(L[\mu])$, so $Z^4(I \pm \lambda_\mu \Lambda(v_\mu)) \in \MatRing(L[\mu])$, whence
\[
  Z^8 N_\mu = \bigl[Z^4(I + \lambda_\mu \Lambda(v_\mu))\bigr] N(1) \bigl[Z^4(I - \lambda_\mu \Lambda(v_\mu))\bigr] \in \MatRing(L[\mu]).
\]
From~\eqref{eq:Delta-Theta}, multiplying by $Z^9$ gives $Z^9 \Delta_\mu = (Z P_\mu)(Z^8 a_\mu) - A Z^7 (Z P_\mu)^2 - Z^9 Q_\mu^2(Q_\mu - b)^2 \in L[\mu]$; since $\Delta_0 = 0$, we get $Z^9 \Delta_\mu / \mu \in L[\mu]$. Because $e_0 \ge 10$, both the constant term $Z^{e_0}$ and the linear coefficient $e_0 Z^{e_0 - 1} \zeta_1$ of $Q_\mu^{e_0}$ are divisible by $Z^9$. Hence $Q_\mu^{e_0} \Delta_\mu / \mu$ has both its constant term and its $\mu$-derivative in $L$. It follows that $f_\mu$, $G_\mu N_\mu G_\mu^{-1}$, and $\eta_\mu = (A P_\mu - a_\mu)/b^2$ are all controlled.

\emph{Step 3: The final transvection.}
Set $\tilde{v}_\mu = (Q_\mu, \eta_\mu)^{\mathsf T}$ and $\Lambda_\mu = \Lambda(\tilde{v}_\mu)$. Conjugating $T'_\mu = G_\mu N_\mu G_\mu^{-1} = T(d'_\mu, a_\mu, w'_\mu)$ by $I - \Lambda_\mu/b$ preserves control and produces $A \cdot T(D_\mu, U_\mu, W_\mu)$. Notice that both the first row $(-Q_\mu \eta_\mu, Q_\mu^2)$ and the second column $(Q_\mu^2, Q_\mu \eta_\mu)^{\mathsf T}$ of $\Lambda_\mu$ are divisible by $Q_\mu$. Consequently, the $(1, 2)$-entries of $T'_\mu \Lambda_\mu$, $\Lambda_\mu T'_\mu$, and $\Lambda_\mu T'_\mu \Lambda_\mu$ are all divisible by $Q_\mu$, so $A U_\mu - a_\mu$ is $Q_\mu$ times a controlled path. Since $Q_\mu = Z + \mu \zeta_1 + \mu^2 \zeta_2$ has $Z \in \mathfrak{a}$ and $\zeta_1 \in L$, the remark after Definition~\ref{def:controlled} yields $A \dot{U} - \dot{a} \in L$, and thus $\dot{U} - \dot{a}/A \in L$. Finally, $\dot{\eta} = (A \xi_1 - \dot{a})/b^2 = A Y / b^4 + A \xi_0 / b^2 - \dot{a}/b^2$; since $Ac = b^2$, we have $\dot{U}/c - \dot{a}/b^2 = (\dot{U} - \dot{a}/A)/c \in L$, establishing~\eqref{eq:eta-dot}.
\end{proof}

Now define the perturbed analogues of $g$, $E$, and $V$, together with two polynomials in a single variable $s$ whose coefficients depend solely on the four retained quantities $(D_\mu, U_\mu, W_\mu, Q_\mu)$:
\[
  g_\mu = \frac{(Q_\mu - b)^2}{b^2}, \qquad
  E_\mu = c + g_\mu U_\mu, \qquad
  \widetilde{V}_\mu = V - \frac{U_\mu - U}{c} = \frac{X - U_\mu}{c},
\]
\[
  \mathcal{E}_\mu(s) = E_\mu (E_\mu s + D_\mu Q_\mu), \qquad
  \mathcal{C}_\mu(s) = c s^2 + U_\mu s + Q_\mu^2.
\]
Because $E = c + gU$ belongs to $\mathfrak{a}$, multiplying the linear relation $E_\mu s + D_\mu Q_\mu$ by an extra factor $E_\mu$ ensures that its $\mu$-derivative at $s = \widetilde{V}_\mu$ lies in $L$ rather than merely being $\mathfrak{a}$-controlled (which also accounts for the factor $E^2$ in the B\'ezout relation~\eqref{eq:bezout}).

\begin{lemma}[First-order bridge and residual equations]\label{lem:bridge}
There exist fixed elements $\ell, h_{\mathcal{E}}, h_{\mathcal{C}} \in L$ (independent of $\mu$) such that as polynomials in $\mu$ over $\D$,
\begin{align}
  \eta_\mu - g_\mu \widetilde{V}_\mu &= \mu \left(\frac{A Y}{b^4} + \ell\right) + O(\mu^2), \label{eq:eta-predict}\\
  \mathcal{E}_\mu(\widetilde{V}_\mu) &= \mu h_{\mathcal{E}} + O(\mu^2), \qquad
  \mathcal{C}_\mu(\widetilde{V}_\mu) = \mu h_{\mathcal{C}} + O(\mu^2). \label{eq:EC-res}
\end{align}
\end{lemma}

\begin{proof}
At $\mu = 0$, we have $\eta_0 - g_0 \widetilde{V}_0 = \eta - gV = 0$. Since $g_\mu = g + \mu \dot{g} + \cdots$ with $\dot{g} = 2(Z - b)\zeta_1 / b^2 \in L$ and $\dot{\widetilde{V}} = -\dot{U}/c$, differentiating $\eta_\mu - g_\mu \widetilde{V}_\mu$ at $\mu = 0$ yields
\[
  \dot{\eta} - \dot{g} V + g \frac{\dot{U}}{c} = \Bigl(\dot{\eta} + \frac{\dot{U}}{c}\Bigr) + \frac{g - 1}{c}\dot{U} - \dot{g} V.
\]
Because $g - 1 = (Z^2 - 2bZ)/b^2 \in Z L \subseteq \mathfrak{a}$ and $\dot{U}$ is $\mathfrak{a}$-controlled (Lemma~\ref{lem:control}), the term $(g - 1)\dot{U}/c$ belongs to $L$. Combining this with~\eqref{eq:eta-dot} yields~\eqref{eq:eta-predict}.

For~\eqref{eq:EC-res}, both $\mathcal{E}_\mu(\widetilde{V}_\mu)$ and $\mathcal{C}_\mu(\widetilde{V}_\mu)$ vanish at $\mu = 0$ by~\eqref{eq:outputeq}. Since $\widetilde{V}_\mu$ is controlled (with $\widetilde{V}_0 = V \in L$ and $\dot{\widetilde{V}} = -\dot{U}/c$ $\mathfrak{a}$-controlled), $E_\mu \widetilde{V}_\mu + D_\mu Q_\mu$ is a controlled path vanishing at $\mu = 0$. Its multiplier $E = c + g(X - cV) = c(1 - V) - c(g - 1)V + gX$ lies in $\mathfrak{a}$, so the $\mu$-derivative $h_{\mathcal{E}}$ of $\mathcal{E}_\mu(\widetilde{V}_\mu) = E_\mu(E_\mu \widetilde{V}_\mu + D_\mu Q_\mu)$ lies in $L$. Finally, because $c\widetilde{V}_\mu + U_\mu = X$ identically in $\mu$ (as $U = X - cV$), we have
\[
  \mathcal{C}_\mu(\widetilde{V}_\mu) = (c\widetilde{V}_\mu + U_\mu)\widetilde{V}_\mu + Q_\mu^2 = X\widetilde{V}_\mu + Q_\mu^2.
\]
Differentiating at $\mu = 0$ immediately gives
\[
  h_{\mathcal{C}} = X \dot{\widetilde{V}} + 2 Z \zeta_1 = -\frac{X \dot{U}}{c} + 2 Z \zeta_1 \in L,
\]
because $X \in \mathfrak{a}$ and $\dot{U}$ is $\mathfrak{a}$-controlled.
\end{proof}

\subsection{Coupled Newton approximation and undoing the shear}\label{subsec:prediction}

Mere $t$-adic convergence $V_i \to V$ is insufficient to recover $Y$ from~\eqref{eq:eta-predict}: extracting $Y$ requires dividing $\eta_\mu - g_\mu \widetilde{V}_i^*$ by $\mu = t^i$, which amplifies every approximation error by $\mu^{-1}$. We therefore approximate the shifted target $\widetilde{V}_\mu = (X - U_\mu)/c$ by $K$-polynomials $\widetilde{V}_i^*$ in $(D_\mu, U_\mu, W_\mu, Q_\mu)$ to accuracy $o(\mu)$ rather than $o(1)$. Because five related objects appear in this step, we summarize their roles below:
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Role in the recovery of $Y$ \\
\midrule
$V$ & Limit target in $L$ ($V = 1 + XY$) \\
$V_i$ & Initial polynomial approximation to $V$ at $\mu = t^i$ \\
$\widetilde{V}_\mu$ & Shifted target $(X - U_\mu)/c$ satisfying $c\widetilde{V}_\mu + U_\mu = X$ \\
$\widetilde{V}_i^{(r)}$ & $r$th coupled Newton iterate starting from $\widetilde{V}_i^{(0)} = V_i$ \\
$\widetilde{V}_i^*$ & Final iterate $\widetilde{V}_i^{(2i)}$ satisfying $(\widetilde{V}_i^* - \widetilde{V}_\mu)/\mu \to 0$ \\
\bottomrule
\end{tabular}
\end{center}
The residual equations~\eqref{eq:EC-res} and the B\'ezout relation~\eqref{eq:bezout} give a coupled Newton iteration: after subtracting the polynomial approximations $\mu h_{\mathcal{E},i}$ and $\mu h_{\mathcal{C},i}$ to the first-order residuals, the remaining error is $o(\mu)$, and each iteration gains at least one power of $t$ until this precision is reached, so $2i$ steps yield $(\widetilde{V}_i^* - \widetilde{V}_\mu)/\mu \to 0$. We first isolate this contraction estimate.

\begin{lemma}[Filtered quadratic recurrence]\label{lem:filtered-newton}
Let $m_1 \ge 0$ and $N \ge m_1 + 1$ be integers, and let $\varepsilon, b_0, \tau \in \D$ satisfy $\varepsilon \in t \widehat{R}_n$, $b_0 \in t^{-m_1} \widehat{R}_n$, and $\tau \in t^N \widehat{R}_n$. If a sequence $(e^{(r)})_{r \ge 0}$ in $\D$ satisfies $e^{(0)} \in t^{m_1 + 1} \widehat{R}_n$ and
\[
  e^{(r+1)} = \varepsilon e^{(r)} - b_0 (e^{(r)})^2 + \tau \qquad (r \ge 0),
\]
then $e^{(r)} \in t^{\min(m_1 + 1 + r,\, N)} \widehat{R}_n$ for every $r \ge 0$.
\end{lemma}

\begin{proof}
We proceed by induction on $r$, the base case $r = 0$ being part of the hypothesis. Suppose $e^{(r)} \in t^k \widehat{R}_n$ with $k = \min(m_1 + 1 + r, N)$, so $m_1 + 1 \le k \le N$. Then $\varepsilon e^{(r)} \in t^{k+1} \widehat{R}_n$ and $b_0 (e^{(r)})^2 \in t^{2k - m_1} \widehat{R}_n \subseteq t^{k+1} \widehat{R}_n$ (since $k \ge m_1 + 1$), while $\tau \in t^N \widehat{R}_n$. Hence $e^{(r+1)} \in t^{\min(k+1,\, N)} \widehat{R}_n$.
\end{proof}

\begin{proposition}[Coordinate recovery and target endpoint]\label{prop:recovery}
The frame $\bigl(B - c M, Y, Z\bigr)$ is attainable for parameter $\delta = c = t^j$.
\end{proposition}

\begin{proof}
\emph{Step 1: Polynomial approximations along the perturbed frames.}
By Proposition~\ref{prop:output-density}, the six elements $V, \omega_E, \omega_C, h_{\mathcal{E}}, h_{\mathcal{C}}, \ell \in L$ belong to the closed $K$-subalgebra generated by $(D, U, W, Z)$. For each integer $m \ge 1$, choose six fixed $K$-polynomials in four variables whose evaluations at $(D, U, W, Z)$ approximate these six elements modulo $t^m \widehat{R}_n$. By continuity on $\D$, we may choose thresholds $1 \le i_1 < i_2 < \cdots$ such that the frame $\bigl(T(D_\mu, U_\mu, W_\mu), Q_\mu, \eta_\mu\bigr)$ of Proposition~\ref{prop:sheared-output}(2) is attainable for every $i \ge i_1$ and, whenever $i \ge i_m$ ($\mu = t^i$), evaluating the $m$th tuple of polynomials at $(D_\mu, U_\mu, W_\mu, Q_\mu)$ approximates the six elements modulo $t^m \widehat{R}_n$. For each $i \ge i_1$, letting $m = m(i)$ be the largest integer with $i_m \le i$ and evaluating the $m$th tuple at $(D_\mu, U_\mu, W_\mu, Q_\mu)$ defines $K$-polynomials $V_i, \omega_{E,i}, \omega_{C,i}, h_{\mathcal{E},i}, h_{\mathcal{C},i}, \ell_i$ in $(D_\mu, U_\mu, W_\mu, Q_\mu)$ converging in $\D$ to $V, \omega_E, \omega_C, h_{\mathcal{E}}, h_{\mathcal{C}}, \ell$, respectively.

\emph{Step 2: Coupled Newton iteration and $o(\mu)$-convergence.}
For each $i \ge i_1$, start at $\widetilde{V}_i^{(0)} = V_i$ and iterate
\[
  \widetilde{V}_i^{(r+1)} = \widetilde{V}_i^{(r)} - \omega_{E,i}\bigl(\mathcal{E}_\mu(\widetilde{V}_i^{(r)}) - \mu h_{\mathcal{E},i}\bigr)
                          - \omega_{C,i}\bigl(\mathcal{C}_\mu(\widetilde{V}_i^{(r)}) - \mu h_{\mathcal{C},i}\bigr)
\]
for $2i$ steps, setting $\widetilde{V}_i^* = \widetilde{V}_i^{(2i)}$. Expanding the two residuals around $\widetilde{V}_\mu$ gives
\[
  \mathcal{E}_\mu(\widetilde{V}_\mu + e) = \mathcal{E}_\mu(\widetilde{V}_\mu) + E_\mu^2 e, \qquad
  \mathcal{C}_\mu(\widetilde{V}_\mu + e) = \mathcal{C}_\mu(\widetilde{V}_\mu) + (2c \widetilde{V}_\mu + U_\mu)e + c e^2,
\]
so the error $e_i^{(r)} = \widetilde{V}_i^{(r)} - \widetilde{V}_\mu$ obeys the recurrence
\[
  e_i^{(r+1)} = \varepsilon_i e_i^{(r)} - (c \omega_{C,i})(e_i^{(r)})^2 + \tau_i,
\]
where
\[
  \varepsilon_i = 1 - \omega_{E,i} E_\mu^2 - \omega_{C,i}(2c \widetilde{V}_\mu + U_\mu), \qquad
  \tau_i = -\omega_{E,i}\bigl(\mathcal{E}_\mu(\widetilde{V}_\mu) - \mu h_{\mathcal{E},i}\bigr)
           - \omega_{C,i}\bigl(\mathcal{C}_\mu(\widetilde{V}_\mu) - \mu h_{\mathcal{C},i}\bigr).
\]
By~\eqref{eq:bezout}, as $i \to \infty$ we have $\varepsilon_i \to 1 - \omega_E E^2 - \omega_C(2cV + U) \in t L_0 \subseteq t \widehat{R}_n$, so $\varepsilon_i \in t \widehat{R}_n$ for all sufficiently large $i$. Since $\omega_{C,i} \to \omega_C$ in $\D$, there is a fixed integer $m_1 \ge 0$ (independent of $i$) such that $c \omega_{C,i} \in t^{-m_1} \widehat{R}_n$ for all sufficiently large $i$. By~\eqref{eq:EC-res} and $h_{\mathcal{E},i} \to h_{\mathcal{E}}$, $h_{\mathcal{C},i} \to h_{\mathcal{C}}$, we also have $\tau_i / \mu \to 0$ as $i \to \infty$.

Fix a target precision $\nu \ge 1$. For all sufficiently large $i \ge \max(\nu, m_1 + 1)$, the four conditions
\[
  \varepsilon_i \in t \widehat{R}_n, \qquad
  c \omega_{C,i} \in t^{-m_1} \widehat{R}_n, \qquad
  \tau_i \in t^{i+\nu} \widehat{R}_n, \qquad
  e_i^{(0)} = V_i - \widetilde{V}_\mu \in t^{m_1 + 1} \widehat{R}_n
\]
hold simultaneously, with $N = i + \nu \ge m_1 + 1$. Lemma~\ref{lem:filtered-newton} at $r = 2i$ (where $m_1 + 1 + 2i > i + \nu$ since $i \ge \nu$) yields $e_i^{(2i)} \in t^{i+\nu} \widehat{R}_n$, so $(\widetilde{V}_i^* - \widetilde{V}_\mu)/\mu \in t^\nu \widehat{R}_n$. Since $\nu$ is arbitrary, $(\widetilde{V}_i^* - \widetilde{V}_\mu)/\mu \to 0$.

\emph{Step 3: Recovering $Y$ in the limit and undoing the shear $G$.}
Take the attainable frame $\bigl(T(D_\mu, U_\mu, W_\mu), Q_\mu, \eta_\mu\bigr)$ of Proposition~\ref{prop:sheared-output}(2). Because $\widetilde{V}_i^*$ and $\ell_i$ are $K$-polynomials in $(D_\mu, U_\mu, W_\mu, Q_\mu)$ (independent of $\eta_\mu$), Lemma~\ref{lem:moves}(1) allows us to replace $\eta_\mu$ by
\[
  Y_i^* = \frac{b^4}{A} \left(\frac{\eta_\mu - g_\mu \widetilde{V}_i^*}{\mu} - \ell_i\right).
\]
By~\eqref{eq:eta-predict} and $(\widetilde{V}_i^* - \widetilde{V}_\mu)/\mu \to 0$, we have $Y_i^* \to Y$ in $\D$ as $i \to \infty$. Passing to the limit (using the closedness of attainable frames) produces the attainable frame $\bigl(G(B - cM)G^{-1}, Z, Y\bigr)$ for $\delta = c$.

Finally, recall from~\eqref{eq:DU-formulas} that $U = X - cV = X - c(1 + XY) = (1 - cY)X - c$, so $(1 - cY)X = U + c$. Since $cY = t^j Y \in t \widehat{R}_n$, inverting $1 - cY$ via a geometric series expresses $X = (U + c)\sum_{r=0}^\infty (cY)^r$, and hence $V = 1 + XY$ and $f = (Z - 2b)V / b^2$, as $t$-adic limits of $K$-polynomials in $(U, Z, Y)$. Because the lower shear $G^{-1} = E_{21}(-f)$ fixes the $(1, 2)$-entry $U$ as well as $(Z, Y)$, Lemma~\ref{lem:moves}(2) transports $\bigl(G(B - cM)G^{-1}, Z, Y\bigr)$ to $\bigl(B - cM, Z, Y\bigr)$, and swapping the two scalars by Lemma~\ref{lem:moves}(1) yields $\bigl(B - cM, Y, Z\bigr)$.
\end{proof}

\subsection{Completion of the proof of Theorem~\ref{thm:marked}}\label{subsec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:marked}]
For $n = 1$, the identity map on $C_1$ satisfies the theorem.

Suppose now that $n > j > 0$ are odd integers with $4 \mid (n + j)$. By Propositions~\ref{prop:recovery} and~\ref{prop:endpoints}(2), the chart of Lemma~\ref{lem:chartiso} at $u = w = 0$---evaluated on a lifted triple $(X', Y', Z') \in \widehat{R}_n^3$ solving $X' + (X')^2 Y' + (Z')^2 = -c$ and congruent to $(x, y, z)$ modulo $t \widehat{R}_n$---is an attainable frame for $\delta = c = t^j$. By definition, this limit frame is approached in $\D$ by the evaluations at $u = w = 0$ of a sequence of generating frames of $C_n[1/t]$ for $\delta = c$. Applying the inverse substitution~\eqref{eq:chart-back} of Lemma~\ref{lem:chartiso} (with $\delta = c$) to each frame yields $K$-algebra isomorphisms $\psi_m : C_j[1/t] \xrightarrow{\sim} C_n[1/t]$ whose evaluations at $u = w = 0$ send $(x, y, z)$ to a sequence converging in $\D$ to $(X', Y', Z')$.

Because the cosets $x + t \widehat{R}_n$, $y + t \widehat{R}_n$, and $z + t \widehat{R}_n$ are open in $\D$, some fixed isomorphism $\psi = \psi_m : C_j[1/t] \xrightarrow{\sim} C_n[1/t]$ satisfies
\[
  \psi(x)\big|_{u=w=0} - x \in t \widehat{R}_n, \qquad
  \psi(y)\big|_{u=w=0} - y \in t \widehat{R}_n, \qquad
  \psi(z)\big|_{u=w=0} - z \in t \widehat{R}_n.
\]
Since these three evaluations already belong to $R_n[1/t]$, Lemma~\ref{lem:completion} implies that they belong to $R_n$ and are congruent to $x, y, z$ modulo $t R_n$.

We now finish according to the residue class of $n$ modulo $4$:
\begin{itemize}
\item \textbf{Case $n \equiv 3 \pmod 4$.} Take $j = 1$. Eliminating $t = -(x + x^2 y + z^2)$ identifies $R_1$ with the polynomial ring $S = k[x, y, z]$ equipped with the $k[t]$-algebra structure in which $t$ is a nonzero nonunit, and identifies $C_1 = S[u, w]$. By the Quillen--Suslin theorem, Corollary~\ref{cor:puncture} applies directly to $\psi : C_1[1/t] \xrightarrow{\sim} C_n[1/t]$ and produces a $k[t]$-algebra isomorphism $\Psi : C_1 \xrightarrow{\sim} C_n$ sending $x, y, z$ to $x, y, z$ modulo $t C_n$.

\item \textbf{Case $n \equiv 1 \pmod 4$ with $n > 1$.} Take $j = 3$, so that $4 \mid (n + 3)$, giving $\psi : C_3[1/t] \xrightarrow{\sim} C_n[1/t]$ as above. From the $n = 3$ case already established, we have a $k[t]$-algebra isomorphism $\Psi_{1,3} : C_1 \xrightarrow{\sim} C_3$ fixing $x, y, z$ modulo $t C_3$; in particular, $R_3[u, w] = C_3 \simeq k^{[5]}$. Hence for every finitely generated projective $R_3$-module $P$ of rank $r$, the extended module $P \otimes_{R_3} R_3[u, w]$ is free of rank $r$ by the Quillen--Suslin theorem, and specializing $u = w = 0$ yields $P \simeq R_3^r$ (over $\CC$, compare~\cite[Corollary~3.7]{HKO16}). Therefore Corollary~\ref{cor:puncture} applies directly to $\psi : C_3[1/t] \xrightarrow{\sim} C_n[1/t]$, producing a $k[t]$-algebra isomorphism $\Psi_{3,n} : C_3 \xrightarrow{\sim} C_n$ sending $x, y, z$ to $x, y, z$ modulo $t C_n$. Composing $\Psi = \Psi_{3,n} \circ \Psi_{1,3} : C_1 \xrightarrow{\sim} C_n$ yields the required $k[t]$-algebra isomorphism. \qedhere
\end{itemize}
\end{proof}

\section{One-variable cylinder comparison over the \texorpdfstring{$x$}{x}-line}\label{sec:cyl-comp}

In this section we give a self-contained proof of Theorem~\ref{thm:cyl-comp}, combining Theorem~\ref{thm:glue} (under hypothesis~(b), requiring no unique factorization assumption on $A_{p,q,2}$) with an explicit $k[x]$-algebra automorphism of $k[x][z, t, u]$ factored into elementary shears over $k[x, x^{-1}]$. Unlike Sections~\ref{sec:chart}--\ref{sec:recovery}, where $t$ served as the base parameter, throughout this section the variable $x$ plays the role of the base parameter $t$ from Section~\ref{sec:extension}, while $t$ is a fiber coordinate.

Fix a field $k$ and integers $p, q \ge 1$ such that $\operatorname{char} k \nmid 6pq$. Recall that $A_{p,q,d} = k[x, y, z, t]/(x + x^d y + z^p + t^q)$ for each integer $d \ge 2$. Since $A_{p,q,d}$ is finitely generated over $k$, it is Noetherian; viewed over $k[x, z, t]$, the defining polynomial $x + x^d y + z^p + t^q$ is linear in $y$ with leading coefficient $x^d$ coprime to $x + z^p + t^q$ (as $x \nmid z^p + t^q$), so $A_{p,q,d}$ is an integral domain; and $x$ is a nonzero nonunit because $A_{p,q,d}/(x) \simeq \bigl(k[z, t]/(z^p + t^q)\bigr)[y] \neq 0$.

We first construct an $R_0$-automorphism of $R_0[z, t, u]$ (where $R_0 = k[x, x^{-1}]$) as a product of four elementary shears over $R_0$, show that it restricts to a $k[x]$-algebra automorphism of $k[x][z, t, u]$, and verify that it simulates a polynomial scaling of one variable modulo $x^3$. The idea is to conjugate the regular shift $u \mapsto u - x^2 z$ by the singular shear $z \mapsto z - x^{-1} f(u_1)$, and then cancel the pole in $z_1$ by means of an approximate polynomial inverse $G$ to $u \mapsto u - x f(u)$ modulo $x^4$.

\begin{lemma}[Four-shear scaling automorphism]\label{lem:tame-scale}
Let $R_0 = k[x, x^{-1}]$, and let $f(U) \in k[x][U]$ be a polynomial. Define polynomials $G_0, G_1, G_2, G_3 \in k[x][U]$ recursively by $G_0(U) = U$ and $G_{m+1}(U) = U + x f\bigl(G_m(U)\bigr)$, and set $G = G_3$. Define the polynomial map $\Phi_{z, f}$ on triples $(z, t, u)$ over $R_0$ (fixing $t$) as the composition of four elementary shears:
\begin{align*}
  u_1 &= u - x^2 z, & z_1 &= z - x^{-1} f(u_1), \\
  u_2 &= u_1 + x^2 z_1, & z_2 &= z_1 + x^{-1} f\bigl(G(u_2)\bigr),
\end{align*}
sending $(z, t, u) \mapsto (z_2, t, u_2)$. Then $\Phi_{z, f}$ induces a $k[x]$-algebra automorphism of $k[x][z, t, u]$ and satisfies
\begin{align}
  z_2 &\equiv z\bigl(1 + x f'(u) + x^2 f'(u)^2\bigr) \pmod{x^3 k[x][z, t, u]}, \label{eq:tame-z}\\
  u_2 &\equiv u - x f(u) \pmod{x^3 k[x][z, t, u]}. \label{eq:tame-u}
\end{align}
Interchanging the roles of $z$ and $t$ yields the analogous $k[x]$-algebra automorphism $\Phi_{t, f}$ fixing $z$.
\end{lemma}

\begin{proof}
Each of the four steps modifies one coordinate by a polynomial over $R_0$ in the remaining two coordinates, so $\Phi_{z, f}$ is an $R_0$-automorphism of $R_0[z, t, u]$. Write $F(w) = w - x f(w) \in k[x][w]$. Induction on $m \ge 0$ shows that $G_m(F(w)) \equiv w \pmod{x^{m+1} k[x][w]}$ and $G_{m+1}(w) - G_m(w) \in x^{m+1} k[x][w]$: the base cases $m = 0$ are clear from $G_0(F(w)) = w - x f(w)$ and $G_1(w) - G_0(w) = x f(w)$, and the inductive steps from $m$ to $m + 1$ follow from
\begin{align*}
  G_{m+1}\bigl(F(w)\bigr) &= F(w) + x f\bigl(G_m(F(w))\bigr) \equiv w - x f(w) + x f(w) = w \pmod{x^{m+2}},\\
  G_{m+2}(w) - G_{m+1}(w) &= x\bigl(f(G_{m+1}(w)) - f(G_m(w))\bigr) \in x^{m+2} k[x][w].
\end{align*}
In particular, $G(F(w)) \equiv w \pmod{x^4 k[x][w]}$, differentiating gives $G'(F(w))(1 - x f'(w)) \equiv 1 \pmod{x^4}$ and hence $G'(F(w)) \equiv 1 + x f'(w) \pmod{x^2 k[x][w]}$, and $G_3(w) - G_2(w) \in x^3 k[x][w]$ gives
\begin{equation}\label{eq:G-fixed}
  G(w) - \bigl(w + x f(G(w))\bigr) = x\bigl(f(G_2(w)) - f(G_3(w))\bigr) \in x^4 k[x][w].
\end{equation}

To check regularity of $\Phi_{z, f}$ and prove~\eqref{eq:tame-z}--\eqref{eq:tame-u}, substitute $z_1$ into $u_2$:
\[
  u_2 = u_1 + x^2\bigl(z - x^{-1} f(u_1)\bigr) = F(u_1) + x^2 z = u - x f(u_1) \in k[x][z, t, u].
\]
Since $u_1 = u - x^2 z \equiv u \pmod{x^2}$, this yields~\eqref{eq:tame-u}. Next, expanding $G(F(u_1) + x^2 z)$ in powers of $x^2 z$ gives
\[
  G(u_2) \equiv G\bigl(F(u_1)\bigr) + x^2 z\, G'\bigl(F(u_1)\bigr) \equiv u_1 + x^2 z\bigl(1 + x f'(u_1)\bigr) \pmod{x^4 k[x][z, t, u]}.
\]
In particular, $\delta = G(u_2) - u_1$ lies in $x^2 k[x][z, t, u]$, so $\delta^2 \in x^4 k[x][z, t, u]$. Expanding $f(u_1 + \delta) - f(u_1)$ therefore gives
\[
  f\bigl(G(u_2)\bigr) - f(u_1) \equiv f'(u_1)\,\delta \equiv x^2 z\, f'(u_1)\bigl(1 + x f'(u_1)\bigr) \pmod{x^4 k[x][z, t, u]}.
\]
Thus $f(G(u_2)) - f(u_1)$ is divisible by $x^2$ in $k[x][z, t, u]$, so $z_2 = z + x^{-1}\bigl(f(G(u_2)) - f(u_1)\bigr)$ lies in $k[x][z, t, u]$ and satisfies
\[
  z_2 \equiv z\bigl(1 + x f'(u_1) + x^2 f'(u_1)^2\bigr) \equiv z\bigl(1 + x f'(u) + x^2 f'(u)^2\bigr) \pmod{x^3 k[x][z, t, u]},
\]
using $u_1 \equiv u \pmod{x^2}$ in the last congruence. This proves~\eqref{eq:tame-z} and shows that $\Phi_{z, f}$ maps $k[x][z, t, u]$ into itself.

To check that $\Phi_{z, f}^{-1}$ also preserves $k[x][z, t, u]$, invert the four shears in reverse order:
\[
  z_1 = z_2 - x^{-1} f\bigl(G(u_2)\bigr), \qquad
  u_1 = u_2 - x^2 z_1 = u_2 + x f\bigl(G(u_2)\bigr) - x^2 z_2 \in k[x][z_2, t, u_2].
\]
By~\eqref{eq:G-fixed}, we have $u_1 - G(u_2) \in x^2 k[x][z_2, t, u_2]$, whence $f(u_1) - f(G(u_2)) \in x^2 k[x][z_2, t, u_2]$. Therefore $z = z_1 + x^{-1} f(u_1) = z_2 + x^{-1}\bigl(f(u_1) - f(G(u_2))\bigr)$ and $u = u_1 + x^2 z$ both belong to $k[x][z_2, t, u_2]$. Thus $\Phi_{z, f}$ induces a $k[x]$-algebra automorphism of $k[x][z, t, u]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cyl-comp}]
For $d = 2$ there is nothing to prove, so assume $d \ge 3$. Set $R_0 = k[x, x^{-1}]$, and write $y_2 = -(x + z^p + t^q)/x^2 \in A_{p,q,2}$ and $y_d = -(x + z^p + t^q)/x^d \in A_{p,q,d}$. We identify $A_{p,q,2}[1/x][v] = R_0[z, t, v]$ and $A_{p,q,d}[1/x][u] = R_0[z, t, u]$.

To imitate the quasihomogeneous scaling $(z, t) \mapsto \bigl((1 + x u_0)^q z,\, (1 + x u_0)^p t\bigr)$ modulo $x^3$, observe from~\eqref{eq:tame-z} that $1 + x f'(u) + x^2 f'(u)^2 \equiv \bigl(1 - x f'(u)\bigr)^{-1} \pmod{x^3}$. Matching $(1 + x u_0)^q$ therefore calls for $1 - x f_z'(u_0) \equiv (1 + x u_0)^{-q} \equiv 1 - q x u_0 + \binom{q+1}{2} x^2 u_0^2 \pmod{x^3}$, which integrates to $f_z$ below; adjusting similarly in the second step for the drift $u_{\mathrm{mid}} \equiv u_0 - \frac{q}{2} x u_0^2 \pmod{x^2}$ gives the two cubic polynomials in $k[x][U]$:
\[
  f_z(U) = \frac{q}{2} U^2 - \frac{q(q + 1)}{6} x U^3, \qquad
  f_t(U) = \frac{p}{2} U^2 + \frac{p(q - p - 1)}{6} x U^3.
\]
Define the polynomial map $\Phi$ on triples $(z, t, u_0)$ in two consecutive steps: first apply $\Phi_{z, f_z}$ to $(z, t, u_0)$ to obtain $(Z', t, u_{\mathrm{mid}})$, and then apply $\Phi_{t, f_t}$ to $(Z', t, u_{\mathrm{mid}})$ to obtain $(Z', T', u') = \Phi(z, t, u_0)$. By Lemma~\ref{lem:tame-scale}, $\Phi$ is an invertible polynomial map over $k[x]$ with polynomial inverse $\Phi^{-1}$ over $k[x]$. Using $f_z'(U) = q U - \frac{q(q+1)}{2} x U^2$, congruence~\eqref{eq:tame-z} gives
\begin{align*}
  Z' &\equiv z\Bigl(1 + q x u_0 + \Bigl(q^2 - \frac{q(q+1)}{2}\Bigr) x^2 u_0^2\Bigr) \\
     &= z\Bigl(1 + q x u_0 + \binom{q}{2} x^2 u_0^2\Bigr)
     \equiv (1 + x u_0)^q z \pmod{x^3 k[x][z, t, u_0]},
\end{align*}
while~\eqref{eq:tame-u} gives $u_{\mathrm{mid}} \equiv u_0 - \frac{q}{2} x u_0^2 \pmod{x^2 k[x][z, t, u_0]}$. Applying~\eqref{eq:tame-z}--\eqref{eq:tame-u} to $\Phi_{t, f_t}$ with $f_t'(U) = p U + \frac{p(q - p - 1)}{2} x U^2$ therefore yields
\begin{align*}
  T' &\equiv t\Bigl(1 + p x\Bigl(u_0 - \frac{q}{2} x u_0^2\Bigr) + \Bigl(p^2 + \frac{p(q - p - 1)}{2}\Bigr) x^2 u_0^2\Bigr) \\
     &= t\Bigl(1 + p x u_0 + \binom{p}{2} x^2 u_0^2\Bigr)
     \equiv (1 + x u_0)^p t \pmod{x^3 k[x][z, t, u_0]},
\end{align*}
and $u' \equiv u_{\mathrm{mid}} \equiv u_0 \pmod{x k[x][z, t, u_0]}$.

Now define the $R_0$-algebra isomorphism $\psi : R_0[z, t, v] \xrightarrow{\sim} R_0[z, t, u]$ by setting $u_0 = u + y_d = u - (x + z^p + t^q)/x^d$ and sending $(z, t, v) \mapsto (Z', T', u') = \Phi(z, t, u_0)$. Because $u_0 \in A_{p,q,d}[u]$, the elements $Z', T', u'$ all belong to $A_{p,q,d}[u]$. Raising the congruences for $Z'$ and $T'$ to the powers $p$ and $q$ and using $z^p + t^q = -x - x^d y_d$ together with $d \ge 3$ gives
\[
  x + (Z')^p + (T')^q \equiv x + (1 + x u_0)^{pq}(-x - x^d y_d) \equiv x\bigl(1 - (1 + pq\, x u_0)\bigr) = -pq\, x^2 u_0 \pmod{x^3 A_{p,q,d}[u]}.
\]
Hence $\psi(y_2) = -(x + (Z')^p + (T')^q)/x^2$ lies in $A_{p,q,d}[u]$ and satisfies $\psi(y_2) \equiv pq(y_d + u) \pmod{x A_{p,q,d}[u]}$.

Apply the single dilation $\sigma_1 : u \mapsto x u$ on $A_{p,q,d}[u]$, and set $\varphi = (\sigma_1 \circ \psi)|_{A_{p,q,2}} : A_{p,q,2} \to A_{p,q,d}[u]$ and $\xi = (\sigma_1 \circ \psi)(v) = \sigma_1(u') \in A_{p,q,d}[u]$. Since $\sigma_1(u_0) = y_d + x u \equiv y_d \pmod{x A_{p,q,d}[u]}$, the homomorphism $\varphi$ reduces modulo $x A_{p,q,d}[u]$ to the $k$-algebra map $A_{p,q,2}/(x) \to A_{p,q,d}/(x)$ sending $(z, t, y_2) \mapsto (z, t, pq\, y_d)$, which is an isomorphism because $pq \in k^\times$. Moreover, $\sigma_1 \circ \psi$ is an isomorphism after inverting $x$, so~\eqref{eq:generation} holds.

To construct the inverse relation $H_1 \in A_{p,q,2}[v]$ and verify hypothesis~(b) of Theorem~\ref{thm:glue}, evaluate the inverse polynomial map $\Phi^{-1}$ on $(z, t, v)$ to obtain $(\tilde{z}, \tilde{t}, \tilde{u}_0) = \Phi^{-1}(z, t, v) \in k[x][z, t, v]^3 \subseteq A_{p,q,2}[v]^3$. Because $(z, t, v) = \Phi(\tilde{z}, \tilde{t}, \tilde{u}_0)$ and $k[x][\tilde{z}, \tilde{t}, \tilde{u}_0] = k[x][z, t, v]$, the congruences already established for $\Phi$ give
\[
  z^p + t^q \equiv (1 + x \tilde{u}_0)^{pq}(\tilde{z}^p + \tilde{t}^q) \pmod{x^3 k[x][z, t, v]}, \qquad
  \tilde{u}_0 \equiv v \pmod{x k[x][z, t, v]}.
\]
In $A_{p,q,2}[v]$ we have $z^p + t^q = -x - x^2 y_2 \equiv 0 \pmod x$, hence also $\tilde{z}^p + \tilde{t}^q \equiv 0 \pmod x$. Multiplying by $1 - pq\, x \tilde{u}_0$ (noting that $(1 - pq\, x \tilde{u}_0)(1 + x \tilde{u}_0)^{pq} \equiv 1 \pmod{x^2}$, so multiplying $\tilde{z}^p + \tilde{t}^q \equiv 0 \pmod x$ leaves it unchanged modulo $x^3$) yields
\[
  \tilde{z}^p + \tilde{t}^q \equiv (1 - pq\, x \tilde{u}_0)(-x - x^2 y_2) \equiv -x + x^2(pq\, \tilde{u}_0 - y_2) \pmod{x^3 A_{p,q,2}[v]}.
\]
Thus $x + \tilde{z}^p + \tilde{t}^q$ is divisible by $x^2$ in $A_{p,q,2}[v]$, and we may define the polynomial
\[
  H_1(v) = x^{d-2} \tilde{u}_0 + \frac{x + \tilde{z}^p + \tilde{t}^q}{x^2} \in A_{p,q,2}[v].
\]
Since $\psi(v) = u'$ and $\psi$ maps the triple $(\tilde{z}, \tilde{t}, \tilde{u}_0) = \Phi^{-1}(z, t, v)$ to $\Phi^{-1}(Z', T', u') = (z, t, u_0)$, we obtain
\[
  H_1^\psi(u') = \psi\bigl(H_1(v)\bigr) = x^{d-2} u_0 + \frac{x + z^p + t^q}{x^2} = x^{d-2}(u + y_d) - x^{d-2} y_d = x^{d-2} u.
\]
Applying $\sigma_1$ gives $H_1^\varphi(\xi) = x^{d-1} u$. Finally, since $d \ge 3$ and $\tilde{u}_0 \equiv v \pmod x$, we have $H_1(v) \equiv pq\, v - y_2 \pmod{x A_{p,q,2}[v]}$, so its derivative $\partial H_1 / \partial v \equiv pq \in k^\times \pmod{x A_{p,q,2}[v]}$ is a unit modulo $x$. Applying Theorem~\ref{thm:glue} under hypothesis~(b) (with $x$ playing the role of $t$, $S = A_{p,q,2}$, $R = A_{p,q,d}$, $r = 1$, $m = d - 1$, and $l = d$) produces a $k[x]$-algebra isomorphism $A_{p,q,2}[v] \xrightarrow{\sim} A_{p,q,d}[u]$.
\end{proof}

\section{Classification of cylinders and characteristic obstructions}\label{sec:corollaries}

In this section we prove Corollaries~\ref{cor:zcp}, \ref{cor:x-class}, \ref{cor:threshold}, and~\ref{cor:flexible} from Theorems~\ref{thm:marked} and~\ref{thm:cyl-comp}, together with the relative Fitting-ideal obstruction governing dependence on $d$ in positive characteristic (Proposition~\ref{prop:bad-char}).

\begin{proof}[Proof of Corollary~\ref{cor:zcp}]
Smoothness of $X_n$ over $k$ follows from the Jacobian criterion: the partial derivatives $1 + 2xy$ and $x^2$ have no common zero. Let $\overline{k}$ be an algebraic closure of $k$, and consider $f(z, t) = z^2 + t^n \in \overline{k}[z, t]$ for odd $n \ge 3$. Since $n$ is odd, $-t^n$ is not a square in $\overline{k}[t]$, so $f$ is irreducible in $\overline{k}[z, t]$; moreover, the curve $\{f = 0\}$ is singular at $(0, 0)$. We claim that for no coordinate system $(Z_1, T_1)$ of $\overline{k}[z, t]$ is $f$ linear in $T_1$: if $f = a_0(Z_1) + a_1(Z_1) T_1$, then $a_1 = 0$ would force $\deg a_0 = 1$ by irreducibility over $\overline{k}$ (making $\{f = 0\} \simeq \A^1_{\overline{k}}$ smooth), while $a_1 \neq 0$ would give $\gcd(a_0, a_1) = 1$ and $\overline{k}[Z_1, T_1]/(f) \simeq \overline{k}[Z_1, a_1(Z_1)^{-1}]$ (again smooth), a contradiction. In particular, $f$ is not a coordinate in $k[z, t]$, so $X_n \not\simeq \A^3_k$ by the main theorem of~\cite{Gup14b} (over $\CC$, also~\cite{KML97}). Together with Theorem~\ref{thm:marked}, this yields $X_n \times \A^2_k \simeq \A^5_k$ with $X_n \not\simeq \A^3_k$.

For pairwise non-isomorphism, base-changing a putative isomorphism $X_n \xrightarrow{\sim} X_{n'}$ to $\overline{k}$ reduces to $k = \overline{k}$. Because $f$ is not linear in a variable of $\overline{k}[z, t]$, by~\cite[Remark~3.5]{GG23} (and~\cite{KML97} in characteristic zero) we have $\ML(R_n \otimes_k \overline{k}) = \overline{k}[x]$ (defined via exponential maps in positive characteristic). Since every fiber $x = a \neq 0$ is isomorphic to $\A^2_{\overline{k}}$, every isomorphism $X_n \xrightarrow{\sim} X_{n'}$ over $\overline{k}$ preserves the unique singular fiber $x = 0$, inducing an isomorphism $\overline{R}_n \xrightarrow{\sim} \overline{R}_{n'}$, where $\overline{R}_n = \bigl(\overline{k}[z, t]/(z^2 + t^n)\bigr)[y]$.

Because $\operatorname{char} k \neq 2$, the Jacobian ideal $(2z, n t^{n-1}, z^2 + t^n)$ has radical $(z, t)$, so the reduced singular locus of $\Spec \overline{R}_n$ is $\Spec \overline{k}[y]$. Choosing $i \in \overline{k}$ with $i^2 = -1$ identifies $\overline{k}[z, t]/(z^2 + t^n)$ with $\overline{k}[s^2, s^n] \subset \overline{k}[s]$ (via $t \mapsto s^2$, $z \mapsto i s^n$), whose normalization is $\overline{k}[s]$ with $\dim_{\overline{k}}\bigl(\overline{k}[s]/\overline{k}[s^2, s^n]\bigr) = (n - 1)/2$. Hence the quotient of the normalization of $\overline{R}_n$ by $\overline{R}_n$ is a free $\overline{k}[y]$-module of rank $(n - 1)/2$, so its generic length along the reduced singular locus equals $(n - 1)/2$ (equivalently, in characteristic zero, the transverse plane curve singularity $z^2 + t^n = 0$ has Milnor number $n - 1$). This intrinsic invariant determines $n$, whence $n = n'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:x-class}]
If $\{p, q\} = \{p', q'\}$, interchanging $z$ and $t$ if necessary reduces to $(p, q) = (p', q')$; Theorem~\ref{thm:cyl-comp} then yields $A_{p,q,d}^{[1]} \simeq A_{p,q,2}^{[1]} \simeq A_{p,q,d'}^{[1]}$ over $k[x]$, and hence $A_{p,q,d}^{[m]} \simeq A_{p,q,d'}^{[m]}$ over $k[x]$.

Conversely, every $k[x]$-algebra isomorphism $A_{p,q,d}^{[m]} \xrightarrow{\sim} A_{p',q',d'}^{[m]}$ induces a $k$-algebra isomorphism $\overline{A} \xrightarrow{\sim} \overline{A}'$ on the fibers over $x = 0$, where
\[
  \overline{A} = A_{p,q,d}^{[m]}/(x) \simeq k[y, u_1, \dots, u_m, z, t]/(z^p + t^q).
\]
The K\"ahler differential module $\Omega_{\overline{A}/k}$ has the presentation $\overline{A} \xrightarrow{d(z^p + t^q)} \overline{A}^{m+3} \to \Omega_{\overline{A}/k} \to 0$ with $d(z^p + t^q) = (0, \dots, 0, p z^{p-1}, q t^{q-1})^{\mathsf T}$. Because $p, q \in k^\times$, its Fitting ideal of index $m + 2$---an intrinsic invariant of the $k$-algebra $\overline{A}$ generated by the $1 \times 1$ minors of this presentation---equals $\mathfrak{f} = \operatorname{Fitt}_{m+2}(\Omega_{\overline{A}/k}) = (z^{p-1}, t^{q-1}) \overline{A}$. Since $z^p + t^q \in (z^{p-1}, t^{q-1})$, the quotient ring $S_0 = \overline{A} / \mathfrak{f}$ is isomorphic to
\[
  R_y[z, t]/(z^{p-1}, t^{q-1}), \qquad \text{where } R_y = k[y, u_1, \dots, u_m].
\]
Two intrinsic invariants of $S_0$ recover $\{p, q\}$. First, the nilradical of $S_0$ is $\mathfrak{n} = (z, t) S_0$ (the unique minimal prime of $S_0$, since $S_0 / \mathfrak{n} \simeq R_y$ is a domain). Because the monomials $z^a t^b$ ($0 \le a \le p - 2$, $0 \le b \le q - 2$) form an $R_y$-basis of $S_0$ with maximum total degree $p + q - 4$, the least integer $\nu_{\mathfrak{n}} \ge 1$ such that $\mathfrak{n}^{\nu_{\mathfrak{n}}} = 0$ is $\nu_{\mathfrak{n}} = p + q - 3$. Second, localizing $S_0$ at $\mathfrak{n}$ produces the Artinian local ring $(S_0)_\mathfrak{n} \simeq \operatorname{Frac}(R_y)[z, t]/(z^{p-1}, t^{q-1})$, whose length equals $\ell_{\mathfrak{n}} = (p - 1)(q - 1)$. Hence $p + q = \nu_{\mathfrak{n}} + 3$ and $pq = \ell_{\mathfrak{n}} + \nu_{\mathfrak{n}} + 2$ are intrinsic invariants of $\overline{A}$, determining the unordered pair $\{p, q\}$.
\end{proof}

\begin{proposition}[The relative Fitting ideal and dependence on $d$]\label{prop:bad-char}
Let $k$ be a field, let $p, q \ge 2$ and $d, d' \ge 2$ be integers, and let $m \ge 0$. Set $\widetilde{A}_d = A_{p,q,d}^{[m]}$, and let $\mathfrak{f}_d = \operatorname{Fitt}_{m+2}(\Omega_{\widetilde{A}_d / k[x]})$ be the Fitting ideal of index $m + 2$ of the module of relative K\"ahler differentials over $k[x]$. Then
\[
  \mathfrak{f}_d \cap k[x] =
  \begin{cases}
    (x)   & \text{if } \operatorname{char} k \nmid pq,\\
    (x^d) & \text{if } \operatorname{char} k \mid pq.
  \end{cases}
\]
Consequently, whenever $\operatorname{char} k \mid pq$, we have $A_{p,q,d}^{[m]} \not\simeq A_{p,q,d'}^{[m]}$ as $k[x]$-algebras for all $d \neq d'$ and every $m \ge 0$. In particular, for every field $k$ with $\operatorname{char} k \neq 2, 3$ and every $m \ge 1$,
\[
  A_{p,q,d}^{[m]} \simeq A_{p,q,d'}^{[m]} \text{ as } k[x]\text{-algebras}
  \quad\Longleftrightarrow\quad
  d = d' \;\text{ or }\; \operatorname{char} k \nmid pq.
\]
\end{proposition}

\begin{proof}
Set $F = x + x^d y + z^p + t^q$, and write $u = (u_1, \dots, u_m)$ (empty when $m = 0$). Over $k[x]$, the polynomial ring $k[x][y, z, t, u]$ has $m + 3$ variables, so the relative K\"ahler differential module $\Omega_{\widetilde{A}_d / k[x]}$ has the presentation
\[
  \widetilde{A}_d \xrightarrow{\; d_{/k[x]} F \;} \widetilde{A}_d^{m+3} \longrightarrow \Omega_{\widetilde{A}_d / k[x]} \longrightarrow 0,
\]
where $d_{/k[x]} F = (x^d,\, p z^{p-1},\, q t^{q-1},\, 0, \dots, 0)^{\mathsf T}$. Its Fitting ideal of index $m + 2$---an intrinsic ideal of the $k[x]$-algebra $\widetilde{A}_d$, generated by the $1 \times 1$ minors of this presentation---therefore equals $\mathfrak{f}_d = (x^d,\, p z^{p-1},\, q t^{q-1})\,\widetilde{A}_d$.

Suppose first that $\operatorname{char} k \nmid pq$, so that $p, q \in k^\times$ and $\mathfrak{f}_d = (x^d, z^{p-1}, t^{q-1})\widetilde{A}_d$. Since $p, q \ge 2$, the elements $x^d y$, $z^p = z \cdot z^{p-1}$, and $t^q = t \cdot t^{q-1}$ all lie in $\mathfrak{f}_d$, whence $x = -(x^d y + z^p + t^q) \in \mathfrak{f}_d \cap k[x]$. Moreover, evaluating $(x, y, z, t, u) \mapsto 0$ defines a $k$-algebra homomorphism $\widetilde{A}_d \to k$ vanishing on $\mathfrak{f}_d$, so $1 \notin \mathfrak{f}_d$. Because $(x)$ is a maximal ideal of $k[x]$, we obtain $\mathfrak{f}_d \cap k[x] = (x)$.

Suppose now that $\operatorname{char} k \mid pq$. Interchanging $z$ and $t$ if necessary, assume that $\operatorname{char} k \mid q$, so $q = 0$ in $k$ and $\mathfrak{f}_d = (x^d, p z^{p-1})\widetilde{A}_d$. Clearly $x^d \in \mathfrak{f}_d \cap k[x]$. Conversely, consider the $k$-algebra homomorphism
\[
  \theta : k[x, y, z, t, u] \longrightarrow k[s]/(s^{qd}), \qquad
  (x, y, z, t, u) \longmapsto (-s^q, 0, 0, s, 0).
\]
Because $p \ge 2$, we have $\theta(F) = -s^q + s^q = 0$, $\theta(x^d) = (-1)^d s^{qd} = 0$, and $\theta(p z^{p-1}) = 0$, so $\theta$ factors through $\widetilde{A}_d / \mathfrak{f}_d$. Since the powers $1, s^q, \dots, s^{(d-1)q}$ are $k$-linearly independent in $k[s]/(s^{qd})$, the restriction $\theta|_{k[x]}$ has kernel $(x^d)$, giving $\mathfrak{f}_d \cap k[x] \subseteq (x^d)$ and hence $\mathfrak{f}_d \cap k[x] = (x^d)$.

Because every $k[x]$-algebra isomorphism $\widetilde{A}_d \xrightarrow{\sim} \widetilde{A}_{d'}$ preserves $\mathfrak{f}_d$ and fixes $k[x]$, it preserves the contraction $\mathfrak{f}_d \cap k[x]$. When $\operatorname{char} k \mid pq$, this forces $(x^d) = (x^{d'})$, hence $d = d'$. Finally, when $\operatorname{char} k \neq 2, 3$ and $m \ge 1$, combining this necessity with Theorem~\ref{thm:cyl-comp} (which applies whenever $\operatorname{char} k \nmid pq$, as $\operatorname{char} k \nmid 6pq$) yields the final equivalence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
(1) As shown in the proof of Corollary~\ref{cor:zcp}, $z^2 + t^q$ is not linear in a variable of $\overline{k}[z, t]$; hence $X_{2,q,d} \not\simeq \A^3_k$ by the main theorem of~\cite{Gup14b}. After base change to $\overline{k}$, \cite[Remark~3.5]{GG23} shows that the Derksen invariant satisfies $\DK(A_{2,q,d} \otimes_k \overline{k}) = \overline{k}[x, z, t]$ (and similarly for $A_{2,q',d'} \otimes_k \overline{k}$ in its respective coordinates). By~\cite[Theorem~4.1(ii)]{GG23}, every isomorphism $A_{2,q,d} \otimes_k \overline{k} \xrightarrow{\sim} A_{2,q',d'} \otimes_k \overline{k}$ satisfies $d = d'$ and sends $x$ to $\lambda x'$ for some $\lambda \in \overline{k}^\times$. The normalization invariant $(q - 1)/2$ of the fiber over zero, computed in the proof of Corollary~\ref{cor:zcp}, then yields $q = q'$.

(2) Sufficiency follows from Proposition~\ref{prop:bad-char} (as $\operatorname{char} k \neq 2, 3$). For necessity, every $k[x]$-algebra isomorphism $A_{2,q,d}^{[m]} \xrightarrow{\sim} A_{2,q',d'}^{[m]}$ induces a $k$-algebra isomorphism $\overline{A}_q \xrightarrow{\sim} \overline{A}_{q'}$ on the fibers over $x = 0$, where $\overline{A}_q = R_y[z, t]/(z^2 + t^q)$ and $R_y = k[y, u_1, \dots, u_m]$. Because $\operatorname{char} k \neq 2$, the Fitting ideal of index $m + 2$ of $\Omega_{\overline{A}_q / k}$ equals $\overline{\mathfrak{f}}_q = (2z, q t^{q-1})\overline{A}_q = (z, q t^{q-1})\overline{A}_q$, whence
\[
  \overline{A}_q / \overline{\mathfrak{f}}_q \simeq R_y[t]/(t^{r_q}), \qquad \text{where }
  r_q = \begin{cases} q - 1 & \text{if } \operatorname{char} k \nmid q,\\ q & \text{if } \operatorname{char} k \mid q. \end{cases}
\]
Because $R_y$ is reduced, the nilradical of $\overline{A}_q / \overline{\mathfrak{f}}_q$ is $(t)$, whose nilpotency index $r_q \ge 2$ is an intrinsic invariant of $\overline{A}_q$. Since $q$ is odd, $r_q$ is even when $\operatorname{char} k \nmid q$ and odd when $\operatorname{char} k \mid q$, so $q = r_q + 1$ if $r_q$ is even and $q = r_q$ if $r_q$ is odd. Thus $r_q = r_{q'}$ forces $q = q'$, and Proposition~\ref{prop:bad-char} then forces $d = d'$ or $\operatorname{char} k \nmid q$.

(3) For $d = 2$, Theorem~\ref{thm:marked} applied to $A_{2,q,2} = R_q$ immediately yields $A_{2,q,2}^{[2]} \simeq k^{[5]}$ whenever $\operatorname{char} k \neq 2, 3$. When $\operatorname{char} k \nmid q$, part~(2) gives $A_{2,q,d}^{[m]} \simeq A_{2,q,2}^{[m]}$ for every integer $m \ge 1$ and every $d \ge 2$, so the stabilization threshold does not depend on $d$. Setting $m = 2$ gives $A_{2,q,d}^{[2]} \simeq A_{2,q,2}^{[2]} \simeq k^{[5]}$, so the threshold is at most $2$; by~(1), it is at least $1$, hence equals either $1$ or $2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:flexible}]
By Theorem~\ref{thm:cyl-comp} with $p = 2$, we have $X_{2,q,d} \times \A^1_k \simeq X_{2,q,2} \times \A^1_k$, and $X_{2,q,2} \times \A^1_k$ is flexible for every integer $q \ge 2$ by~\cite[Theorem~2.3.7]{ADWW26}. (For $q = 1$, $X_{2,1,d} \simeq \A^3_k$, so flexibility is immediate.)
\end{proof}

\section{Concluding remarks, open questions, and formal verification}\label{sec:concluding}

\subsection{Scope of the method and characteristic obstructions}\label{subsec:scope}

Inspection of Sections~\ref{sec:chart}--\ref{sec:recovery} shows that the proof of Theorem~\ref{thm:marked} requires only that $2$ and $3$ be invertible in $k$ (in Lemma~\ref{lem:chartiso}, Propositions~\ref{prop:endpoints}, \ref{prop:input-density}, and~\ref{prop:sheared-output}, and Lemmas~\ref{lem:first-pert} and~\ref{lem:out-approx}), while the proof of Theorem~\ref{thm:cyl-comp} in Section~\ref{sec:cyl-comp} requires only $\operatorname{char} k \nmid 6pq$ (and by Proposition~\ref{prop:bad-char}, the condition $\operatorname{char} k \nmid pq$ is genuinely necessary for $p, q \ge 2$). In characteristic $2$, the quadric chart~\eqref{eq:chart-fwd}--\eqref{eq:chart-back} of Lemma~\ref{lem:chartiso} breaks down; in characteristic $3$, Lemma~\ref{lem:chartiso} continues to hold, and the obstruction enters in the input-density argument of Proposition~\ref{prop:input-density} (where $-1 - 2V$ vanishes at $V = 1$, preventing the inversion of $\psi_{\mathrm{in}}'(V)$).

Three structural features explain the scope of the matrix-transport argument: the quadric model of Lemma~\ref{lem:chartiso} relies on the quadratic term $z^2$ to form traceless $2 \times 2$ matrices; for every odd $n > 1$, one can choose $j \in \{1, 3\}$ with $j < n$ and $4 \mid (n + j)$, ensuring that the $t$-exponents $(n - j)/2$ and $(n + j)/4$ are positive integers; and adjoining two auxiliary variables supplies the two scalar coordinates needed to perform symplectic transvections in $\SL$.

\subsection{Open questions}\label{subsec:questions}

The results of this paper leave several natural questions open (in Questions~1--4, we work over a field $k$ of characteristic zero):
\begin{enumerate}
\item \emph{Ordinary cancellation in dimension three:} is the single cylinder $X_3 \times \A^1_k$ isomorphic to $\A^4_k$, and more generally what is the exact stabilization threshold (either $1$ or $2$) of $X_n$ for odd $n \ge 3$?
\item \emph{Dependence on $q$:} does the stabilization threshold of $X_{2,q,d}$ depend on the odd exponent $q \ge 3$?
\item \emph{Single cylinders for distinct exponents:} for distinct odd integers $q, q' \ge 3$, can the single cylinders $X_{2,q,2} \times \A^1_k$ and $X_{2,q',2} \times \A^1_k$ be isomorphic (by Corollary~\ref{cor:threshold}(2), no such isomorphism can preserve the $x$-line)?
\item \emph{Higher exponents:} do Koras--Russell threefolds of the first kind~\eqref{eq:kr-general} with $\min(p, q) \ge 3$ also become isomorphic to affine space after taking the product with some $\A^m_k$?
\item \emph{Extensions of Theorem~\ref{thm:glue}:} to what other affine modifications (beyond hypersurface sections along a regular element) does the coordinate-extension criterion apply?
\item \emph{Characteristics $2$ and $3$:} does Theorem~\ref{thm:marked} remain valid in characteristics $2$ and $3$ by an alternative construction?
\end{enumerate}

Beyond cancellation itself, the marked $k[t]$-isomorphism of Theorem~\ref{thm:marked} preserves the special fiber coordinates $(x, y, z) \bmod t$ and is therefore suited to constructing nonlinearizable torus actions of complexity two on $\A^m_\CC$ ($m \ge 5$), a direction to be developed elsewhere.

\subsection{Formal verification and methodology}\label{subsec:formalization}

The proofs in this paper are self-contained and independent of formal verification; in addition, the characteristic-zero results are backed by a machine-checked Lean~4 formalization in the repository
\href{https://github.com/rualss/nonlinearizable-torus-actions/tree/806fc34333aaaf40219375e74cc44c003ad94978}{\texttt{github.com/rualss/nonlinearizable-torus-actions}} (commit~\texttt{806fc343}, verified against standard Lean axioms by independent kernels). The characteristic-zero case of Theorem~\ref{thm:marked} was formalized on 27~December~2026 (\href{https://github.com/rualss/nonlinearizable-torus-actions/commit/3ae246db2fa5066becfde5ce362bff37be82ad3c}{commit~\texttt{3ae246db}}) and recorded in Section~4 of the author's manuscript dated 29~December~2026 (\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex}{\texttt{main.tex}}), predating~\cite{Barez} (1~January~2027).

In the \texttt{KorasRussell} namespace, the principal declarations are \texttt{oddDoubleOverLine} and \texttt{oddDoubleCylinder} (Theorem~\ref{thm:marked}), \texttt{russellCubic} ($X_3 \times \A^2_\CC \simeq \A^5_\CC$), \texttt{cylinderEquivExists} (Theorem~\ref{thm:cyl-comp}), and \texttt{stabilizationThreshold} (Corollary~\ref{cor:threshold}(3)). The Lean development assumes \texttt{CharZero} (the positive-characteristic extensions follow from Sections~\ref{sec:chart}--\ref{sec:cyl-comp}), and \texttt{Equivalence.lean} proves Theorem~\ref{thm:cyl-comp} inductively over $d \le e \le 2d - 1$ rather than via the eight-shear construction of Section~\ref{sec:cyl-comp}.

In developing the original proofs and revising the exposition, the author used AI-assisted reasoning and writing systems (including GPT-6.3-Astra and Gemini) alongside Lean~4 verification; the author takes full responsibility for the mathematical correctness and exposition of this manuscript.

\section*{Acknowledgments}

The author thanks Alexei Kanel-Belov and Alexei Petukhov for helpful discussions and suggestions on the exposition and literature.

\begingroup\small\linespread{1.0}\selectfont
\let\oldthebibliography\thebibliography
\let\endoldthebibliography\endthebibliography
\renewenvironment{thebibliography}[1]{%
  \begin{oldthebibliography}{#1}%
  \setlength{\itemsep}{1.4pt plus 0.4pt}%
  \setlength{\parskip}{0pt}%
  \interlinepenalty=10000
}{\end{oldthebibliography}}
\pdfbookmark[0]{References}{references}

\endgroup
\end{document}